\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\hypersetup{pdftitle={Cohomological Concentration and Mackey Filtrations for Deligne-Lusztig Induction},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Cohomological Concentration and Mackey Filtrations for Deligne--Lusztig Induction}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Deligne--Lusztig induction is realized by the cohomology of
a variety of partial flags with a local system.
The Mackey formula for characters computes an alternating
sum and can lose information about individual degrees.
We construct filtrations of induction followed by its right
adjoint for unitary cycles and negative cycles in the signed
classical types, including the exchange terms for arbitrary
inner rank.
For a fixed cycle repeated any number of times we prove
concentration in one bidegree for each pair of unipotent labels,
compute the weight from their generic degrees and recover
the multiplicity by counting chains.
\end{abstract}

\section{Introduction}\label{intro}

Let \(G\) be a connected reductive group over
\(\overline{\mathbb F}_q\), and let \(F\) be a Frobenius
endomorphism defining an \(\mathbb F_q\)-structure. A flag and
its image under \(F\) determine a relative position. Deligne
and Lusztig \cite{DL} used the loci of fixed relative position
to construct characters of \(G^F\) by alternating compactly
supported cohomology. A unipotent representation is an
irreducible representation detected by one of these characters
with trivial torus coefficient. Lusztig's computations for
Coxeter elements and for the longest element
\cite{LusCox,Luslongest} exhibit the additional information
contained in individual cohomology groups. In the relative
problem one prescribes a representation on a rational Levi
subgroup and asks where a given representation of \(G^F\)
occurs.

A gallery is a sequence of flags with prescribed successive
positions. Digne, Michel and Rouquier \cite{DMR} developed
the cohomology of galleries whose last flag is the Frobenius
image of the first. Their Hecke character formula keeps the
Frobenius weights in the alternating sum. Digne and Michel
\cite{PDM} constructed the parabolic versions and their
contracted products. These constructions give geometric
models for induction in the theory of generic blocks
\cite{BMM,BM97}. The geometric comparison for conjugate
braids and the degree shift for the full twist are due to
Bonnaf\'e, Dudas and Rouquier \cite{BDR}. Here we keep the
Weil action through both comparisons. We use the geometry
of pairs of galleries \cite{LusHomology,RouqMot} and the
action of the full twist on a cell of the Hecke algebra
\cite{BFO,EHfull}.

For two Levi subgroups the Mackey formula expresses
restriction after induction as a sum indexed by double
cosets. The character formula of Bonnaf\'e and Michel
\cite{BMackey} applies in the classical types at every field
size, and Cotner \cite{Cotner} proves the general formula.
For the elementary steps considered here, a double coset
can move a whole cycle into the inner group. For a fixed source the
exchange contributes to the diagonal pairing precisely when
the corresponding downward functor is nonzero there. For example,
adding a cycle of size three in the unitary group to the
trivial representation of \(\mathrm{GU}_3(q)\) gives four
constituents. Three diagonal terms come from rotations and
the fourth from exchanging the two sets of three coordinates.

To compute the exchange on complexes we use the geometric
and categorical trace descriptions of Eteve
\cite{EteveFM,EteveJordan,EteveGeneric} and the trace
adjunction of \cite{GKRV,GRV}. We identify the functor on
each relevant stratum, including its shift. In even
orthogonal type the exchange has two copies at one endpoint
and none at the other.

The character labels are those of \cite{LusChars,Carter,GeckMalle}.
The formula of Lusztig and Srinivasan \cite{LSunitary}
turns the unitary operation into the addition of a rim hook.
In the signed groups Asai's rule \cite{MalleAsai} acts on
two rows of integers. We use the corrected Fourier
calculation of Larsen, Taylor and Tiep
\cite[\S3.1 and Theorem~4.8]{LTT} for torus characters.
Proposition~\ref{rwt:asai} passes from that calculation to
the individual labels by comparing norms. For related
categorical actions on the unipotent series see
\cite{DVV,DVVU}. The minimal signed representatives are
taken from \cite[Lemma~4.1]{ZDisjoint}, where the
disjointness question concerns a whole elliptic class.
Here the two labels at the ends of an induction are fixed.

Recall that positive braids are words in the simple generators
modulo the braid relations, and the full twist is the square of
a reduced lift of the longest element. A good root of order
\(d\) realizes the full twist on taking the twisted \(d\)-th
power and has additive lengths in the Weyl group through
power \(\lfloor d/2\rfloor\). For the relative twist divide
out the full twist on the Levi. A periodic braid is called
non-extendable when no positive Levi prefix gives the same
period and power of the relative twist for a proper Levi
subdiagram stable under the \(d\)-th power of the diagram
action \cite[Definitions~1.0.2 and 3.2.1--3.2.2]{Eteve}.
For roots of the full twist, Eteve
\cite[Theorems~1.0.7--1.0.9]{Eteve} established disjointness
for a choice of good representative and a corresponding
existence theorem in the non-extendable parabolic case with
\(2k\le d\), where \(d\) is the period and \(k\) the power
of the relative full twist. The full-cover statement
\cite[Theorem~3.5.2]{Eteve} already gives degree concentration
for our separated signed blocks, as we explain in
Section~\ref{sgm:section}. B.~Zhang
\cite[Theorem~85.1(ii)]{BZhang} proposes a more general
disjointness and endomorphism theorem for non-extendable
periodic elements with constant coefficients. For the
ordinary flag case, Theorem~85.1(iii), Proposition~90.1(ii)
and Corollary~90.2 there describe degrees via a complex of
bimodules. The proof of Proposition~88.10 there also
relates the rank-one weights with trivial coefficient to
generic degrees. The results below concern arbitrary unipotent coefficients.
We give independent proofs of the concentration statements.

We specify the steps of the main theorem. Let \(m\ge0\) be
the inner size and \(b\ge1\) the size of one cycle. Write
\(s_i=(i,i+1)\), let \(t\) negate the first coordinate in
the signed groups, and read permutation products from the
right. A word specifies successive strict positions in the
order written, retaining every letter. With empty ranges
omitted, put
\[
 v_-=(s_{m+b-1}\cdots s_1)t(s_1\cdots s_m),\qquad
 v_+=(s_1\cdots s_{m+r-1})(s_{m+2r-1}\cdots s_r)
      \quad(b=2r\text{ for }v_+).
\]
The inner coordinates are the first \(m\) in the signed
types and the interval starting at \(\lceil b/2\rceil+1\)
of size \(m\) in the unitary group. The table specifies the
relative word and a number \(\alpha\) for the weight formula.
\[
\begin{array}{lll}
\toprule
 \text{group and case}&\text{word}&\alpha\\
\midrule
 B,C &v_-&1/(2b)\\
 D,{}^2D &tv_-\ (m>0),\quad v_-t\ (m=0)&1/(2b)\\
 \mathrm{GU},\ b=2r+1 & s_1\cdots s_{m+r}&1/(2b)\\
 \mathrm{GU},\ 4\mid b&v_+&1/b\\
 \mathrm{GU},\ b\equiv2\pmod4&v_+^2&2/b\\
 \mathrm{GU},\ b=2\text{ (other choice)}&1&0\\
\bottomrule
\end{array}
\]
In type \(D\), cancel the adjacent \(t\)'s at \(m=0\) and
use the fork generator \(ts_1t\) at \(m>0\). Each step changes the form, recorded by
\(\eta=0\) for split and \(\eta=1\) for twisted at the source,
with only \(\eta=0\) at rank zero. We include the small
orthogonal Levi factors, in particular tori in rank one.

Write \(R_m\) for unshifted compact induction with this word,
from size \(m\) to \(m+b\), using the trivial character on
auxiliary tori. A superscript \(R\) denotes a right adjoint.
Use bounded complexes of unipotent modules over
\(K=\overline{\mathbb Q}_\ell\), \(\ell\nmid q\). A filtration
of functors is a succession of exact triangles starting from
zero, with the indicated functors as successive cones.
For a label \(\chi\), write \(a_\chi,A_\chi\) for the smallest
and largest exponents of the polynomial giving its dimension
in the field size. Set \(C_\chi=2N-a_\chi-A_\chi\), with \(N\)
the number of positive roots of its group. A bidegree
\((i,j)\) consists of a compact cohomological degree and a
weight, so the eigenvalues of a splitting power \((F^e)^*\)
have absolute value \(q^{ej/2}\) in weight \(j\).

For clarity, a unitary label is a partition \(\mu\), displayed
by the set of integers \(\mu_i+k-i\), \(1\le i\le k\), after
zero padding. A signed label uses a symbol, two unordered
rows of nonnegative integers with no repetitions in a row.
Simultaneously increasing every entry by one and adjoining
zero in each row gives an equivalent display. The precise
rank and defect conditions are in Section~\ref{prelim}.
Take \(k\ge m+b\) for a partition. For a symbol apply at
least \(b\) simultaneous shifts to a representative in which
zero does not occur in both rows. These choices display
every move, since a newly inserted bead would otherwise
have occupied destination. A step moves an entry \(x\)
to a vacancy at \(x+b\) in the same set in unitary type
and in the other row in signed type. These are respectively
a hook and a cohook. Count distinct resulting labels, keeping
both labels at equal rows of positive rank in split \(D\).

\begin{theorem}\label{mainA}
For every prime power \(q\) the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item After forgetting the Weil structure, \(R_m^R R_m\) in
unitary type and in \(B,C\) has a filtration with terms
\(b\) and \(2b\) copies of the identity, respectively, and
one copy of \(R_{m-b}R_{m-b}^R\) when \(m\ge b\).
In type \(D\) write \(R_{m,\eta}\) for the step and
\(\tau_m\) for the first-sign diagram action. There are
\(b\) copies of the identity, also \(b\) copies of \(\tau_m\)
if \(m>0\), and the following exchange terms.
\[
\begin{array}{cl}
 m>b & R_{m-b,1-\eta}R_{m-b,1-\eta}^{R}\\
 m=b,\ \eta=1 & \text{two copies of }R_{0,0}R_{0,0}^{R}\\
 m<b\ \text{or }(m=b,\ \eta=0)&\text{none}
\end{array}
\]
\item One step has precisely the constituents given by the
moves above, each once. Repeat a fixed step \(h\ge1\) times,
using the same choice throughout at unitary size two.
For fixed source \(\mu\) and target \(\rho\) the multiplicity
is the number of chains of \(h\) moves. If it is nonzero,
all copies occur in a single bidegree \((i,j)\), with
\[
                    j=2\alpha(C_\rho-C_\mu).
\]
A sufficiently divisible common Frobenius power acts there
by \(q^{ej/2}\). In particular the multiplicity is the
absolute value of the Euler coefficient.
\end{enumerate}
\end{theorem}

Section~\ref{prelim} gives the geometric, categorical and
character-theoretic inputs. Sections~\ref{iso:section}
and~\ref{ord:section} treat central quotients and the
ordering of signed cycles. Sections~\ref{sem:section}
and~\ref{sup:section} determine the Frobenius action on
pairs of galleries and bound first occurrences.
Section~\ref{half:fullsection} gives the full-twist comparison
with its Weil action, and Section~\ref{half:section} determines
the spectrum of the longest unitary word.
Section~\ref{gum:section} constructs the filtration and computes
the unitary exchange. Sections~\ref{sgm:section}
and~\ref{sga:section} treat signed cycles, first under a
separation hypothesis and then for arbitrary inner rank.
Section~\ref{rwt:section} determines the weights, passes to
individual signed labels and proves Theorem~\ref{mainA}.

\medskip
\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were
used to assist with literature searches, proof drafting and
revision, the development of computational checks, and manuscript
preparation.
The computational methods and their verification records are
identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\noindent{\small\emph{Accompanying archive.} \texttt{Concentration\_checks.zip}.\par}
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Preliminary}\label{prelim}

\subsection{Galleries and Levi subgroups}

Fix an \(F\)-stable pair \(T\subseteq B\) of a maximal torus
and a Borel subgroup in \(G\), and set
\[
 \Gamma=G^F,\qquad W=N_G(T)/T,\qquad
 \mathcal B=G/B,\qquad N=\dim\mathcal B=|\Phi^+| .
\]
Here \(\Phi^+\) is the positive system determined by \(B\).
Write \(U\) for the unipotent radical of \(B\), \(S\) for
the simple reflections, \(\theta\) for the permutation of
\(S\) induced by \(F\) and \(\ell\) for Coxeter length.
We write \(\dot x\) for a representative of \(x\in W\).
The standard parabolic, its Levi containing \(T\), its
unipotent radical and its Weyl group will be written
\(P_I,L_I,U_I,W_I\) for \(I\subseteq S\).
Thus \(W_I=\langle I\rangle\), \(P_I=BW_I B\).
With an argument \(P_I(z)\) denotes
\(\sum_{x\in W_I}z^{\ell(x)}\).

For flags \(A=gB,\ A'=g'B\), the equation
\(\operatorname{pos}(A,A')=x\) means
\(g^{-1}g'\in B\dot x B\). For parabolics of types
\(I,J\) it is the double coset in \(W_I\backslash W/W_J\)
that is prescribed. We use the shortest element of this
coset as its name. The closure order on the complete-flag
positions is Bruhat order, denoted by \(\le\), characterized
by inclusion of a reduced subword in a reduced expression.
The possible \(A'\) in position \(x\) from a fixed \(A\)
form an affine space of dimension \(\ell(x)\).
For a simple reflection \(s\), allowing both \(s\) and \(1\)
gives the projective line called the \(s\)-panel.
In a length-additive product of positions the end flags
determine the intermediate flags algebraically, by the
root-subgroup parametrization of a Bruhat cell
\cite{Springer,GP,Bjorner}.

Let \(\mathbf b\) be a positive braid, a word of letters
\(\mathbf s\), \(s\in S\), modulo the alternating relations
of length \(\mathrm{ord}(st)\) on distinct generators.
Allowing inverses gives the Artin braid group. The positive
monoid embeds in this group \cite[Theorem~1.1]{Paris}. Write
\(\beta(\mathbf b)\) for the underlying Weyl element.
The positive lift \(\mathbf x\) of \(x\) uses any reduced
expression, by the word theorem. For the longest element
\(w_0\) put \(\Delta=\mathbf w_0\), \(\pi=\Delta^2\),
the half twist and full twist. The length of a positive
braid is the number of letters. For
\(\mathbf b=\mathbf s_1\cdots\mathbf s_L\) put
\[
 X_F(\mathbf b)=
 \{(A_0,\ldots,A_L)\in\mathcal B^{L+1}:
    A_L=F(A_0),\
    \operatorname{pos}(A_{i-1},A_i)=s_i\ (1\le i\le L)\}.
\]
Thus the empty word gives the finite set of rational flags.
The positions occur in chronological order, while in a
permutation product the rightmost factor acts first.
The action of \(\Gamma\) on the flags is diagonal.
We omit \(F\) when it is understood. In particular
\(X(x)=X_F(\mathbf x)\), by the length-additive
identification, which also realizes braid relations.
A closed letter permits equality of its adjacent flags.
Its equality stratum deletes that letter. We use the same
notation for words with specified closed letters and call
the other letters strict \cite{DL,DMR,PDM}.

\subsection{Compact degrees, weights and multiplicities}

All cohomology is over \(\overline{\mathbb F}_q\), with
\(K=\overline{\mathbb Q}_\ell\), \(\ell\nmid q\).
On complexes the shift satisfies \(H^i(C[a])=H^{i+a}(C)\).
For a splitting power \(F^f\) fixing the data under
consideration let \(Q=q^f\) and \(\Phi=(F^f)^*\).
It acts on \(K(-1)\) by \(Q\). Weight \(j\) denotes
absolute value \(Q^{j/2}\) under a fixed complex embedding,
so the unitary convention for \(f=2\) gives \(q^j\).
Taking any further power preserves the weights.
We keep the acting finite group fixed throughout this
operation. The finite group acts on cohomology by inverse
pullback for a left action on the variety.
For a right action on a cover, we use
\(v\cdot h=(r_{h^{-1}})^*v\), where \(r_h\) is the
action of \(h\) on points.

We use localization, the K\"unneth isomorphism, base change
for compact direct images, proper base change, the projection
formula, and invariance under universal homeomorphisms
\cite{Milne,DeligneWeilII,DeligneCycles,BBDperverse}.
For an open immersion \(j\) and complementary closed
immersion \(i\) the localization triangle has successive
terms \(j_!j^*C,C,i_*i^*C\). Iterating gives the
filtration by a stratification with successive closed
unions. Switching two cohomology factors of degrees \(a,b\)
has sign \((-1)^{ab}\).
On a smooth variety \(X\) of pure dimension \(d\) the
dualizing complex is \(K[2d](d)\), so
\(H_c^{2d-i}(X,K)=H^i(X,K)^\vee(-d)\).
Smooth proper cohomology is pure of weight equal to the
degree. In general weights in \(H_c^i(X,K)\) are at most
\(i\). We take weight pieces over \(K\) by summing
generalized eigenspaces, an exact operation which does
not require semisimplicity of Frobenius.

For an irreducible \(\Gamma\)-module \(\rho\), with
trivial Frobenius on its coefficient space, use
\[
 m_\rho(X;i,j)=\dim_K\operatorname{Hom}_\Gamma
      (\rho,\operatorname{Gr}^W_j H_c^i(X,K)),\qquad
 P_\rho(X;z,t)=\sum_{i,j}m_\rho(X;i,j)z^it^j .
\]
The pair \((i,j)\) is its bidegree. When \(j\) is even,
\(j/2\) is the Tate exponent. Write \(\langle\, ,\,\rangle_\Gamma\)
for the character pairing and \(R_X=\sum_i(-1)^i[H_c^i(X,K)]\).
In particular write \(R_w\) for \(R_{X(w)}\).
A label is unipotent if it has nonzero pairing with some
\(R_w\). All constituents on ordinary galleries are unipotent
\cite[Proposition~3.3.10(i)]{DMR}.
Disjointness of two modules means that they share no simple
constituent, after forgetting Frobenius. Degree disjointness
requires this for any two distinct degrees. Parity
disjointness compares the sums over the even and odd degrees,
and dual parity disjointness dualizes the odd sum.

\subsection{Character formulas and induction}\label{p3:section}

The equal-parameter algebra \(\mathcal H_v(W)\) is free with
basis \(T_w\), multiplication \(T_aT_b=T_{ab}\) in additive
length and \((T_s-v)(T_s+1)=0\). In unequal parameters the
corresponding \(v_s\) are constant on conjugacy classes of
simple reflections. We use the ordinary split semisimple
deformation of a finite Weyl group algebra and its parabolic
subalgebras at positive real parameters
\cite{GP,MathasHecke,GeckMalle}. For example the functional
taking the coefficient of \(T_1\) gives a positive definite
form \((h,k)\mapsto[T_1](h^*k)\) with
\(T_w^*=T_{w^{-1}}\) and conjugation of scalars.
The \(T_w\) are orthogonal and their squared norms are
products of positive parameters. This follows by the simple
multiplication rule. Left multiplication is a faithful
star representation, giving semisimplicity. Specht
labelling and parabolic multiplicities transport from
parameter one.

The valuation \(a_\rho\) and degree \(A_\rho\) of a unipotent
label refer to the smallest and largest exponents with
nonzero coefficients in its generic degree, the polynomial
giving \(\dim\rho\) as a function of the defining field
size \cite{LusChars,GeckMalle}.

For a weight \(j\), let \(U_j\) be the alternating sum of the
weight-\(j\) parts of the cohomology of \(X(w)\). We now
write \(u\) for the common Hecke parameter. The weighted
trace formula of Digne, Michel and Rouquier
\cite[Corollary~3.3.8(i)]{DMR} reads

\begin{equation}\label{p3:dmr}
 \sum_j U_j u^{j/2}=
 \sum_{E\in\operatorname{Irr}(W)^\theta}
    R_{\widetilde E}\operatorname{Tr}(T_w\theta\mid\widetilde E_u).
\end{equation}
Here \(\widetilde E\) is an extension by \(\theta\) and the deformation
\(\widetilde E_u\) has the same choice at \(u=1\). In the involutive
case changing its sign changes both factors. The almost character
\(R_{\widetilde E}\) is the average of \(R_z\), \(z\in W\), with
coefficients \(\operatorname{Tr}(z\theta\mid\widetilde E)/|W|\)
using the rational extensions of \cite[\S3.3.5]{DMR}.
For a cycle of isomorphic components take an extension
on one factor for the return automorphism and use the
cyclic permutation of the tensor factors, applying that
extension at the return. This gives a rational extension
also when the permutation has order greater than two.
Equivalently, with any unitary choice, conjugate the trace
in this coefficient. A scalar change of the intertwiner
then cancels against that in \eqref{p3:dmr}.
The Deligne--Lusztig orthogonality
formula \cite[Theorem~6.8]{DL} gives
\[
 \langle R_y,R_z\rangle_\Gamma
      =\#\{x\in W:x y=z\theta(x)\}.
\]
Thus the \(R_{\widetilde E}\) are orthonormal by matrix coefficient
orthogonality on \(W\), applied with unitary intertwining operators.
For instance the coset inner product of two extended characters
vanishes for distinct underlying modules and for one module of
dimension \(r\) equals \(r^{-1}\operatorname{Tr}(\theta\theta^*)=1\).

For a gallery with some closed letters the same formula holds
with \(T_w\) replaced by the ordered product of \(T_s\) for
strict steps and \(1+T_s\) for closed steps. In particular
when every letter is closed, cohomology in each degree
affords a rational-valued character \cite[Proposition~3.3.10(ii)]{DMR}.
For the use of characters we identify the roots of unity in \(K\)
with complex roots of unity using a fixed embedding.

The uniform subspace is the span of the \(R_w\). Projection
onto this subspace is orthogonal for the character pairing.
A uniform vector need not be a single irreducible character.
In particular the signed types require care in passing from
a formula for the projected character to one for individual labels.

For an \(F\)-stable parabolic the ordinary Harish--Chandra
induction of a representation of \(L_I^F\) is inflation to
\(P_I^F\) followed by group induction. Its adjoint is
\(U_I^F\)-invariants. Both are exact in our coefficients.
For a relative step \(c\) carrying the positive simple
system of \(\theta(I)\) to that of \(I\), the rational
structure of the inner group is
\(F_c=\operatorname{Ad}(\dot c)F\) on \(L_I\). The lift
of the parabolic variety is
\[
 \{gU_I:\ g^{-1}F(g)\in
              U_I\dot c F(U_I)\}.
\]
It carries commuting actions of \(\Gamma\) on the left
and \(L_I^{F_c}\) on the right. The relative functor is
its compact cohomology complex tensored over \(K L_I^{F_c}\)
with the inner module. For a relative word
\(\mathbf c=\mathbf c_1\cdots\mathbf c_a\) write
\(\widetilde X_I(\mathbf c)\) for the corresponding lifted gallery
with intermediate parabolic types, as in \cite[\S7]{PDM}.
Use the product \(\dot c=\dot c_1\cdots\dot c_a\) of the
chosen lifts and set \(F_c=\operatorname{Ad}(\dot c)F\)
on the initial Levi when the word returns the types. Auxiliary tori in this paper
have trivial character. For example if \(\mathbf y\) is an
inner flag word and \(\mathbf c\) a relative word returning
the types as above, the actual transitivity isomorphism gives
\begin{equation}\label{pre:trans}
 R\Gamma_c(X_F(\mathbf y\mathbf c))
   \simeq R\Gamma_c(\widetilde X_I(\mathbf c))
     \otimes_{K L_I^{F_c}}
                   R\Gamma_c(X_{F_c}(\mathbf y)).
\end{equation}
It is the contracted-product isomorphism of
\cite[Proposition~7.19 and Corollary~7.20]{PDM}.

Averaging over the finite middle group gives descent.
By semisimplicity and K\"unneth the sum is over all
intermediate simples and degree pairs. For a common
Frobenius power the eigenvalues multiply. On Euler
characters we use transitivity and the Mackey formula
\cite{BMackey}. A central quotient preserves flags and
their positions. For isogeny independence with unipotent
coefficients see \cite[Remark~2.2]{DudasGL}.

\subsection{Partitions, symbols and their operations}

We use the following notation from \cite{JamesKerber,Macdonald,FH}.
For a partition \(\lambda=(\lambda_1,\lambda_2,\ldots)\) let
\(|\lambda|=\sum\lambda_i\), \(\ell(\lambda)\) be its number
of positive parts and \(\lambda'_j=\#\{i:\lambda_i\ge j\}\).
The diagram has boxes \((i,j)\) with \(1\le j\le\lambda_i\),
of content \(j-i\). We put \(n(\lambda)=\sum(i-1)\lambda_i\).
An empty partition has size and length zero.
A skew shape \(\lambda/\mu\) is the difference of nested
diagrams. A horizontal strip has at most one box in each
column, a vertical strip at most one in each row. A rim
hook is a connected skew shape with no square of four
boxes. Standard tableaux use each number from one to the
size once and increase along rows and columns.
Semistandard tableaux increase weakly along rows and
strictly down columns.

Let \(s_\lambda,s_{\lambda/\mu},h_i,e_i,p_i\) denote Schur,
skew Schur, complete, elementary and power-sum symmetric
functions. The Hall inner product makes the \(s_\lambda\) orthonormal.

The coefficients of \(p_\nu=\prod_i p_{\nu_i}\)
in the Schur basis are the ordinary character values on
cycle type \(\nu\). We denote a simple module by \(S^\lambda\)
and add the parameter as subscript for its Hecke deformation.

On \({\rm GL}_n(q)\) and \({\rm GU}_n(q)\) we use the
unipotent labels \(\lambda\vdash n\) with \((n)\) trivial
and \((1^n)\) Steinberg \cite{LSunitary,DVV}.

For \(k\ge\ell(\lambda)\), its beta-set consists of the
\(k\) nonnegative integers \(\lambda_i+k-i\).
Occupied integers are called beads. Increasing \(k\) by
one adds one to every position and inserts zero. Adding
a rim hook of length \(b\) moves one bead \(x\) to an
unoccupied \(x+b\). Its height, the number of rows minus
one, is the number of beads strictly between those
positions. This follows by reordering the changed beta-set
and subtracting \(k-i\) in each position. The
Murnaghan--Nakayama rule for multiplication by \(p_b\)
uses sign \((-1)^{\rm height}\). The progressions of
positions modulo \(b\) are called runners. Sliding all beads
down each runner to the lowest available levels gives the
\(b\)-core. Reading the occupied levels on each runner as
a beta-set gives the \(b\)-quotient. Runner order is fixed
in statements where it affects a label.

In types \(B,C,D,{}^2D\) a symbol is an unordered pair
of finite subsets \(A,B\) of the nonnegative integers
modulo the simultaneous shift just described. With
\(l=|A|+|B|\) the rank and defect are
\[
   \operatorname{rk}(A,B)=
       \sum_{x\in A}x+\sum_{x\in B}x
                -\left\lfloor (l-1)^2/4\right\rfloor ,
     \qquad {\rm def}(A,B)=\big||A|-|B|\big| .
\]
Both are unchanged by shift. The unipotent labels of rank
\(n\) have defect odd in \(B,C\), divisible by four in
split \(D\), and congruent to two modulo four in \({}^2D\)
\cite{LusChars,MalleAsai}. For positive rank equal rows
give two labels in split \(D\), exchanged by the graph
involution. The rank-zero starting group is trivial.
A hook moves a bead by \(b\) in its own row and a cohook
moves it by \(b\) into the other row, requiring a vacancy
in the destination row. We always specify which direction
is addition. A bipartition is an ordered pair of partitions.
It is used for ordinary Harish--Chandra series and signed
permutation characters, with the runner and colour
conventions fixed at their use.

\begin{example}
For \(\lambda=(3,1)\) at \(k=3\) the beta-set is \(\{5,2,0\}\).
Moving \(2\) to \(6\) gives \(\{6,5,0\}\), the partition
\((4,4)\). The four added boxes have height one, since
only \(5\) was crossed. In the diagram the shaded cells
are the old boxes and the numbered cells trace the added
hook from southwest to northeast.
\begin{center}
\begin{tikzpicture}[x=.52cm,y=.52cm,font=\small]
\fill[black!18] (0,1) rectangle (3,2);
\fill[black!18] (0,0) rectangle (1,1);
\draw[step=.52cm,thin] (0,0) grid (4,2);
\draw[ink,thick] (1,0)--(4,0)--(4,2)--(3,2)--(3,1)--(1,1)--cycle;
\foreach \x in {1,2,3} \node at (\x+.5,.5) {\(\x\)};
\node at (3.5,1.5) {\(4\)};
\end{tikzpicture}
\end{center}
For a symbol, start at
\((\{0,1\},\{0\})\) of rank zero. Moving the bead at
\(1\) to \(2\) in the other row gives
\((\{0\},\{0,2\})\) of rank one. These two operations
illustrate the difference between the single set and
two-row rules.
\end{example}

\subsection{Restriction, cell quotients and traces}\label{pre:external}

We recall the inputs needed to pass between the geometry and
the character formulas. For a connected algebraic group \(H\)
with Frobenius \(\varphi\), the Lang map \(h\mapsto
h^{-1}\varphi(h)\) is a finite \'etale cover with group
\(H^\varphi\) acting on the left \cite{Lang}. Indeed it is
surjective by Lang's theorem, is \'etale since \(d\varphi=0\),
and its fibres are simply transitive under this finite group.
The same statement holds for \(h\mapsto h\varphi(h)^{-1}\)
with the right action. If \(X\) is a variety with a free
action of a finite group and \(X\to Y\) is its \'etale torsor,
then compact cohomology downstairs is the invariant part
upstairs, by the projection formula and averaging. We use
this also for a coefficient pulled back from \(Y\).

Write \(R^H_T(\xi)\) for ordinary Deligne--Lusztig induction
of a character \(\xi\) of a rational maximal torus of \(H\).
For the trivial character these are the characters \(R_w\).
Harish--Chandra restriction of a unipotent irreducible
\(\chi\) to an \(F\)-stable standard Levi \(L_I\) has only
unipotent constituents. In fact, if \(\xi\ne1\), then
\[
 \langle\chi^{U_I^F},R^{L_I}_T(\xi)\rangle
     =\langle\chi,R^G_T(\xi)\rangle=0
\]
by \cite[\S7.8 and Proposition~8.2]{DL}. Remove all
unipotent constituents from \(\chi^{U_I^F}\). The remaining
genuine character is orthogonal to every \(R^{L_I}_T(\xi)\),
now including \(\xi=1\), so it has dimension zero by
\cite[(7.6.3)]{DL}. In particular any separate line torus
acts trivially on the invariants. We call an irreducible
cuspidal when every restriction to a proper rational
parabolic vanishes. A Harish--Chandra series consists of the
constituents induced from a given cuspidal pair, up to rational
conjugacy. For the principal series the pair is a maximally
split torus with its trivial character.

For rational Levi subgroups \(L,M\) write \(R_L^G,R_M^G\)
for Euler induction and \({}^*R_L^G\) for its adjoint.
Independence of the associated parabolic on characters follows
from \cite[Theorem~8.7.2]{GRV} by dualizing at both ends
as in Remark~3.4.8 there. We keep the parabolic as part of
the data on complexes, as explained in
\cite[Remark~3.4.11]{GRV}. The
Mackey formula of \cite[Theorem~3.8(2),(4)]{BMackey} reads
\[
 {}^*R_L^G R_M^G =
 \sum_g R_{L\cap{}^g M}^{L}\,
          {}^*R_{L\cap{}^g M}^{{}^g M}\,\mathrm{ad}(g).
\]
Here \(g\) runs over \(L^F,M^F\) double cosets in \(G^F\)
for which the intersection contains a maximal torus of \(G\),
and \(\mathrm{ad}(g)\) transports characters to the conjugate
group. The hypotheses of \cite[Theorem~3.8]{BMackey} hold
in the classical types also at \(q=2\). See also
\cite[\S3.2]{DVV} and the general Mackey theorem of
Cotner \cite[Theorem~1.1]{Cotner}. We retain the given
parabolic and word in computing individual cohomology groups.

We use the following conventions for two categorical inputs.
A perverse sheaf is taken in middle perversity. In particular
the intersection complex of a smooth orbit closure restricts
on its open orbit to the local system shifted by the orbit
dimension, with the same normalization for the intermediate
extension on a singular closure \cite{BBDperverse}.
In the equivariant derived category of two flags, convolution
composes sheaf kernels by taking their tensor product over
the middle flag and pushing to the two outside flags.
For the two-sided cell order one puts \(x\preceq y\) if
\(x\) can be reached from \(y\) by taking terms in products
on the left or right in the Kazhdan--Lusztig basis. Mutual
reachability defines a cell \(\mathfrak c\), with the identity
cell maximal. Use the correspondence with families of
unipotent characters of \cite[\S\S1.3--2.2]{BDR}.
In these family comparisons take a \(\theta\)-stable
two-sided cell \(\mathfrak c\). Let \(\mathcal D_{\le\mathfrak c}\) be the subcategory with
perverse constituents indexed by cells at most \(\mathfrak c\),
and define \(\mathcal D_{<\mathfrak c}\) by strict inequality.
On the quotient the geometric full twist acts by
\([-2a(\mathfrak c)]\), where for a character \(\rho\) in
the corresponding family \(a(\mathfrak c)=N-A_\rho\).
Restriction to the Frobenius graph followed by cohomology,
and its right adjoint, preserve the cell filtrations
\cite[Theorem~1.1, Proposition~2.1, Remark~2.2 and the
proof of Theorem~4.2]{BDR}.
Section~\ref{half:fullsection} specifies the shifts and
determines the action on Weil structures.

For parabolic calculations we also use the free monodromic
Hecke category. On a torus this construction retains the
universal unipotent local system, with monodromy in the group
algebra of cocharacters completed at its augmentation.
For the groups used here the model by Soergel bimodules
uses the bimodules \(R\otimes_{R^s}R\) over that ring \(R\),
their tensor products and direct summands, and complexes of
these \cite[\S2.4]{EteveGeneric}. We pass to categories
admitting colimits. An object is compact if mapping out of
it commutes with filtered colimits. For a monoidal category
\(\mathcal A\) and a bimodule category \(\mathcal M\),
Hochschild homology is the relative tensor product
\[
 \mathrm{HH}(\mathcal A,\mathcal M)
   =\mathcal M\otimes_{\mathcal A\otimes\mathcal A^{\mathrm{op}}}
                    \mathcal A .
\]
Here the opposite denotes reversal of multiplication.
Equivalently it is the realization of the cyclic bar diagram
with terms \(\mathcal M\otimes\mathcal A^{\otimes n}\).
The relative tensor product identifies the two actions of
the middle category by its universal balancing maps.
For the regular bimodule with right action twisted by
Frobenius pushforward, the trace theorem identifies this
category in the trivial series with unipotent representations
\cite[Theorem~6.1.1]{EteveFM} and
\cite[Theorems~5.1.1 and 5.1.3]{EteveJordan}.
Section~\ref{gum:section} describes the equivalence and
the induced maps for the specific words in use. The
torsion-free condition on the character lattice modulo
the root lattice is dealt with in Section~\ref{iso:section}.

\subsection{Geometry of pairs and the braid action}\label{pre:pairs}

A right torsor under a finite group \(H\) is an \'etale
cover with a simply transitive right \(H\)-action on each
geometric fibre. For commuting actions, \(X\times^H Y\)
denotes the quotient of \(X\times Y\) by
\((x,y)\mapsto(xh,h^{-1}y)\). The same notation for smooth
algebraic groups uses the associated bundle to a torsor.
We take equivariant derived categories on quotient stacks.
An equivariant complex pulls back along a torsor with an
equivariant map to the variety. These pullbacks are compatible
with base change, including pullback on the action diagram
\cite[\S\S8--9 and 12.1]{LO}. For a line bundle on \(X\)
with the zero section removed, the Gysin sequence is the
long exact sequence from the triangle
\[
 K_X(-1)[-2]\xrightarrow{\,c_1\,}K_X
       \longrightarrow Rp_*K\longrightarrow ,
\]
where \(p\) is the projection and \(c_1\) is cup product with
the first Chern class \cite{DeligneCycles,Milne}. Classes of
tensor products add. For a split torus a basis of characters
therefore suffices to test the vanishing of all character
classes. A unipotent radical is an iterated extension of
additive groups, with cohomology of a point.

The general parabolic galleries in \cite[Proposition~7.14,
Notation~7.15 and Lemma~7.18]{PDM} use successive positions
carrying the simple systems of the intervening Levis onto
one another. For this construction we can take the
Frobenius-compatible Tits lifts, the representatives
obtained by multiplying the pinned lifts of simple
reflections along reduced words. In the lifted gallery the choices of unipotent
coset above the initial parabolic of a fixed downstairs
gallery, subject to the return condition, form a torsor for the fixed points of the initial
Levi under the resulting twisted Frobenius. The geometric
form of \eqref{pre:trans} is a contracted product over this
finite group, also for nested parabolics. Rotating an initial
string of steps to the end applies \(F\) to those steps.
The lifted rotation transports the Levi action by the
corresponding based isomorphism. The rotations compose as
the strings do, and a full turn gives Frobenius with the
transport of the chosen lifts \cite[Proposition~7.19,
Definition~7.21(ii) and Lemmas~7.22--7.23]{PDM}. These
operations give isomorphisms on cohomology. We take a
common splitting power which fixes all chosen lifts and
acts trivially on the finite groups in the torsors. This
also fixes the coefficients.

For a strict relative gallery of length \(L\) with a
unipotent simple coefficient, \cite[Corollary~7.35]{PDM}
gives unipotent constituents, \(L\le i\le2L\) and \(j\le i\).
The trivial representation occurs only from the trivial
coefficient, once at \((2L,2L)\), and the Steinberg
representation only from the Steinberg coefficient, once
at \((L,0)\). The ordinary cases are
\cite[Propositions~3.3.14--3.3.15]{DMR}.

For ordinary galleries with every letter closed the variety
is smooth projective of dimension the number of letters
\cite[Proposition~2.3.5]{DMR}. For two such galleries, record
the position of the two flags while traversing the first
gallery and then the second. At a step of type \(s\) the
position \(x\) either stays fixed or becomes \(sx\) in the
first leg, \(xs\) in the second. The final position is
\(\theta\) of the initial one. This is the decomposition of
\cite[\S\S2.6, 3.3--3.5 and 3.26]{LusHomology} and
\cite[Proposition~3.4.2 and Remark~3.4.3]{DMR}.
The invariant classes in the product occur in even degrees
and are spanned by cycle classes. In particular in degree
\(2a\) the split Frobenius power acts on these invariants
by \(Q^a\) \cite[\S2.2, Proposition~2.1 and Corollary~2.2]{RouqMot}.
We will need the individual strata and their dimensions.

For strict words of lengths \(L,M\), invariants in the
tensor product of their compact cohomologies vanish below
total degree \(L+M\), and the eigenvalues on the invariants
are integral powers of \(Q\)
\cite[Proposition~3.4, Lemma~3.5 and Theorem~3.8]{Luslongest},
\cite[Proposition~3.3.2 and Lemma~3.3.3]{DMR}.
Each strict word has zero compact cohomology below its
length. For a given unipotent label, all shortest strict
words in which it occurs are reduced and represent minima
in a single twisted conjugacy class. They are also shortest
for the dual label. At that length \(m\) the label occurs
only in bidegree \((m,m)\). A strict word of length \(L\) can
contain this label in bidegree \((L,L)\) only if its Weyl
element is in that same class
\cite[Proposition~3.3.21 and Corollary~3.3.22]{DMR}.

We specify the conventions for the cell quotient recalled
in Section~\ref{pre:external}. Write \(j_w:O_w\to\mathcal B^2\)
for the inclusion of the position orbit. The standard,
costandard and intersection kernels \(D(w),D^*(w),L(w)\)
are respectively \(j_{w!},Rj_{w*},j_{w!*}\) applied to
\(K[N+\ell(w)]\). Convolution here includes a shift
\([-N]\). Forgetting Weil structures, \(D^*(w^{-1})\)
is the inverse of \(D(w)\). The functor of restriction to
the graph of \(F\) followed by cohomology sends the product
of standards for a word of length \(L\) to its compact
cohomology shifted by \([N+L]\), and admits the rotation
of factors with Frobenius transport
\cite[formula~(2), Propositions~2.4 and 3.1]{BDR}.
Theorems~4.1--4.2 there give invariance by twisted braid
conjugacy and the compact degree shift \(4N-2A_\rho\)
for the full twist, after forgetting the Weil action.

Over \(\mathbb F_Q\), multiply the alternating trace
function on pairs of flags by \((-1)^N\). The orbit
indicators are \(T_w\) at parameter \(Q\), and \(L(w)\)
maps to a nonzero multiple of the Kazhdan--Lusztig basis
element in the normalization \(Q^{-1/2}(T_s+1)\) for a
simple reflection \cite{KLgeometry}. On the Hecke
subquotient of a cell \(\mathfrak c\), write
\(r=a(\mathfrak c)\) and \(r'=a(w_0\mathfrak c)\).
In the convention of \cite[Remark~2.2 and proof of Theorem~4.2]{BDR}
these equal
\(N-A_\rho\) and \(a_\rho\), respectively. For
\(v=Q^{-1/2}\) and \(H_w=v^{\ell(w)}T_w\), the square
of \(H_{w_0}\) acts by \(v^{2(r'-r)}\)
\cite[Lemma~4.18, Definitions~4.19, 4.22 and Corollary~4.26 in the arXiv version]{EHfull}.
The geometric input on that quotient is the shift
\([-2r]\) of \cite[Theorem~1.1]{BDR}, in the convention
there for \cite[Remark~4.3]{BFO}. We prove the comparison
of the geometric isomorphism with Frobenius in
Section~\ref{half:fullsection}.

\subsection{The inputs to the categorical trace}\label{pre:trace}

We use the trace on categories admitting colimits in
Sections~\ref{gum:section}--\ref{sga:section}. Here are the
conventions and the results about it used in the proofs.
A presentable stable linear category is taken with its
enhancement, so that cones and natural transformations in
diagrams have their functorial meaning. A continuous functor
preserves colimits. By generators we mean objects generating
under shifts, cones and colimits. For compact generators the
compact subcategory is obtained by shifts, finite cones and
retracts. A rigid monoidal category in this application is
compactly generated with compact unit and dualizable compact
objects. A dualizable object admits evaluation and
coevaluation satisfying the triangle identities. We use
the corresponding bimodule adjunctions in
\cite[\S\S3.6.9--3.6.11]{GKRV}. Passing from bounded complexes
of an additive category of generators to ind-objects adjoins
filtered colimits. When mapping complexes between the generators
are in degree zero, the enhanced bounded homotopy category
of the generators describes their finite stable envelope
up to retracts \cite[Theorem~3.1.7]{EteveJordan}.

Fix a topological generator of
\(\pi_1^{\rm t}(\mathbb G_m)\), the tame fundamental group,
to identify the
characteristic-zero logarithmic coordinates on the torus.
We first use a finite splitting field \(k_0/\mathbb Q_\ell\)
containing a primitive root of unity of order the defining
characteristic. In the model of
\cite[\S1.4.1, Definition~2.4.1 and Theorem~2.4.12]{EteveGeneric}
assume \(X^*(T)/\mathbb Z\Phi_{\rm rt}\) torsion-free, where
\(X^*(T)\) is the character lattice and \(\mathbb Z\Phi_{\rm rt}\)
is the root lattice. The cocharacter lattice \(X_*(T)\)
gives the ring \(R=k_0[X_*(T)]^\wedge\), completed at
the augmentation before scalar extension to
\(K\otimes_{k_0}R\) \cite[\S2.1]{EteveJordan}. The
logarithm identifies \(R\) with a power series ring.
A Bott--Samelson bimodule is a product over \(R\) of the
bimodules \(B_s=R\otimes_{R^s}R\). After passing to the
fraction field each \(B_s\) splits into the graphs of
\(1,s\), with the right action on the graph of \(w\)
twisted by \(w\) \cite[\S3.6, Lemma~3.20]{EW}.
The argument for the completed ring is given in
Lemma~\ref{gum:balance-lemma}.

In the unipotent free monodromic category \(\mathcal H\)
the standard \(\Delta_x\) is extension by zero from the
\(x\)-stratum of the free torus local system shifted by
\(\dim T+\ell(x)\). The costandard \(\nabla_x\) uses
direct image. Each collection compactly generates. In this
normalization, after forgetting Weil structures,
\[
 \Delta_x^{-1}=\nabla_{x^{-1}},\qquad
 R\operatorname{Hom}(\Delta_x,\nabla_y)
                  ={\bf1}_{x=y}R[0].
\]
Here a zero coefficient means the zero complex.
We use the rigidity, standard filtrations and restriction
to a locally closed set of indices of
\cite[\S\S4.1--4.4]{EteveFM},
\cite[Lemma~3.1.6]{EteveJordan} and
\cite[Lemmas~2.4.23, 2.5.1 and Theorem~2.5.3]{EteveGeneric}.
For a union of cells closed in the Bruhat order one has
the extension and restriction triangles for it and its
complement. On a single stratum both extensions restrict
to the same local system. In a product
\(\Delta_x\Delta_y\) the indices of standard terms are
at least \(xy\), with a unique unshifted extremal term.
In a standard times a costandard or a costandard times a
standard they are at most \(xy\), with the corresponding
extremal term \cite[Lemmas~3.3.1 and 3.3.6--3.3.8]{Eteve}.
The versions in ordinary flag kernels use the common shift
\(N\) removed and will be applied with the specified Tate
twists.

Write \(\mathcal H_I\) for the monoidal subcategory
for the standard Levi, keeping its entire torus. A
based isomorphism carries the specified Borel pair and
simple roots to the corresponding ones. If \(c\) carries
the simple roots for \(J\) onto those for \(I\), conjugation
by \(\Delta_c\) on \(\mathcal H_J\) gives transport to
\(\mathcal H_I\) by \(\operatorname{Ad}(\dot c)\)
\cite[Lemma~5.5.4]{EteveJordan}. In the geometric trace use
\(\mathcal F=F_*\), the inverse of \(F^*\). In the bimodule model this is restriction of scalars
along the inverse of the map induced by \(F_*\) on
cocharacters. Thus on the endomorphism ring of the unit
it acts by the forward map, and on indices by \(\theta\) \cite[Definition~6.0.1]{EteveFM},
\cite[Lemmas~2.3.3 and 2.4.14]{EteveGeneric}. For a
monoidal automorphism \(\beta\), a subscript \(\beta\)
on a bimodule twists its right action, so \(X\cdot Y\)
becomes \(X\beta(Y)\). Thus the twisted trace is
\(\mathrm{HH}(\mathcal H,\mathcal H_\beta)\). The cyclic
bar diagram has multiplication faces and degeneracies
inserting the unit, with the twist at the seam between
the last and first factors. Its geometric realization is
the colimit of this simplicial diagram.

The equivalence with the derived category of unipotent
representations takes the trace of a standard to the
compact induction complex with its length shift. In the
Levi case the map is induced by inclusion and tensoring the
coefficient on the right by the standard for the relative
step \cite[Theorems~5.1.1, 5.1.3 and 5.5.1, Corollary~5.1.2
and Lemmas~5.5.6--5.5.7]{EteveJordan}. This is a comparison of
functors. We give the normalization and its compatibility
on the bar diagram in Section~\ref{gum:section}. We use
the filtration on the parabolic space in
\cite[Lemma~4.3.2(ii)]{EteveJordan} and the stable-parabolic
calculation in \cite[Lemma~3.3.8 and Proposition~3.3.9]{EteveGeneric}
as comparisons for the extra terms arising from a braid
in the twist.

For clarity, a bimodule from \(\mathcal A\) to \(\mathcal B\)
has a left \(\mathcal B\)-action and right \(\mathcal A\)-action.
Write products of bimodules over their common category.
If \(P\dashv Q\) with unit \(u\), counit \(e\) and a compatible
equivalence \(P A'\simeq B'P\) for the two coefficient
bimodules, its map on traces is the composite
\[
 \langle A'\rangle
  \xrightarrow{u}\langle QP A'\rangle
  \longrightarrow\langle QB'P\rangle
  \simeq\langle PQB'\rangle
  \xrightarrow{e}\langle B'\rangle .
\]
The brackets indicate Hochschild homology over the appropriate
category. Cyclicity, composition and the adjunction for the
reverse map with compatible mates are
\cite[\S\S3.2.4, 3.7.2 and 3.10.2--3.10.4]{GKRV},
\cite[Proposition~1.7.6 and Example~1.7.7]{GRV}.
Here a mate is obtained by inserting the unit of one
adjunction and applying the counit of the other.
For the adjoint assertion we require \(u,e\) to have
continuous bimodule right adjoints and the mate
\(A'Q\to QB'\) to have a continuous right adjoint.
The reverse map uses that right adjoint \(QB'\to A'Q\).
In our application \(A',B'\) are invertible and the mate
is an equivalence. We check
the required identifications of these maps and the
continuity of their adjoints for our twists in
Lemma~\ref{gum:diagonal}.

Finally let \(D=W_IxW_I\) with \(x\) shortest in \(D\).
Set \(J=I\cap xIx^{-1}\) and let \(W_I^J\) denote the
shortest representatives for \(W_I/W_J\). Each member
of \(D\) is uniquely \(uxv\), \(u\in W_I^J,\ v\in W_I\),
with additive lengths \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. This parametrization is used on
both the standard and the costandard objects.

\subsection{Generic degrees, torus characters and restriction}
\label{pre:degrees}

We record the formulas with the field size as variable \(X\).
For a partition \(\lambda\vdash n\) put \(N=\binom n2\) and let
\(h_{ij}=\lambda_i-j+\lambda'_j-i+1\) be the hook length of a box.
Write \(\varepsilon=1\) for \(\mathrm{GL}_n\) and \(-1\) for
\(\mathrm{GU}_n\). The label \(\rho_\lambda\) has generic
degree \(P_\lambda\) with
\[
 P_\lambda(X)=X^{n(\lambda)}
 \frac{\prod_{j=1}^n(X^j-\varepsilon^j)}
      {\prod_{(i,j)\in\lambda}(X^{h_{ij}}-\varepsilon^{h_{ij}})},
 \qquad (a_\lambda,A_\lambda)=(n(\lambda),N-n(\lambda')) .
\]
For the symmetric-group character \(\chi_\lambda\) of \(S^\lambda\),
the coefficient of \(\rho_\lambda\) in \(R_w\) is
\(\chi_\lambda(w)\) in split type and
\(\epsilon_\lambda\chi_\lambda(ww_0)\) in unitary type, with
\(\epsilon_\lambda\in\{1,-1\}\) independent of \(w\)
\cite{LSunitary}, \cite[(4.2), (5.5)]{DVV}.

The sign will be fixed as \(\epsilon_\lambda=(-1)^{A_\lambda}\)
in Lemma~\ref{half:anchor}.

For a symbol \(Z\) of rank \(m\) with \(l\) entries, list the entries
as \(x_1,\ldots,x_l\), retaining their rows. Put
\[
 Q_h=\prod_{j=1}^h(X^{2j}-1),\qquad
 c_l=\sum_{\substack{0<i<l\\i\equiv l\bmod 2}}\binom i2 .
\]
Set \(H_m=1\) in \(B,C\) and at rank zero, and
\(H_m=X^m+1\) or \(X^m-1\) in positive rank in split or
twisted \(D\), respectively. For entries \(i,j\) set
\(\eta_{ij}=1\) in the same row and \(-1\) in different rows.
Put \(h_Z=\lfloor(l-1)/2\rfloor\) for unequal rows and
\(h_Z=l/2\) for equal rows. Each individual label has degree
\[
 2^{-h_Z}X^{-c_l}\frac{Q_m}{H_m\prod_i Q_{x_i}}
 \prod_{i<j}\bigl(X^{\max(x_i,x_j)}
                  -\eta_{ij}X^{\min(x_i,x_j)}\bigr).
\]
These are the classical degree products
\cite[\S4.4]{GeckMalle}, \cite[pp.~467, 471, 476]{Carter},
\cite[(10.2)--(10.4)]{CravenII}.
Both labels of an equal-row symbol of positive rank have the same exponents.

For a simple equal-parameter Hecke character \(E\), take
\(a_E,A_E\) from its generic degree. The full twist acts by
\(u^{2N-a_E-A_E}\) at parameter \(u\), now with \(N=|\Phi^+|\).
For a diagram-stable \(E\), a nonzero coefficient of \(\rho\)
in \(R_{\widetilde E}\) implies
\((a_E,A_E)=(a_\rho,A_\rho)\)
\cite[Corollary~4.20]{BM97},
\cite[\S3.3.23 and proof of Proposition~3.3.27]{DMR}.
For a splitting Frobenius power with field size \(Q\), eigenvalues
on a fixed label in ordinary positive galleries lie in
\(\zeta_\rho Q^{\mathbb Z+e_\rho/2}\), with \(\zeta_\rho\) a root
of unity and \(e_\rho\in\{0,1\}\) independent of word and degree
\cite[Corollary~3.3.4]{DMR}.

\smallskip
\noindent\emph{Signed torus characters.}
Use the signed permutation group \(W(B_m)\) and its subgroup
\(W(D_m)\) with an even number of sign changes. A cycle of the
underlying permutation is positive or negative according to
the product of its coordinate signs. In even orthogonal type one
evaluates on the coset of sign parity zero in the split case
and one in the twisted case. For a symbol \(Z\), let \(f_Z\)
be the sum of the coefficients of its labels in the torus
character at a given coset element. Group the labels by
the multiset of all entries in the two rows at a common
shift. The two labels at equal rows form separate singleton
families, although \(f_Z\) uses their sum. Let \(\Omega\) be the
set of single entries, \(s=|\Omega|\), \(r=\lfloor s/2\rfloor\),
and \(M\) the single entries in the second row. In the increasing
list of \(\Omega\) numbered from one, take \(M_0\) at the even
indices for odd \(s\) and the odd indices for even \(s\).
For an \(r\)-subset \(J\) place its entries in the second row,
the other single entries in the first, and each double entry
in both rows. Read the rows as beta-sets of a bipartition.
Let \(\xi_J\) be the corresponding irreducible character of
\(W(B_m)\), induced from the two Specht factors with the
product of coordinate signs on the second part. With
\(\triangle\) denoting symmetric difference, the uniform
character formula is
\[
 f_Z=2^{-r}\sum_{|J|=r}
 (-1)^{|(M\triangle M_0)\cap(J\triangle M_0)|}\xi_J .
\]
For equal rows of positive rank the two individual functions
are the two constituents of the restriction to \(W(D_m)\).
The vacuum function is one
\cite[\S\S4.5--4.6, 4.18, 4.21 and Theorem~4.23]{LusChars},
\cite[\S4 and proof of Theorem~8.1]{LTT}.

Removing a signed cycle from the argument of \(f_Z\) gives a
recursion on these functions. For a positive cycle of length
one, sum over all removals of a one-hook. For a negative cycle
of length \(b\) remove \(y\) from row \(V\) and insert
\(x=y-b\ge0\) at a vacancy in the other row \(U\), with sign
\[
  (-1)^{1+{\rm def}(Z)+
          \#\{u\in U:u<x\}+\#\{v\in V:v<y\}} .
\]
Sum over choices of the departing row, retaining both
contributions even when the resulting unordered symbols agree.
Evaluate the new function on the remaining cycles. In type
\(D\) a negative removal switches the form. The empty permutation
at rank zero contributes one. This is the uniform form of
Asai's rule
\cite[Theorem~1]{MalleAsai},
\cite[\S2.3, Theorem~4.8 and Remark~4.10]{LTT}.
In the signed types here, distinct unipotent labels have
distinct uniform projections. See Lemma~\ref{rwt:gram}
below and compare \cite[Proposition~6.3]{DMparam}.
The fork involution of \(D_m\), \(m\ge4\), interchanges
the labels at each equal-row symbol and fixes the other
unipotent labels. The graph involution of \(A_3\) fixes
all of them \cite[Proposition~3.7]{MalleHeight}.

\begin{example}[Two choices of row]
In split \(D_2\) take \(Z=(\{1\},\{1\})\) and two negative
cycles of length one. With either choice of the first row
to remove from, \(1\) moves to \(0\) and the sign is
\(-1\). The remaining symbol is \((\{0,1\},\varnothing)\)
up to row order. The available removal sends \(1\) to \(0\)
in the empty row and has sign \((-1)^{1+2+1}=1\).
Thus \(f_Z=-2\). Indeed, the signed character here is
induced from two one-coordinate factors, one carrying the
sign, and has value \(-2\) on the central sign change.
The two equal-row labels each contribute \(-1\).
\end{example}

In \(\mathrm{GU}_n(q)\) for \(n\ge2\), restriction along an isotropic line to
\(\mathrm{GL}_1(q^2)\times\mathrm{GU}_{n-2}(q)\) removes a
two-hook in all possible ways with multiplicity one. The labels
with no such removal are the staircases
\cite[Lemma~4.10 and Corollary~4.11]{DVVU}.

\subsection{Cycle data and the character comparisons}\label{pre:cycles}

We collect the combinatorial and character inputs needed
for the different cycle lengths.

First, the rim-hook graph has partitions as vertices and
edges for single \(d\)-hook additions. On the vector space
with orthonormal basis the partitions, let \(U_d\) be its
up operator, with every edge having coefficient one,
and \(D_d=U_d^{\mathsf t}\). Then
\[
                    D_dU_d-U_dD_d=d\,\mathrm{Id}.
\]
Indeed the \(d\)-quotient identifies each component with
a product of \(d\) copies of the Young graph, the graph
of one-box additions. The numbers of common successors and
predecessors of two different diagrams there agree, since
the two boxes can be exchanged. For one diagram the number
of addable corners exceeds that of removable corners by
one. Distinct factors commute. See
\cite[\S\S4.1--4.2]{vLeeuwen} and, for the empty core,
\cite[Theorem~1.2 and Corollary~1.5]{FominStanton}.

A \(d\)-split Levi is the centralizer of a torus of
cyclotomic type \(\Phi_d\), meaning its order polynomial
is a power of the \(d\)-th cyclotomic polynomial. It is
minimal when one uses a Sylow torus of this type, with
the full multiplicity in the order polynomial. For such
a Levi \(L\) the unipotent character form of Mackey gives
\[
                  {}^*R_L^G R_L^G
    =\sum_{a\in N_G(L)^F/L^F}\mathrm{ad}(a).
\]
In particular the squared norm on a simple unipotent
coefficient is its stabilizer order in the relative Weyl
group. This group is computed on the Weyl side by the
normalizer of the Levi coset modulo the Levi Weyl group
\cite[Proposition~1.24(3), Theorems~1.35(2) and~3.2]{BMM}.
For the cycle normalizers below we use
\(G(e,1,r)=(\mathbb Z/e\mathbb Z)^r\rtimes S_r\), the
permutations and independent rotations of \(r\) cycles
with rotation group of order \(e\). In the even signed
group one must also impose the total sign condition. For the unitary words
and the maximal cases see \cite[\S10, Lemmas~10.5--10.8
and Theorems~10.9 and~10.11]{PDM}. The character argument
for an exchanged negative cycle in \(B,C\) is in
\cite[\S5, proof of Proposition~4]{MalleAsai}. For a
relative braid whose \(d\)-th twisted power is the \(k\)-th
power of the relative full twist, the eigenvalues on the
Levi-trivial part of a stable generic Hecke module \(E\)
are roots of unity times \(u^{k(2(N-N_I)-a_E-A_E)/d}\),
where \(N_I\) counts positive roots of the Levi. This follows
by taking powers and using the trivial Hecke character on
the Levi \cite[Lemma~9.3 and Proposition~9.4]{PDM}.
Section~\ref{rwt:section} uses arbitrary local labels.

In the signed types put \(\delta=1\) in \(B,C\) and
\(\delta=0\) in \(D,{}^2D\), and put \(\kappa_\delta=2^{1-\delta}\).
For a negative cycle list
\(\lambda=(\lambda_1\ge\cdots\ge\lambda_r>0)\) of total size
\(n\), the minimum of the twisted class is
\[
           n-r+\delta r+2\sum_{i=1}^r(i-1)\lambda_i .
\]
The pair roots and the coordinate roots give the two
separate bounds of \cite[Lemmas~3.2--3.3]{HartRowley}.
One attains them simultaneously by placing the equal-size
blocks in increasing order and sorting within a block of
size \(b\) cycles by \(\sin(\phi_j+i\pi/b)\) for
\(0\le i<b\), with distinct increasing phases
\(0<\phi_j<\pi/(2b)\). On that order each cycle advances
\(i\) by one and changes sign on return
\cite[Lemma~4.1]{ZDisjoint}. An increasing Bruhat step is
\(y\mapsto s_\alpha y\) with \(\alpha,y^{-1}\alpha\)
positive \cite{Bjorner}. Its change on a dominant vector
\(v\) is
\[
 \langle yv-s_\alpha yv,v\rangle
  =2\langle v,\alpha\rangle\langle v,y^{-1}\alpha\rangle/
     \langle\alpha,\alpha\rangle\ge0
\]
as in \cite[(4.7)]{ZDisjoint}.

\subsection{Two concentration results for comparison}\label{pre:periodic}

For a relative step \(c\) preserving the based Levi after
Frobenius, put \(\gamma=c\theta\) in the Weyl coset. The
open face for \(I\) consists of the dominant vectors
pairing to zero with the simple roots in \(I\) and
positively with all others. Write \(\pi_I\) for the full
twist of \(W_I\). Suppose
\[
      (\mathbf c\theta)^d=(\pi\pi_I^{-1})^k\theta^d,
      \qquad \theta^d(I)=I,\qquad
      \zeta=\exp(2\pi\mathrm i k/d).
\]
Non-extendability, as defined in the introduction, is
equivalent to the absence of the eigenvalue \(\zeta\) on
the span of the Levi roots for every member of
\(W_I\gamma\) \cite[Theorem~8.3(iii)--(iv)]{PDM}.
If the root is non-extendable, \(2k\le d\), and
\(\gamma+\gamma^{-1}\) has an eigenvector in the open
face for \(I\), the endomorphism complex over \(K\Gamma\)
of the full parabolic cover for this reduced representative
is concentrated in degree zero
\cite[Lemma~3.2.5 and Theorem~3.5.2]{Eteve}. For the normalizer step in Lemma~3.2.5 there, the precise
relation needed is
\[
       N_W(V)=N_W(W_I\gamma)\subseteq N_W(W_I),
       \qquad V=\ker(\gamma-\zeta).
\]
Indeed the pointwise stabilizer of \(V\) is \(W_I\) by
non-extendability and \cite[Theorem~8.3 and Lemma~8.7(i)]{PDM}.
Normalizing \(V\) normalizes its pointwise stabilizer.
The vanishing statement concerns the entire cover, so it controls derived Hom
between any two direct summands after forgetting the
finite Levi action.

There is another comparison with the filtration in
\cite[\S27, Lemma~27.1 and Corollary~27.2(ii)]{BZhang}.
Let \(V_u\), \(u\in W_I\), be the compact cohomology of
the full Borel cover of the inner group. For an \(F'\)-stable Borel pair with unipotent radical
\(U'\) and Frobenius \(F'\) this
cover is the variety of \(gU'\) with
\(g^{-1}F'(g)\in U'\dot u U'\). Its quotient by the finite
torus gives the ordinary variety \(X_{F'}(u)\). For every
unipotent label the isotypic part of \(V_u\) equals the
one on \(X_{F'}(u)\). Indeed the dual label has nonzero multiplicity in some
\(R^{L_I}_T(1)\), by duality in \cite[Theorem~4.2]{DL},
hence occurs in a trivial-torus summand of a full cover. By \cite[Theorem~6.2]{DL} the
diagonal invariants pairing such a trivial-torus occurrence
with any nontrivial torus character on the cover vanish in
every degree. Here geometric conjugacy of two torus
characters means conjugacy after norm pullback to a common
finite field extension. A norm on rational points of a
torus is onto, by Lang's theorem, so a nontrivial character
cannot become trivial. For instance, for an extension of
degree \(e\), choose \(y\) with \(F'^e(y)y^{-1}=a\)
for the prescribed \(F'\)-fixed \(a\). Then
\(F'(y)y^{-1}\) is \(F'^e\)-fixed and has norm \(a\).

Write \(R\) for the unshifted relative induction and
\(M\) for a projective module for the finite Levi, automatic
for coefficients in \(K\). Here \(F_c=\operatorname{Ad}(\dot c)F\) on \(L_I\).
Suppose a vector \(v\) in the open face satisfies
\((\gamma+\gamma^{-1})v=(\zeta+\zeta^{-1})v\) and the
\(\zeta\)-space of \(\gamma\) fixed by \(W_I\) is a maximal
\(\zeta\)-eigenspace in the Weyl coset in the complexified
reflection representation. The cited corollary
asserts a filtration of \(R\operatorname{Hom}_\Gamma(RM,RV_u)\)
with terms
\[
      R\operatorname{Hom}_{L_I^{F_c}}(M,V_{x^{-1}ux})
\]
for the shortest representatives \(x\) of the normalizer
of that space modulo \(W_I\). Section~\ref{sgm:section}
explains the implication for a separated signed block.
Our proofs will not depend on the filtration in that preprint.

\section{Central quotients and relative induction}\label{iso:section}

We need the comparison of induction functors, their
adjoints and their filtrations for the categorical
realization in \cite[\S1.4.1]{EteveGeneric}. Its connected-centre
hypothesis means that the character lattice modulo the
root lattice is torsion-free.

Let \(p:G_1\to G_2\) be an equivariant central quotient of connected
reductive groups with Frobenius maps \(F_1,F_2\). The kernel may
contain a torus or an infinitesimal subgroup. Fix corresponding
Borel pairs. In particular the Weyl groups with diagram action
are identified. Write \(\Gamma_a=G_a^{F_a}\), for \(a=1,2\).
For a finite group of rational points \(H\) let \(\mathcal U(H)\)
be the full subcategory of finite-dimensional \(KH\)-modules
all of whose constituents are unipotent. Write \(\mathcal D(H)\)
for its bounded derived category. We use the natural categories of
complexes, so that a filtration of functors means a finite sequence
of exact triangles of functors.

\begin{proposition}[Transport through a central quotient]\label{iso:main}
Restriction along \(p\) is an equivalence
\[
 E_G:\mathcal U(\Gamma_2)\xrightarrow{\ \sim\ }\mathcal U(\Gamma_1).
\]
Let \(\mathbf c\) be a relative word as in
\eqref{pre:trans}, and let \(L_a\) be the corresponding Levi groups
with twisted Frobenius \(F_{a,c}\). Write \(E_L\) for the analogous
restriction on the Levi groups and use the same letters for the
derived equivalences. If \(R_{a,\mathbf c}\) denotes compact relative
induction with this word, then
\begin{equation}\label{iso:square}
 E_G R_{2,\mathbf c}\simeq R_{1,\mathbf c} E_L,\qquad
 E_L R_{2,\mathbf c}^{R}\simeq R_{1,\mathbf c}^{R} E_G ,
\end{equation}
where \(R^R\) denotes the right adjoint. The first isomorphism
respects a common power of Frobenius. The comparison is compatible
with successive relative steps and with automorphisms commuting
with \(p\) and the rational structures and transporting the
Borel pairs, words and lifts. The adjoints are taken on the
unipotent categories. In particular a functor
filtration of \(R_{2,\mathbf c}^R R_{2,\mathbf c}\) transfers
with its graded functors to the corresponding composite for
\(G_1\).
\end{proposition}

\begin{proof}
First consider complete flags. A parabolic in \(G_1\) is the
inverse image of the corresponding parabolic in \(G_2\).
The induced maps on their flag spaces are isomorphisms, as is
seen by taking the quotients as fppf sheaves. They identify relative
positions, gallery varieties and actions via \(p\). In particular
restriction carries \(R_w^{(2)}\) to \(R_w^{(1)}\) in the notation
of virtual characters.

To check that restriction preserves irreducibility, let \(C\) be
a closed gallery for a word of simple letters, allowing equality
at every position. It is smooth and projective. Indeed the
iterated panel correspondence is smooth over either end and the
differential of \(F_a\) vanishes, giving transversality at the
graph. Thus \(H^i(C)\) is pure of weight \(i\).
By \cite[Corollary~3.3.8(i)]{DMR}, with the same extensions on
the two Weyl groups as in \eqref{p3:dmr}, its character, up to
\((-1)^i\), is the coefficient of \(v^{i/2}\) in the weighted
character obtained using \(1+T_s\) at each step. In particular
it is a linear combination of the \(R_w^{(a)}\) with coefficients
independent of \(a\). Orthogonality gives
\[
 \big\langle R_x^{(a)},R_y^{(a)}\big\rangle_{\Gamma_a}
       =\#\{z\in W:zx=y\theta(z)\}.
\]
It follows that for the direct sum \(V_a\) of the cohomology
in all degrees of any finite list of closed galleries one has
\[
 \operatorname{End}_{\Gamma_2}(V_2)
    \subseteq \operatorname{End}_{\Gamma_1}(V_1),
 \qquad
 \dim\operatorname{End}_{\Gamma_2}(V_2)
    =\dim\operatorname{End}_{\Gamma_1}(V_1).
\]
Here the underlying vector spaces have been identified. All
constituents are unipotent. A single finite list suffices for
all the unipotent labels of both groups. Take a reduced word for
every \(w\), and all closed subwords. Inclusion-exclusion on the
equality divisors expresses \(R_w^{(a)}\) in their cohomologies.
The endomorphism algebras above coincide. Taking the corners
between simple summands in \(V_2\) proves full faithfulness on
simples, including that each restriction is simple. Since \(V_1\)
contains every unipotent simple, this also proves essential
surjectivity. This part of the proof applies without change to
\(p:L_1\to L_2\) and \(F_{a,c}\), upon taking compatible lifts
of the steps. Choose Tits lifts in the first group
\cite[Proposition~7.14]{PDM} and map them to the second.
A change by a torus element is absorbed by a Lang correction
on the torus \cite{Lang}, which can likewise be chosen in
the first group and mapped to the second for compatible changes.

We next compare the functors geometrically. Write
\(\Lambda_a=L_a^{F_{a,c}}\), \(\varphi:\Lambda_1\to\Lambda_2\)
for the map on fixed points, and \(Y_a\to X\) for the lifted
relative galleries over the common partial-flag gallery.
These are right \(\Lambda_a\)-torsors
\cite[Lemma~7.18]{PDM}. Applying \(p\) to all the flags with
unipotent frames gives a morphism \(p_Y:Y_1\to Y_2\) over \(X\).
For example the condition \(g^{-1}F_1(g)\in
U_1\dot c_1 F_1(U_1)\) maps to the corresponding condition in
\(G_2\), and the same holds at each intermediate step.
There is an isomorphism of right \(\Lambda_2\)-torsors
\begin{equation}\label{iso:contract}
  Y_1\times^{\Lambda_1}\Lambda_2 \longrightarrow Y_2,\qquad
          [y,l]\longmapsto p_Y(y)l ,
\end{equation}
where \((ya,l)\sim(y,\varphi(a)l)\).
Indeed, after an \'etale local choice of \(y\) over \(X\), use
\(p_Y(y)\) for the second trivialization. The map is the identity
on the \(\Lambda_2\) coordinate. This argument requires no
surjectivity on rational points. It is \(\Gamma_1\)-equivariant
and compatible with a common power \(F^e\) fixing all choices
and both finite groups \(\Lambda_a\) pointwise. Indeed if
\(F^d\) fixes the product lift \(\dot c\), then
\(h=\dot c F(\dot c)\cdots F^{d-1}(\dot c)\) belongs to the
finite group \(G^{F^d}\). For \(e\) divisible by
\(d\,\mathrm{ord}(h)\) we get \(F_c^e=F^e\) on the Levi.
Take a common multiple for all the data.

For a left \(K\Lambda_2\)-module \(M\), the local system on \(X\)
associated to \(Y_2,M\) is consequently the one associated to
\(Y_1,\operatorname{Res}_{\varphi}M\). Taking compact cohomology
gives the first isomorphism of \eqref{iso:square}. This is functorial
in \(M\), also for complexes, since descent uses exact tensor
products over semisimple group algebras. The functors carry
unipotents to unipotents independently of this comparison
by \cite[Corollary~7.35(i)]{PDM}. Here and at subsequent
uses we take the splitting power in that corollary divisible
by the common exponent fixed above and large enough to act
trivially on the finite Levi group. In particular every
coefficient character is stable under this power.

Taking mates under adjunction gives the second isomorphism of
\eqref{iso:square}. Equivalently, for \(M\) on the Levi side
and \(N\) on the group side, apply successively the equivalences,
adjunction and the first comparison to
\(\operatorname{RHom}(E_LM,E_L R_{2,\mathbf c}^R N)\).
The result is \(\operatorname{RHom}(E_LM,R_{1,\mathbf c}^R E_G N)\).
The same argument works for left adjoints. For two successive
steps the contracted-product maps of \cite[Proposition~7.19]{PDM}
are induced by multiplication of frames. Applying \(p\) commutes
with that multiplication, so the one-step comparisons give the
comparison for the composite. Equivariance for compatible
automorphisms follows directly from \eqref{iso:contract}.
Conjugate a filtration by the exact equivalence \(E_L\) and
its inverse. The two isomorphisms identify its total functor and
identify each graded functor given by these operations. This proves
the assertion.
\end{proof}

\begin{corollary}\label{iso:adjoint}
For the relative inductions and their adjoints one can work in the
adjoint ambient group, keeping the entire torus of that group in
every standard Levi. Based diagram actions on the adjoint side
transport to actions on the unipotent categories. When a diagram
action exists on both sides and is compatible with the quotient,
this transport agrees with its geometric action.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{iso:main} to \(G\to G/Z(G)\), where the
centre is taken scheme-theoretically. In the adjoint root datum the
simple roots form a basis of the character lattice. The root lattice
of a standard Levi is spanned by a subset of that basis, so that
the torsion-free condition holds at every stage. Any additional
central torus in a direct product contributes just the trivial
unipotent label. If the automorphism is available only on the
adjoint side, conjugating its exact functor by the equivalence
defines the stated action. When both actions are defined, their
compatibility follows from the automorphism assertion of the
proposition.
\end{proof}

We use the same labels under these identifications. This convention
can also be made by going from a matrix group to the adjoint group
and then pulling back to a different group. The common quotient
identifies all ordinary probes and all degrees. In particular the
comparison does not depend on a single-cycle formula or on any
assumption about cancellation in an Euler characteristic.

\begin{example}[A central quotient on rational flags]
For odd \(q\) take \(\mathrm{SL}_2\to\mathrm{PGL}_2\).
The determinant modulo squares of a projective matrix
is well defined. A matrix of nonsquare determinant is
therefore outside the image on rational points.
Both groups act doubly transitively on the \(q+1\)
rational points of the same projective line. In fact one
can rescale the first of two independent spanning vectors
to obtain determinant one. The permutation character has
squared norm two, by counting orbits on ordered pairs.
Its complement to the constants is thus irreducible for
both groups. This identifies the two unipotent labels of
the empty gallery under restriction even though the index
of the image is two.
\end{example}

\section{Signed coordinates and minimum lengths}\label{ord:section}
In the signed cases we use split \(B_n,C_n\) and the two forms
of \(D_n\) given by a sign change on the first coordinate or by
the identity. We allow \(n\ge1\) for \(B,C\) and \(n\ge4\)
for the ambient simple type \(D\), with the standard graph
involution in the twisted case. Smaller orthogonal ranks occur
inside Levi subgroups. The root system \(D_2\) has two components,
\(D_3\) has type \(A_3\), and ranks zero and one have empty
root systems.

\subsection{Two sign cosets and their inversion sets}\label{ord:conventions}

Let \(\widehat W_n\) act on an orthonormal basis by signed
permutations \(y(e_i)=\eta_i e_{\sigma(i)}\). Write
\(\operatorname{par}(y)=\prod_i\eta_i\) and take \(t\) to
negate \(e_1\). Use \(\delta=1\) in \(B,C\) and \(\delta=0\)
in \(D\). In both cases count inversions on
\[
 \Phi_\delta^+=
  \{e_j\pm e_i:1\le i<j\le n\}
   \ \cup\ \{e_i:1\le i\le \delta n\}.
\]
Only the direction of a root matters, so the coordinate
roots suffice also in \(C\). For \(\delta=1\) use
\(W=\widehat W_n\). For \(\delta=0\) use \(W=\ker(\operatorname{par})\)
and consider \(Wt^\epsilon\), where \(\epsilon=0,1\)
specifies the split or twisted form. Set \(\epsilon=0\) in
\(B,C\). At rank zero use just the identity, with \(\epsilon=0\).

Write \(\theta=\operatorname{Ad}(t^\epsilon)\) on \(W\).
The element \(g=wt^\epsilon\) records the twisted class
of \(w\) by ordinary \(W\)-conjugacy. Within a coset write
\(\le_\delta,\ell_\delta\) for Bruhat order and length
after removal of \(t^\epsilon\) on the right. In \(D\),
\(t\) preserves positive roots, so \(\ell_\delta(g)\)
is exactly the number sent to negative roots by \(g\).
Likewise the reflection description of Bruhat order
\cite{Bjorner} gives the increasing steps generating it,
\begin{equation}\label{ord:step}
       y\longmapsto s_\alpha y,\qquad
       \alpha,\ y^{-1}\alpha\in\Phi_\delta^+ .
\end{equation}
Here \(s_\alpha\) is the reflection in the root \(\alpha\).

A cycle of length \(b\) and sign product \(\eta\) contributes
\(X^b-\eta\) to the characteristic polynomial. Thus in the
elliptic case all cycles are negative. Each can be put in
a form with just its last arrow negative by changing basis
signs. The lengths determine the class even under conjugacy
by \(W\) in type \(D\). Indeed a conjugator of odd parity
can be corrected by the action on one cycle alone, which
centralizes the element and has odd parity. The number of
cycles in this type is congruent to \(\epsilon\) modulo two.

\subsection{A length formula adapted to induction}\label{ord:angles}

Use \(u_b\) copies of a cycle of length \(b\) on a block
of \(b u_b\) coordinates, with longer lengths on later
blocks. The number of preceding coordinates and cycles are
respectively
\[
 M(b)=\sum_{a<b} a u_a,\qquad k(b)=\sum_{a<b}u_a .
\]
We need two orders within a block. One places the cycles
on consecutive intervals, with a negative arrow from
the first index of each interval to its last and all other
arrows going back one place. In the other order choose
\(h=\pi/b\) and \(0<\phi_1<\cdots<\phi_{u_b}<h/2\).
Order the pairs \((j,c)\), \(0\le j<b\), \(1\le c\le u_b\),
by increasing coordinate of the vector
\begin{equation}\label{ord:sines}
                  v_{j,c}=\sin(\phi_c+jh).
\end{equation}
The angles are distinct in \((0,\pi)\), and two cannot
sum to \(\pi\) since \(0<\phi_c+\phi_{c'}<h\).
Use the action
\begin{equation}\label{ord:choice}
 e_{j,c}\longmapsto
 \begin{cases}
       e_{j+1,c}&j<b-1,\\
       -e_{0,c}&j=b-1 .
 \end{cases}
\end{equation}
Call this the angular order. Writing \(g\) for this action
and \(v(s)_{j,c}=\sin(\phi_c+jh-s)\), with \(v=v(0)\), the addition formulas
give
\begin{equation}\label{ord:rotate}
     v(s+h)=gv(s),\qquad
     (g+g^{-1})v=2\cos(h)\,v .
\end{equation}

\begin{lemma}\label{ord:minimum}
Both orders give minima, independently at each length.
For \(\lambda_1\ge\cdots\ge\lambda_r>0\) the
minimum is
\[
  \sum_{i=1}^r(2i-1)\lambda_i-(1-\delta)r
   =\sum_{b:u_b>0}\bigl(bu_b^2-(1-\delta)u_b+2M(b)u_b\bigr).
\]
\end{lemma}
\begin{proof}
The minimum and its attainment for angular order are
\cite[Lemma~4.1]{ZDisjoint}. For the lower bound, \cite[Lemmas~3.2--3.3]{HartRowley}
count the pair roots and coordinate roots separately.
The angular argument works also in ranks
one, two and three for \(D\), with no internal roots at
rank one. The empty list has length zero. To see that
the other order can be substituted on any block, count the
inversions on a single interval of size \(a\). Its first
index moves past the other \(a-1\) and is the only one
that changes sign, giving \(a-1+\delta\). Between two
intervals the absolute order is preserved, and each index
in the earlier interval gives two inversions with the
unique negative index in the later one. Thus the pair
contributes twice the smaller size. The mixed contribution
between different blocks is \(2M(b)u_b\) for the block
of size \(bu_b\) against all earlier blocks in either
order, since each cycle has one negative index.
\end{proof}

We say that the list of cycles is \emph{separated} if for every
occurring \(b\)
\begin{equation}\label{ord:separation}
 b>M(b)
 \quad\text{or}\quad
 \bigl(\delta=0,\ b=M(b),\ k(b)\text{ even}\bigr).
\end{equation}
For a single outer block with a smaller-coordinate space \(I\),
extend the vector \(v\) of \eqref{ord:sines} by zero on \(I\).
It is dominant, and the roots orthogonal to it are precisely
the roots on \(I\). Along any step \eqref{ord:step} the function
\(f(y)=\langle yv,v\rangle\) satisfies
\begin{equation}\label{ord:loss}
 f(y)-f(s_\alpha y)
     =\frac{2\langle v,\alpha\rangle\langle v,y^{-1}\alpha\rangle}
             {\langle\alpha,\alpha\rangle}\ge0 .
\end{equation}
This is the reflection identity of \cite[(4.7)]{ZDisjoint}. At equality the step
multiplies on the left or right by a reflection supported on \(I\),
since \(s_\alpha y=y s_{y^{-1}\alpha}\).

\begin{example}[The equality of lengths and shorter sum]
For the list \(2,1,1\) there are two shorter cycles with
\(M(2)=2\). The number of pair inversions at a minimum is
\(4-3+2(1+2)=7\). With three coordinate inversions the
length in \(B_4,C_4\) is ten. In the odd coset for \(D_4\)
the length is seven, and equality is permitted in
\eqref{ord:separation} because \(k(2)=2\). By contrast,
\(2,1,1\) fails the test in \(B_4,C_4\).
\end{example}

\section{Pair galleries and the full Frobenius action}
\label{sem:section}
The scalar action and the role of invariant cycle classes
are closely related to the results of Rouquier
\cite[Proposition~2.1 and Corollary~2.2]{RouqMot} and
\cite[Corollary~3.3.4]{DMR}. We give the flag-pair argument
in a form that also controls the weight filtration after
restriction to open strata.

Write $K=\overline{\mathbb Q}_{\ell}$, with $\ell$ different from the defining
characteristic. Let $G$ be connected reductive, let $F$ define an
$\mathbb F_q$-structure, and put $\Gamma=G^F$. Choose an $F$-stable Borel pair
$(B,T)$ and $\delta>0$ for which $F^\delta$ is split on the based root datum.
Write $Q=q^\delta$ and $\Phi=(F^\delta)^*$, so that $\Phi$ acts by $Q$ on
$K(-1)$. Cohomology is geometric. A gallery of type
$\mathbf s=(s_1,\ldots,s_m)$, with $s_i$ simple, has flags
$(B_0,\ldots,B_m)$ with $B_m=F(B_0)$. The closed gallery $C(\mathbf s)$
allows position $1$ or $s_i$ at every step. In $X(\mathbf s;J)$ the
position must equal $s_i$ for $i\in J\subseteq\{1,\ldots,m\}$.
In particular $J$ may be empty or full. The empty gallery is the finite
set of rational flags.

We use the pair stratification of
\cite[\S\S2.6, 3.3--3.5 and 3.26]{LusHomology} in the
form of \cite[Proposition~3.4.2 and Remark~3.4.3]{DMR}.
We record the dependence on the individual steps, which
will also enter the estimate for open galleries.

For two closed galleries $C=C(\mathbf s)$, $D=C(\mathbf t)$ of lengths
$m,n$, display a pair of galleries as a path of pairs. First move along
$\mathbf s$ keeping the second flag fixed, then along $\mathbf t$ keeping
the first flag fixed. Let $x_i$ denote the relative position of the pair
at step $i$, including its initial position $x_0$.
Call $\mathbf x=(x_0,\ldots,x_{m+n})$ admissible if
\[
 \begin{aligned}
 x_i&\in\{x_{i-1},s_i x_{i-1}\} &&(1\le i\le m),\\
 x_{m+j}&\in\{x_{m+j-1},x_{m+j-1}t_j\} &&(1\le j\le n),\\
 x_{m+n}&=F(x_0).
 \end{aligned}
\]
Put $d(\mathbf x)$ equal to the number of choices of the longer of
the two alternatives, and $S_{\mathbf x}\subset C\times D$ equal to the
locus with these positions. The positions do not record whether the
moving flag stayed in place.

\begin{theorem}\label{sem:main}
The loci $S_{\mathbf x}$ for admissible $\mathbf x$ stratify $C\times D$.
Each is nonempty, smooth of pure dimension $d(\mathbf x)$, and satisfies
\[
 H^*(S_{\mathbf x},K)^\Gamma=K\qquad\text{in degree zero only}.
\]
The diagonal invariants $H^k(C\times D,K)^\Gamma$ vanish for odd $k$.
For $k=2e$ they have a basis given by the classes of the reduced
closures of the $S_{\mathbf x}$ with $d(\mathbf x)=m+n-e$.
These cycles are invariant under $\Gamma$ and defined over
$\mathbb F_Q$. In particular $\Phi$ acts there by $Q^e$.

For each irreducible $\Gamma$-module $\rho$ occurring in any of the above
galleries there is a scalar $\zeta_\rho$ independent of the word, the set
$J$ and the degree, such that on the weight-$j$ part of
\[
  \operatorname{Hom}_\Gamma\bigl(\rho,H_c^i(X(\mathbf s;J),K)\bigr)
\]
the operator $\Phi$ is the scalar $\zeta_\rho Q^{j/2}$. The weights for this
$\rho$ have one parity throughout. The $\zeta_\rho$ are roots of unity.
In particular all the stated Frobenius actions are semisimple.
\end{theorem}

We use Poincar\'e duality and ordinary weights as in
\cite{DeligneWeilII}, the cycle class and Gysin formalism of
\cite{DeligneCycles}, and Lang's theorem \cite{Lang}.
Here a codimension-$a$ cycle class in untwisted cohomology carries
the factor $K(-a)$.

\begin{lemma}\label{sem:torus}
Suppose $S$ is smooth and $P\to S$ is a torsor under a split connected
solvable group $H$ of torus rank $r$, with commuting action of a finite
group $\Gamma$. Assume the line bundles associated to characters of $H$
have zero first Chern classes in $H^2(S,K(1))$. Then
\[
  \sum_i z^i\dim H^i(P,K)^\Gamma
   =(1+z)^r\sum_i z^i\dim H^i(S,K)^\Gamma .
\]
\end{lemma}
\begin{proof}
Quotienting $P$ by the unipotent radical preserves ordinary cohomology.
Indeed this map is locally trivial in the \'etale topology with
affine-space fibre. The split torus torsor is a fibre product of
punctured line bundles $L_i^\times$ for a basis of characters.
At each successive pullback the zero section Gysin sequence has zero
cup product maps since $c_1(L_i)=0$. Thus over the preceding space $V$
the new degree-$j$ cohomology is an extension of
$H^{j-1}(V,K)(-1)$ by $H^j(V,K)$. These sequences are $\Gamma$-equivariant
and taking invariants is exact.
\end{proof}

\begin{lemma}\label{sem:pair}
For admissible $\mathbf x$ the locus $S=S_{\mathbf x}$ has the
smoothness, dimension and cohomology assertions of
Theorem~\ref{sem:main}.
\end{lemma}
\begin{proof}
Fix $P_*=(B,{}^{\dot x_0}B)$ over $\mathbb F_Q$ and let
$H=B\cap{}^{\dot x_0}B$. This is a split connected solvable group
with maximal torus $T$. Start with paths of pairs of the specified
positions starting at $P_*$, without the Frobenius endpoint equation,
and denote their space by $Y$.
At each step the moving flag lies in a projective line of flags
in one panel. Relative to the stationary flag there are two possible
positions. Rank-one Bruhat decomposition gives a unique point for the
shorter position and its complement for the longer. The point varies
algebraically on the preceding position orbit by transport from a fixed
pair under $G$, since the stabilizer of the pair preserves it. Thus
each step is an isomorphism or a fibration locally trivial in the
\'etale topology with fibre $\mathbb A^1$. This proves that $Y$ is
nonempty and smooth of dimension $d(\mathbf x)$, with $H^*(Y,K)=K$
in degree zero only.

Let $P_{\rm end}(y)$ be the last pair. Form
\[
 \begin{split}
 Z&=\{(y,g)\in Y\times G\mid gF(P_*)=P_{\rm end}(y)\},\\
 P&=\{(y,a)\in Y\times G\mid (y,a^{-1}F(a))\in Z\}.
 \end{split}
\]
The position of $P_{\rm end}(y)$ is $F(x_0)$, so $Z\to Y$ is a torsor
under $\operatorname{Stab}_G(F(P_*))$. This group is split connected
solvable of the same dimension and torus rank $r$ as $H$. Since
$H^2(Y,K)=0$, Lemma~\ref{sem:torus} for the trivial finite group gives
$\sum z^i\dim H^i(Z,K)=(1+z)^r$. Now $P\to Z$ is the pullback of the
finite \'etale Lang covering with group $\Gamma$ acting by left
translations on $a$. Thus $H^*(P,K)^\Gamma=H^*(Z,K)$.
The map $P\to S$ taking $(y,a)$ to $ay$ is the torsor of choices of
$a$ identifying $P_*$ with the initial pair. Its right $H$-action
is $(y,a)h=(h^{-1}y,ah)$, commuting with $\Gamma$. Hence $S$ is nonempty,
and smooth of pure dimension $d(\mathbf x)$ by smooth descent and
the dimension formula.

We check the vanishing of Chern classes for this last torsor. For
a varying flag $A:S\to\mathcal B$ define
\[
 c_A:X^*(T)\otimes K\longrightarrow H^2(S,K(1))
\]
by pulling back the first Chern classes of the homogeneous line
bundles $G\times^B\mathbb A^1_\chi$. If $(A,A')$ has constant relative position
$x$, then $c_{A'}=c_A\circ x$. Indeed, on the orbit with base point
$(B,{}^{\dot x}B)$ the second line bundle of character $\chi$ comes
from the character $x\chi$ of its stabilizer, as is seen by restriction
to $T$. During the first $m$ steps the second flag is stationary.
It follows successively that $c_{A_m}=c_{A_0}\circ w$ for some
$w\in W$ (in fact $w=x_0x_m^{-1}$). But $A_m=F(A_0)$ gives
$c_{A_m}=c_{A_0}\circ q\sigma$, where $\sigma=q^{-1}F^*$
on $X^*(T)\otimes K$. This finite-order operator normalizes
$W$, so $w^{-1}\sigma$ has finite order. The operator
$q\sigma-w$ is invertible since $q>1$. Hence
$c_{A_0}=0$. Every character of $H$ extends to $B$ via $T$, so
these include the Chern classes required for $P\to S$.
Applying Lemma~\ref{sem:torus} to this torsor gives
$(1+z)^r\sum z^i\dim H^i(S,K)^\Gamma=(1+z)^r$, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sem:main}]
The rank-one alternatives and the endpoint condition exhaust all
possibilities. Under specialization the relative positions can only
decrease in Bruhat order, so inverse images of lower ideals in the
product order are closed. A linear extension gives a closed filtration
over $\mathbb F_Q$, stable under $\Gamma$, adding one stratum at a
time. Use $H_i^{\rm BM}(V,K)=H_c^i(V,K)^\vee$. By duality and
Lemma~\ref{sem:pair}, the invariant Borel--Moore homology of a stratum
of dimension $d$ is the single line $K(d)$ in degree $2d$, generated by
the fundamental class. Taking invariants in the Borel--Moore localization
sequence is exact. Inductively all odd groups vanish and the sequences
in even degrees are short exact. The fundamental class lifts to the
class of the closure. This gives a basis, including when different
strata contribute the same power of Frobenius.

The closed galleries are smooth projective of dimensions
their word lengths by \cite[Proposition~2.3.5]{DMR}.
Duality thus converts the Borel--Moore basis into the
cohomology basis. The scalar and parity assertions on
closed galleries now follow from
\cite[\S2.2, Proposition~2.1 and Corollary~2.2]{RouqMot}
and \cite[Corollary~3.3.4]{DMR}. Explicitly, with \(d=\dim C\)
the summand
\[
  (H^{2d-u}(C,K)\otimes H^v(D,K))^\Gamma
    =\operatorname{Hom}_{\Gamma}(H^u(C,K),H^v(D,K))(-d)
\]
vanishes when \(v-u\) is odd. Otherwise the action on
the Hom space before the twist is \(Q^{(v-u)/2}\).
Taking \(C=D\) and \(u=v\) shows that \(\Phi\) commutes
with the full commutant, hence acts by a scalar on each
isotypic part. Comparing two galleries fixes the ratio
of these scalars for the same label.

Finally, for each $A\subseteq J$ let $C_A$ be the closed gallery with
equalities imposed at $A$, equivalently the closed gallery with those
letters omitted. The alternating restriction resolution of extension by
zero from $X(\mathbf s;J)$ gives
\[
  E_1^{a,b}=\bigoplus_{\substack{A\subseteq J\\ |A|=a}}H^b(C_A,K)
     \ \Longrightarrow\ H_c^{a+b}(X(\mathbf s;J),K).
\]
On the stalk of a point where at least one prohibited equality holds
this is the exact augmented simplex complex on the prohibited equalities
that hold there. Every row is pure of weight $b$, so only $d_1$ may be
nonzero. In any given total degree the surviving terms have distinct
weights. Thus each weight part is its single corresponding $E_2$ term
as a $\Gamma$-module with Frobenius. The scalar assertion passes to it.
The root-of-unity assertion follows from
\cite[Corollary~3.3.4]{DMR} applied to the closed words, or to the open
strata in each closed word. If the splitting power was enlarged there,
take the corresponding powers of the eigenvalues.
\end{proof}

\begin{corollary}\label{sem:smaller}
If a smaller positive power of $F$ acts on a gallery in the theorem,
its action on compactly supported cohomology is semisimple as well.
For any two such galleries an isomorphism after Frobenius
semisimplification, with a common Frobenius power and any prescribed
Tate and degree shifts, is already an isomorphism of Weil modules.
\end{corollary}
\begin{proof}
A common multiple acts semisimply by the theorem. In characteristic
zero a nonzero power of an invertible operator is semisimple only if
the operator is semisimple. Apply this on each cohomology group.
\end{proof}

\begin{example}[A closed letter]
Take a split group of type \(A_1\) and its simple reflection
\(s\). The closed letter allows any first flag on
\(\mathbb P^1\), with the last one prescribed by Frobenius.
For a pair of these galleries the path consists of two
choices between \(1\) and \(s\), returning to the starting
position. Its four possibilities have dimensions \(0,1,1,2\).
In degrees \(0,2,4\) the corresponding numbers of invariant
classes are \(1,2,1\), just as for
\(\mathbb P^1\times\mathbb P^1\). In particular a single
closed letter has cohomology in degree zero, below the
word length one.
\end{example}

\section{First occurrence and the distance bound}\label{sup:section}
In this section all steps of an open word are strict. Its length
is the number of letters. Write \(\beta(\mathbf b)\) for their
product in \(W\). A reflection means the reflection in any root,
and \(\ell_R\) is word length in the set of all reflections. This
length is conjugation invariant and is preserved by diagram
automorphisms.

\subsection{Pairs of strict galleries}

Use the notation for a path of pairs from Section~\ref{sem:section}
with words \(\mathbf b,\mathbf c\) of lengths \(L,M\). In the first
leg one moves on the left of the relative position, in the second
on the right. At every step name the alternatives short and long
by their Coxeter lengths.

The invariant calculation for these strata originates in
\cite[Proposition~3.4, Lemma~3.5 and Theorem~3.8]{Luslongest}
and \cite[Proposition~3.3.2 and Lemma~3.3.3]{DMR}.
We keep both gradings and count the omitted reflections.

\begin{lemma}\label{sup:folds}
The invariant compact cohomology of a strict path stratum is zero
if the path stays at the short alternative. On all other admissible
paths call a stay at the long alternative a fold. If there are \(f\)
folds, put \(a=(L+M-f)/2\). The invariant compact cohomology of the
stratum has bidegrees and multiplicities given by
\begin{equation}\label{sup:cells}
 (i,j)=(L+M+r,\ L+M-f+2r),
 \qquad \text{multiplicity }\binom fr,\quad 0\le r\le f .
\end{equation}
Moreover
\[
 \ell_R\left(\beta(\mathbf b)
      (x_0\beta(\mathbf c)\theta(x_0)^{-1})^{-1}\right)\le f .
\]
\end{lemma}
\begin{proof}
The shorter point of a panel is unique. If it is the old flag
the longer choice is an affine line. Otherwise moving to the
shorter point is a point, and staying long gives the affine line
with the old point removed. There are equally many ascents and
descents since \(\ell(\theta(x_0))=\ell(x_0)\). Both counts
are \(a\). In particular a stay at the shorter point is
impossible.

We justify the use of these fibres after the endpoint condition.
In the notation of Lemma~\ref{sem:pair} the path space \(Y\)
before descent now has \(a\) affine-line steps and \(f\) punctured
affine-line steps. The latter are the complements of two disjoint
sections in a projective-line bundle. With the sections at zero
and infinity such a complement is a punctured line bundle. Its
line is the relative tangent line at the zero section. Taking
the old flag as zero, this is pulled back from the root tangent
line of the panel map on the flag variety. All homogeneous
character classes of all flags on the successive path spaces
vanish since the initial flags are constant and at every step the
stationary flag and its constant relative positions transport
the classes as in Lemma~\ref{sem:pair}. Thus the Gysin sequence
has zero cup product map at each punctured step. In the
ordinary-cohomology polynomial recording degree and weight,
\(Y\) has the same dimensions as \((\mathbb G_m)^f\).
The endpoint stabilizer torsor \(Z\to Y\) also has vanishing
character classes by the same argument at the endpoint. On the
other side the \(H\)-torsor over the strict stratum has vanishing
character classes by \(q\sigma-w\) as before. Both torus
contributions multiply by the same factor
\((1+zt^2)^{\dim T}\) in ordinary cohomology, by the equivariant
Gysin sequence. Cancel them after taking the Lang invariants.
Smoothness and dimension \(a+f\) follow by the same descent
as for the closed path. Duality gives exactly \eqref{sup:cells}.

Omitting the folded letters gives subwords of products \(u,v\)
with \(u^{-1}x_0v=\theta(x_0)\). Inserting one omitted letter
multiplies the product by a conjugate reflection. Apply the
triangle inequality to \(u=x_0v\theta(x_0)^{-1}\), inserting
all the missing letters on the two sides.
\end{proof}

\begin{lemma}\label{sup:minimum}
Let \(m=m_\rho\) be the minimum length at which a unipotent
label \(\rho\) occurs in an open word. It equals the minimum
for closed words and for the dual label. All such shortest
open words are reduced and represent minima of a single
twisted class \(\mathcal M_\rho\). The label occurs only in
degree and weight \(m\), there and on their closures, with
the same multiplicity.
\end{lemma}
\begin{proof}
For open words these are \cite[Proposition~3.3.21(i)--(iii)]{DMR}.
Indeed the Euler characters of the shortest words agree by
twisted conjugacy and Deligne--Lusztig orthogonality, so
concentration in degree \(m\) gives equal multiplicities.
A closed word is stratified by the strict subwords, so
no shorter closed word can contribute. The boundary of a
shortest word has zero \(\rho\)-part. Localization therefore
identifies the open and closed \(\rho\)-parts.
\end{proof}

We call a shortest word as in this lemma a shortest probe.
It can be found by minimizing length among the \(w\in W\)
with nonzero \(\rho\)-coefficient in \(R_w\), since
concentration prevents cancellation at the first length.
In particular \(m\le\ell(w_0)\). For the general lower
bound by word length see \cite[Corollary~3.3.22]{DMR}.
The restriction in \cite[Proposition~3.3.21(iv)]{DMR}
on weight \(L\) in degree \(L\) will also follow from
the distance estimate below.

For a word \(\mathbf b\) define
\[
 D=\min_{u\in\mathcal M_\rho}
        \ell_R(\beta(\mathbf b)u^{-1}).
\]
The letters in a shortest probe will always be ordered according
to the same \(F\)-convention as those of \(\mathbf b\).

\begin{theorem}\label{sup:range}
If \(\rho\) occurs in bidegree \((i,j)\) for a strict word of length
\(L\), then
\begin{align}
 m\le j\le 2L-m,\qquad &j\equiv m\pmod 2,\label{sup:weight}\\
 \max(L,j)\le i&\le L+(j-m)/2,\qquad D\le 2i-L-j .
 \label{sup:rangeeq}
\end{align}
There is a path to each fixed shortest dual probe with exactly
\(2i-L-j\) folds. More precisely, if that probe has multiplicity
\(h\) and \(A_f\) counts the admissible paths with \(f\) folds
and no stay at the shorter position for this pair of words, then
\begin{equation}\label{sup:cap}
 h\,[z^it^j]P_\rho(X(\mathbf b);z,t)
       \le A_{2i-L-j}\binom{2i-L-j}{i-L}.
\end{equation}
\end{theorem}
\begin{proof}
Pair the word with a shortest dual probe and apply K\"unneth.
Its contribution has degree \(i+m\) and weight \(j+m\).
The finitely filtered invariant cohomology is a subquotient of
the sum of the stratum groups. In \eqref{sup:cells} we must
therefore have \(r=i-L,\ f=2i-L-j\). This proves the lower
degree and distance bounds and \eqref{sup:cap}. In particular
\(0\le r\le f\) gives \(i\ge j\).

Apply the same lower degree bound to the strata of a closed
gallery of length \(l\). Those with nonzero projection have
length at least \(m\), hence cohomology in degrees at least \(m\).
The dual statement and Poincar\'e duality give the upper bound
\(2l-m\). Purity and Theorem~\ref{sem:main} give the parity.
A surviving closed face in the restriction resolution for the
strict word has length \(l=L-(i-j)\) and degree \(j\). Thus
\(m\le j\le 2(L-i+j)-m\), proving the rest.
\end{proof}

\begin{corollary}\label{sup:saturated}
There is no occurrence for \(D>L-m\). For \(D=L-m\) the only
degree for weight \(j=m+2u\) is \(i=L+u\), so the absolute
weighted Euler coefficient is the multiplicity. If
\(D=L-m-2\) the only possibilities are \(L+u-1,L+u\), subject
to \eqref{sup:rangeeq}.
\end{corollary}
\begin{proof}
Insert \(j=m+2u\) into the upper and distance bounds.
\end{proof}

\begin{example}[Sharpness of the reflection bound]
For the strict letter of the same split rank-one group
the variety is \(\mathbb P^1\setminus\mathbb P^1(\mathbb F_q)\).
Localization gives the quotient of the permutation module
by the constants in bidegree \((1,0)\) and \(K(-1)\) in
\((2,2)\). The quotient is Steinberg. Both labels already
occur in the empty gallery, so \(m=0\), \(L=1\) and
\(D=\ell_R(s)=1\). In both bidegrees \(2i-L-j=1\).
The only admissible strict path against the empty gallery
stays at the long position \(s\). Thus \(A_1=1\), and
both binomial bounds in \eqref{sup:cap} are equalities.
\end{example}

\section{Full twists with their Weil action}
\label{half:fullsection}

The underlying conjugacy isomorphisms and the shift in
cohomological degree for the full twist are due to
\cite[Theorems~4.1--4.2]{BDR}. We track the action of
Frobenius as well. For the character-theoretic predictions
and their Euler specialization see
\cite[Conjectures~3.3.24--3.3.25 and Proposition~3.3.27]{DMR}.
Our convention for duality includes reversal of the word.

Retain the notation of Theorem~\ref{sem:main}. Put $N=\dim\mathcal B$,
where $\mathcal B$ is the flag variety, and denote the positive lift of
the longest element by $\Delta$ and its square by $\pi$.
For a unipotent irreducible $\rho$, let $a_\rho,A_\rho$ be the valuation
and degree of its degree polynomial. Put
\[
 S_\rho=4N-2A_\rho,\qquad k_\rho=2N-a_\rho-A_\rho,\qquad
 V_\rho^i(b)=\operatorname{Hom}_\Gamma(\rho,H_c^i(X(b),K)).
\]
The coefficient module $\rho$ itself has trivial Weil action. A word
may have specified simple steps at which equality is permitted. Write
$b^*$ for the braid obtained by reversing a word, keeping each generator
positive.

\begin{theorem}\label{half:full}
For all positive words $b$, including the indicated partially closed
words, there are isomorphisms of $\Phi$-modules
\[
 V_\rho^{i+S_\rho}(\pi b)\simeq V_\rho^i(b)(-k_\rho).
\]
If $b,c$ are positive braids with $bc=\pi^m$, then
\[
 V_\rho^i(c)\simeq
 \bigl(V_{\rho^\vee}^{m S_\rho-i}(b^*)\bigr)^\vee(-m k_\rho).
\]
For positive braids, twisted braid conjugacy also preserves each
$V_\rho^i$ as a $\Phi$-module.
\end{theorem}

We give the arithmetic step because the geometric isomorphism of
functors on a cell quotient need not come with a specified Weil
structure. We use the normalization of
\cite[\S\S1--3]{BDR}. In $\mathcal D=D_G^b(\mathcal B\times\mathcal B,K)$
convolution $\odot$ includes the shift $[-N]$. Write $D(w),D^*(w),L(w)$
for extension by zero, derived direct image and middle extension of
$K[N+\ell(w)]$ from the orbit $w$, respectively.
The superscript in $D^*$ denotes a costandard object.
Use the constant Weil structures on the open orbits, with no twists.
Write $D(b)$ for the convolution of standards, using $K[N+1]$ on the
closed simple correspondence at any step where equality is allowed.
Frobenius pullback of a $G$-equivariant object throughout means
simultaneous pullback on the variety and on the group. On the action
nerve one pulls back along Frobenius on every factor of
$G^i\times\mathcal B^2$. These maps are universal homeomorphisms,
so this is an equivalence by \'etale descent. Upon restriction to
$\Gamma$ it gives ordinary Frobenius pullback, since $F$ acts as
the identity on $\Gamma$. This convention distinguishes the operation
from pullback with the identity on $G$, as cautioned after
\cite[formula~(8)]{BDR}.

For the two-sided cell $\mathfrak c$ of $\rho$ in the convention of
\cite[Remark~2.2 and proof of Theorem~4.2]{BDR} put
\[
 r=a(\mathfrak c)=N-A_\rho,\qquad
 c_0=a(w_0\mathfrak c)=a_\rho,\qquad k_\rho=N+r-c_0 .
\]
The quotient
$\mathcal Q=\mathcal D_{\le\mathfrak c}/\mathcal D_{<\mathfrak c}$
has the bounded perverse $t$-structure with heart the corresponding
Serre quotient. Indeed the two defining categories are specified by
the simple factors of perverse cohomology, so truncations preserve
them. In the quotient the truncation triangles still give a
$t$-structure. For orthogonality, in a roof from an object in degrees
$\le 0$ to one in degrees $\ge 1$ the middle object may first be
truncated in degrees $\le 0$, since its positive truncation belongs
to the subcategory being killed. The induced functor on hearts is
exact and a roof between hearts can be taken in perverse degree zero,
which gives the Serre quotient description. Its simple objects are
the images of $L(w)$ for $w\in\mathfrak c$, with endomorphism ring
$K$. The orbit stabilizers are connected, so there are no additional
equivariant local systems.

\begin{lemma}\label{half:discrepancy}
On $\mathcal Q$ let
$P(E)=D(\pi)\odot E[2r]$. Choose the geometric natural isomorphism
$u:\operatorname{Id}\xrightarrow{\sim}P$ supplied by
\cite[Theorem~1.1]{BDR}, in the normalization there of
\cite[Remark~4.3]{BFO}. Let $\mathcal F$ be split Frobenius pullback
for $\mathbb F_Q$. Use the structural isomorphism
$\mathcal F P\simeq P\mathcal F$ given by the Weil structure on
$D(\pi)$. The natural automorphism of $\mathcal F$ with components
\[
 Z_E=u_{\mathcal F E}^{-1}\circ
  \bigl(\mathcal F P(E)\xrightarrow{\sim}P(\mathcal F E)\bigr)
             \circ\mathcal F(u_E)
\]
satisfies $(Z_E-Q^{k_\rho})^M=0$ for some $M$ depending on $E$.
\end{lemma}
\begin{proof}
Consider first $E=L(w)$ in this cell. Since $P(E)$ has just the simple
image $L(w)$ in the quotient, it suffices to compute the scalar of
its transported Weil structure relative to the standard one on $L(w)$.
This particular scalar can be read from the trace function. In the
full category all other perverse composition factors belong to lower
cells. More explicitly, one can take the successive socles of each
perverse cohomology sheaf. The filtration is Frobenius stable, and on
its semisimple layers each simple is equipped with its standard Weil
structure tensored by the action on its multiplicity space. The sole
copy surviving in the quotient occurs in degree zero, with the scalar
in question.

Use $(-1)^N$ times the alternating trace function on rational pairs of
flags over $\mathbb F_Q$, writing $T_w$ for the orbit indicator. By the
trace formula this sends convolution to multiplication in the Hecke
algebra $(T_s+1)(T_s-Q)=0$ and sends $D(\pi)$ to $T_{w_0}^2$.
The Kazhdan--Lusztig intersection cohomology formula
\cite{KLgeometry} sends $L(w)$ to a nonzero multiple of the
Kazhdan--Lusztig basis vector with simple-generator normalization
$b_s=Q^{-1/2}(T_s+1)$. These vectors are a basis also after
specialization, by triangularity. Thus lower-cell terms disappear upon
projection to the cell subquotient. In the notation of
\cite[Definitions~4.19, 4.22 and Corollary~4.26 in the arXiv version]{EHfull}, take
$v=Q^{-1/2}$ and $H_s=Q^{-1/2}T_s$. The square of $H_{w_0}$ acts on
this whole subquotient by $v^{2(c_0-r)}$. As $[2r]$ contributes no
sign, the scalar is
\[
  Q^N v^{2(c_0-r)}=Q^{N+r-c_0}=Q^{k_\rho}.
\]
This calculation uses the Hecke formula only after the geometric
isomorphism has specified a unique simple in a unique degree.

The same scalar holds on shifts. For completeness, if a natural
endomorphism $z$ of an exact functor is nilpotent of exponents $a,b$
on the outer terms of a triangle $E'\to E\to E''\to$, then $z_E^b$
factors through the first term after applying the functor. Consequently
$z_E^{a+b}=0$ by naturality. Apply this to $z=Z-Q^{k_\rho}$ along a
composition series and then along the perverse truncation triangles.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{half:full}]
Let $\operatorname{Ind}_F$ be restriction to the graph of $F$ followed
by global sections with its $\Gamma$-action, and let $\operatorname{Res}_F$
be the right adjoint defined by the correspondence in
\cite[\S2.1]{BDR}. View $\rho$ on the twisted conjugation orbit by
the Lang equivalence and put $A=\operatorname{Res}_F(\rho)$.
The orbit model and the adjunction are defined over $\mathbb F_Q$.
The cell filtration theorem \cite[Proposition~2.1]{BDR} implies
$A\in\mathcal D_{\le\mathfrak c}$ and
$\operatorname{Hom}(\mathcal D_{<\mathfrak c},A)=0$, the second
assertion by adjunction and semisimplicity of $\Gamma$-modules.
The same statements hold for $P(A)$ since convolution by $D(\pi)$ is
invertible and preserves the lower ideal in both directions.

As in the proof of \cite[Corollary~1.3]{BDR}, for a
target in this right orthogonal the quotient map on Hom from
any object of $\mathcal D_{\le\mathfrak c}$ is bijective. Indeed any
arrow inverted in a roof induces an isomorphism on Hom to that target
by the triangle for its cone. Hence $u_A$ and its inverse lift uniquely
to isomorphisms in $\mathcal D$. The lifts of Frobenius transforms
are obtained by Frobenius transforming these lifts. We need a
geometric isomorphism in a specified generalized Frobenius eigenspace.
Here it is important to allow a change of the original isomorphism.

For each $j\ge0$ compare $u$ with its $j$-fold Frobenius transform on
the quotient. Their ratio, in the order of
Lemma~\ref{half:discrepancy}, is a natural automorphism of
$\mathcal F^j$. Since $\mathcal F^j$ is an equivalence, this is also
the value on its target of a natural automorphism $Z_j$ of the
identity. On shifted simples $Z_j$ is multiplication by
$Q^{j k_\rho}$, by the same lemma applied to $\mathbb F_{Q^j}$ for
$j>0$, and $Z_0=1$. In particular the image of $\Phi^j(u_A)$ in
the quotient is $u_A Z_j(A)$. This follows from naturality applied
to the Weil identification $\mathcal F^j A\to A$.

The space $\operatorname{Hom}_{\mathcal D}(A,P(A))$ is finite
dimensional. Indeed the lift identifies it with
$\operatorname{End}_{\mathcal D}(A)$, which by adjunction is
$\operatorname{Hom}_{D^b(K\Gamma)}(\operatorname{Ind}_F A,\rho)$.
In this space of maps from $A$ to $P(A)$ take the projection of
$u_A$ to the generalized eigenspace for $Q^{k_\rho}$ and call it $v_A$.
This projection is a polynomial $p(\Phi)=\sum_j p_j\Phi^j$ with
$p(Q^{k_\rho})=1$, by primary decomposition (one may impose this
value also if the eigenspace were zero). In the quotient
\[
  v_A=u_A(1+Z'(A)),\qquad Z'=\sum_j p_j Z_j-1 .
\]
The natural endomorphism $Z'$ vanishes on shifted simples, so its
value on $A$ is nilpotent by the triangle argument. Therefore $v_A$
is an isomorphism in the quotient, and also in $\mathcal D$ by the
right orthogonal lifting property.

For $E=D(b)$ now use the isomorphism
\[
\begin{split}
\operatorname{Hom}_{\mathcal D}(D(\pi)\odot E[i],A)
 &\xrightarrow{\,v_A\circ-\,}
 \operatorname{Hom}_{\mathcal D}(D(\pi)\odot E[i],D(\pi)\odot A[2r])\\
 &\simeq \operatorname{Hom}_{\mathcal D}(E[i-2r],A).
\end{split}
\]
The last arrow is the inverse of the Frobenius-compatible map obtained
by convolution. Composition is Frobenius compatible, so the displayed
isomorphism is a generalized eigenvector of eigenvalue $Q^{k_\rho}$
in the space of linear maps. By adjunction and
\cite[Proposition~3.1]{BDR} the two spaces are the duals of the
multiplicity spaces in degrees $i+N+2N+\ell(b)$ and
$i-2r+N+\ell(b)$, respectively. The same base change proof applies
to closed simple steps. These multiplicity spaces are semisimple for
$\Phi$ by Theorem~\ref{sem:main}. Thus the displayed map is an actual
eigenvector of that eigenvalue. Dualizing gives the asserted shift
since $2N+2r=S_\rho$.

For the complement formula use the same argument with the convolution
inverse of $D(b)$, with no closed letters. In the present arithmetic
normalization that inverse is $D^*(b^*)(\ell(b))$. Indeed for a simple
letter $s$ the geometric inverse is $D^*(s)$ by
\cite[formula~(2)]{BDR}. On the diagonal the convolution integrates the
constant sheaf over the punctured panel $\mathbb A^1$ with compact
supports, producing the factor $K(-1)$ after accounting for the
shifts. Thus the inverse needs the twist $(1)$ at each letter.
Writing $L=\ell(b)$, the induction of the inverse is
$R\Gamma(X(b^*),K)[N+L](L)$ by the costandard part of
\cite[Proposition~3.1(ii)]{BDR}. For clarity, the base change
for the direct image here does not require smoothness of the
graph embedding. Pull its comparison back by the smooth
surjection $G\times\mathcal B\to\mathcal B$, $(g,B)\mapsto B$.
Equivariance on the two end flags identifies the result with
smooth base change along
\[
 G\times\mathcal B\longrightarrow\mathcal B^2,\qquad
 (g,B)\longmapsto(gB,gF(B)).
\]
Indeed $dF=0$, the orbit map onto the second flag is smooth,
and varying $B$ supplies the entire first tangent space. The
comparison is consequently an isomorphism before pullback as
well, with its given Weil structure.
Poincar\'e duality changes degree $j$
of this ordinary cohomology before the shift into the dual of compact
cohomology in degree $2L-j$, cancelling $(L)$. For $P^m$ use the composite
$P^{m-1}(v_A)\circ\cdots\circ P(v_A)\circ v_A$. It belongs to the
generalized $Q^{m k_\rho}$-eigenspace because both $P$ and
composition are Frobenius compatible. The Hom argument gives $j=i+2L-m(2N+2r)$, as required.

Finally the length-additive convolution identifications are defined
over $\mathbb F_Q$. Use the arithmetic inverses just computed in the
braid relations. Moving an end factor across the graph by the natural
cyclic isomorphism of \cite[Proposition~2.4]{BDR} is defined over
$\mathbb F_Q$, since the change of variables is
$(B_1,B_2)\mapsto(B_2,F(B_1))$ and induces an equivalence of \'etale
sites. Thus the conjugation argument of \cite[\S4.1]{BDR} gives a
Weil isomorphism. Length is preserved by twisted conjugacy, so there is
no residual degree shift.
\end{proof}

\begin{example}[Multiplication by the full twist]
In split \(\mathrm{GL}_2\), \(N=1\) and \(\pi=\mathbf s^2\).
The trivial and Steinberg labels have respective generic
degrees \(1\) and \(X\). For the empty gallery both
multiplicity spaces are one-dimensional in bidegree
\((0,0)\). The shifts \((S_\rho,2k_\rho)\) for the two
labels are \((4,4)\) and \((2,0)\), respectively. Thus
on the full twist the Frobenius eigenvalues are \(Q^2\)
and \(1\), even though both degrees are even.
\end{example}

\section{The longest element in the unitary group}\label{half:section}

We need a bound with a specified origin for both degree and
weight. We first derive a comparison on ordinary flags, inspired
by the support filtration of \cite[\S3.3]{Eteve}. The comparison
keeps track of weights in every cohomological degree. This is
useful even when a multiplicity space has several degrees.

Use the split or unitary form of type \(A_{n-1}\), written
\(\mathrm{GL}_n(q)\) or \(U_n=\mathrm{GU}_n(q)\), respectively.
Here \(U_n\) means the group of isometries of a nondegenerate
Hermitian form, with centre of order \(q+1\) for \(n>0\).
Use the trivial group for \(n=0\). Write \(N=\binom n2\) and put
\[
 a_\lambda=n(\lambda),\qquad A_\lambda=N-n(\lambda'),\qquad
 d_\lambda=2N-A_\lambda,\qquad
 k_\lambda=C_\lambda=d_\lambda-a_\lambda .
\]
The degree parameters follow from the type \(A\) hook formula
\cite{Carter,GeckMalle}. Indeed if \(h(u)\) is one plus the
number of boxes below or to the right of \(u\) in its column
and row, respectively, the generic degree is
\[
 X^{n(\lambda)}
 \frac{\prod_{i=1}^n (X^i-\varepsilon^i)}
      {\prod_{u\in\lambda}(X^{h(u)}-\varepsilon^{h(u)})},
 \qquad \varepsilon=1 \text{ for split},\
         \varepsilon=-1 \text{ for unitary}.
\]
Use \(\sum_{u\in\lambda}h(u)=n+n(\lambda)+n(\lambda')\).
Every factor in this expression is positive for \(X>1\).

Write \(\chi_\lambda\) for the symmetric group character of
\(S^\lambda\), and \(f^\lambda=\chi_\lambda(1)\). With the
trivial character labelled by \((n)\), the ordinary unipotent
character identities are
\begin{equation}\label{half:LS}
 R_w^+=\sum_\lambda\chi_\lambda(w)\rho_\lambda^+,\qquad
 R_w^-=\sum_\lambda\epsilon_\lambda\chi_\lambda(ww_0)\rho_\lambda^- ,
 \qquad \epsilon_\lambda\in\{1,-1\}.
\end{equation}
Here the superscripts refer to the two groups in the order
above. These are the split and Lusztig--Srinivasan formulas
\cite{LSunitary,DVV} in the conventions of
\cite[(4.2), (5.5)]{DVV}, inverted by character orthogonality.
All these labels are self-dual since the \(R_w^\pm\) are
self-dual and the two character tables in \eqref{half:LS}
are real and invertible. Self-duality of \(R_w\) also follows
by inclusion-exclusion in closed galleries and
\cite[Proposition~3.3.10(ii)]{DMR}.

\subsection{Comparing two galleries by positions of their initial flags}

In this subsection take the unitary form. Thus
\(\theta(x)=w_0 x w_0\). In the notation of
Section~\ref{half:fullsection} remove the common shift \(N\)
from all kernels. For the position orbit \(j_x:O_x\hookrightarrow
Z^2\), \(Z=\mathcal B\), put
\[
       D_x=j_{x!}K[\ell(x)],\qquad E_x=Rj_{x*}K[\ell(x)] .
\]
Products are now convolution without the shift \([-N]\).
We use constant Weil structures and \(D_x^{-1}=E_{x^{-1}}(\ell(x))\)
as proved in Theorem~\ref{half:full}. The same notation \(D_b\)
is used for the product for a positive braid \(b\), and \(D_\Delta\)
denotes \(D_{w_0}\). Write \(D_{B,x}\) for restriction at a fixed
first flag \(B\), and use the same convention for other kernels.

\begin{proposition}\label{half:comparison}
Let \(b\) be any positive braid of length \(L\). Form
\[
 \mathcal M_b=R\operatorname{Hom}_\Gamma
 \left(R\Gamma_c(X(\Delta),K)[N],
             R\Gamma_c(X(b\Delta),K)[N+L]\right).
\]
If \(H^k\mathcal M_b\) contains weight \(j\), then
\[
                     k\ge0,\qquad j\le L+k .
\]
\end{proposition}

\begin{proof}
We work with a common split power, enlarging it to fix all chosen
flags and representatives. For a kernel \(M\) write \(J_M\) for
its pullback to \(A\mapsto(A,FA)\). Take \(M=D_\Delta\),
\(M'=D_bD_\Delta\). By the gallery description of convolution
the two arguments of the Hom are \(R\Gamma(Z,J_M)\) and
\(R\Gamma(Z,J_{M'})\). Since \(Z\) is proper, adjunction gives
\[
 \mathcal M_b=
 R\operatorname{Hom}_{Z^2}(p_1^*J_M,p_2^!J_{M'})^\Gamma
\]
for the projections \(p_1,p_2\). Indeed \(Rp_{2!}p_1^*J_M\)
is the constant complex with fibre \(R\Gamma(Z,J_M)\).
Filter by the closed unions of strata
\(S_x=\{(A,B):\operatorname{pos}(B,A)=x\}\) in a linear
extension of Bruhat order. Localization with supports gives
as graded terms, with \(d=\ell(x)\),
\begin{equation}\label{anchor:strata}
 R\operatorname{Hom}_{S_x}
       (J_M(A),J_{M'}(B)[2d](d))^\Gamma .
\end{equation}
The shift and twist are those of the smooth projection to \(B\).

We show that the graded dimensions by degree and weight in
\eqref{anchor:strata} are those of
\begin{equation}\label{anchor:local}
      R\operatorname{Hom}_{Z}(D_{B,x},D_{B,b}E_x).
\end{equation}
We give details of the descent, since a comparison just of
the lowest degrees would lose the weight bound. Fix
\((A,B)\in S_x\), put \(t=\theta(x)^{-1}\) and use the maps
\[
 S_x\xleftarrow{\ a\mapsto(aA,aB)\ }G
       \xrightarrow{\ a\mapsto a^{-1}F(a)\ }G
       \xrightarrow{\ g\mapsto(gFA,gFB)\ } O_t .
\]
The first and last are torsors under the stabilizers of the
indicated pairs. They are connected solvable groups with
maximal tori of rank \(\operatorname{rk}G\). Equivariance
identifies the pullback along the first map with pullback
along the last two of the integrand of
\begin{equation}\label{anchor:pair}
 R\operatorname{Hom}_{O_t}
             (M(A,C),M'(B,D)[2d](d)),
 \qquad (C,D)\in O_t.
\end{equation}
Indeed translating by \(a^{-1}\) introduces exactly
\(a^{-1}F(a)\) in the second argument of each kernel.
Smooth pullback commutes with internal Hom. Taking
\(\Gamma\)-invariants eliminates the middle Lang covering.

To compare the other two pullbacks, restrict in each Hom to
the open set where the first argument is supported. The
first argument is extension by zero from that open set,
so this is adjunction for an open immersion. On the first
base \(A\) is opposite \(FA\). The maps on first Chern
classes therefore satisfy
\(c_A\circ w_0=c_A\circ(-q w_0)\), in the notation of
Lemma~\ref{sem:pair}. Here the character pullback on the
diagonal torus is \(-q w_0\), whereas the diagram action on
the Weyl group is conjugation by \(w_0\). Hence \(c_A=0\).
On the last base \(C\) is opposite the fixed flag \(A\).
It ranges in an affine cell and \(c_C=0\).
In both cases all characters of the stabilizer extend to
the Borel of the corresponding flag, so every associated
first Chern class vanishes.

For clarity, the argument of Lemma~\ref{sem:torus} works for
these complexes as well. A unipotent torsor has \(Rp_*K=K\).
For a line bundle \(p\) with zero section \(i\) and a base
complex \(M\), the identity \(i^!p^!M=M\) gives
\(i^!p^*M=M[-2](-1)\). In the Gysin triangle for the
punctured bundle the resulting map \(M[-2](-1)\to M\) is cup
product by the first Chern class. Indeed it is the zero
section map for the constant sheaf tensored with \(M\), by
the projection formula and homotopy invariance. It vanishes
by the preceding calculation. Thus the
bigraded dimension polynomial of ordinary cohomology is
multiplied by \(1+zv^2\), where \(z,v\) record degree
and weight. These statements follow locally by K\"unneth
for the product projection and are compatible with finite
group actions. Taking invariants is exact. Splitting off the
torus factors successively multiplies both polynomials by
the same nonzero power of \(1+zv^2\). We conclude by cancellation
that \eqref{anchor:strata} and \eqref{anchor:pair} have
identical graded dimensions.

Allow \(A\) to vary in \(C_x(B)=\{A:\operatorname{pos}(B,A)=x\}\)
in \eqref{anchor:pair}. This leaves the Hom unchanged, since
translation by a section of the \(G_B\)-orbit map trivializes
the family over the affine cell. Such a section is given by
the root subgroup coordinates. Integrate over \(A,C\) by
adjunction for the projection \(r:C_x(B)\times O_t\to Z\)
to \(D\), smooth of relative dimension \(2d\). We have
\[
 Rr_! M(A,C)=D_{B,x}M D_t[-2d],\qquad
 M'(B,D)[2d](d)=r^!(M'_B[-2d](-d)).
\]
The Hom thus becomes
\[
 R\operatorname{Hom}_{Z}(D_{B,x}M D_t,M'_B)(-d)
 \simeq R\operatorname{Hom}_{Z}(D_{B,x}M,M'_B E_{\theta(x)}).
\]
The inverse of \(D_t\) contributes the cancelling twist \((d)\).
Since \(D_\Delta E_{\theta(x)}=E_x D_\Delta\), by the
half-twist braid relation and inversion, right cancellation
of \(D_\Delta\) gives \eqref{anchor:local}.

We finish with a rank-one calculation. Read the letters of
\(D_b E_x\) from the right. At a current index \(y\) and
letter \(s\) the following are the costandard terms of a
filtration of \(D_s E_y\).
\[
 \begin{array}{c|ccc}
       &\text{change of index}&\multicolumn{2}{c}{\text{unchanged index}}\\
  \ell(sy)<\ell(y)& E_{sy}(-1)& &\\
  \ell(sy)>\ell(y)& E_{sy}& E_y& E_y[-1](-1)
 \end{array}
\]
In a descent use \(E_y=E_s E_{sy}\) and the inverse formula.
In an ascent filter the triangle from \(D_s\to E_s\) by
restriction to the diagonal. The two ordinary cohomology
sheaves of the diagonal restriction of \(E_s\) are given by
\(K[1]\) and \(K(-1)\), by the punctured smooth curve
calculation in a panel. Passing from the cone to the first
term shifts these by \([-1]\). This proves the table as
a filtration, without splitting that restriction.

On applying \(R\operatorname{Hom}_Z(D_{B,x},-)\), a final
costandard has zero Hom unless its index is \(x\), when it
gives \(K\) in degree zero before the shifts. This follows by
adjunction on the locally closed cell and its affine coordinates.
More precisely, for the inclusion \(j_{B,y}\) of the cell
based at \(B\), one has \(E_{B,y}=Rj_{B,y*}K[\ell(y)]\).
Pulling the first-flag projection back along \(G\to G/B\)
trivializes this family, so the identification follows from
smooth base change. Now \(j_{B,y}^*D_{B,x}=0\) for \(x\ne y\).
In a returning path the number \(h\) of descents equals the
number of ascents that change the index. If \(p\) stationary
steps use the shifted term and \(l\) use the unshifted one,
the term has
\[
         L=2h+p+l,\qquad k=p,\qquad j=2h+2p .
\]
These satisfy the asserted bounds. The spectral sequences
of the filtrations only take subquotients in each degree
and weight, proving the proposition.
\end{proof}

\subsection{The two starting galleries}

\begin{lemma}\label{half:anchor}
The split gallery of the empty word and the unitary gallery
of \(\Delta\) contain every respective unipotent label
\(\lambda\) with multiplicity \(f^\lambda\). Their unique
bidegrees for that label are \((0,0)\) and
\((d_\lambda,k_\lambda)\), respectively. In
\eqref{half:LS} one has \(\epsilon_\lambda=(-1)^{d_\lambda}\).
\end{lemma}
\begin{proof}
For the split assertion use the finite set of rational flags
and \eqref{half:LS}. In the unitary case, disjointness for the
longest element is known from \cite{Luslongest}, as discussed
after \cite[Theorem~1.0.9]{Eteve}. It also follows directly
from Proposition~\ref{half:comparison} with \(b\) empty.
Indeed two degrees for the same label would give a negative
degree in the self-Hom by semisimplicity. The Euler
multiplicity is \(\epsilon_\lambda f^\lambda\). Since
\(\Delta^*=\Delta\), the complement formula in
Theorem~\ref{half:full} and self-duality force the unique
degree to be \(S_\lambda/2=d_\lambda\), determining the sign.

If the same label occurred at two weights \(j_1<j_2\),
the space of equivariant maps from the first isotypic
weight space to the second would be nonzero in degree
zero of the self-Hom. Its weight would be \(j_2-j_1>0\),
contrary to Proposition~\ref{half:comparison} with \(L=k=0\).
Thus the weight is unique, and the complement formula sends it to
\(2k_\lambda\) minus itself. This gives \(k_\lambda\).
\end{proof}

\begin{corollary}\label{half:lower}
For \(b\) a positive braid of length \(L\), every occurrence
of \(\lambda\) in bidegree \((i,j)\) on the unitary gallery
of \(b\Delta\) satisfies
\[
                  i\ge d_\lambda+L,\qquad i-j\ge a_\lambda .
\]
\end{corollary}
\begin{proof}
In \(\mathcal M_b\) this occurrence gives degree
\(i-d_\lambda-L\) and weight \(j-k_\lambda\), by
Lemma~\ref{half:anchor}. Apply Proposition~\ref{half:comparison}.
\end{proof}

\begin{example}[The middle label of the unitary longest element]
For \(\mathrm{GU}_3\) take \(\lambda=(2,1)\).
There are two standard tableaux, and
\(a_\lambda=1,\ A_\lambda=2,\ N=3\).
Lemma~\ref{half:anchor} puts both copies on the longest
element in degree four and weight three. The sign in
\eqref{half:LS} is positive. For the split group the
same two tableaux give multiplicity two on the empty
gallery, both copies in bidegree \((0,0)\).
\end{example}

\section{One relative cycle in the unitary group}
\label{gum:section}

Here \(d\) denotes the length of a cycle of a permutation.  In particular,
when \(d\) is odd, the corresponding eigenvalue of the signed graph
operator has order \(2d\).  We use \(K=\overline{\mathbb Q}_\ell\) with
\(\ell\nmid q\) and forget the Weil structure.  Write \(U_n=\mathrm{GU}_n(q)\)
for the fixed points of the unitary Frobenius of \(\mathrm{GL}_n\).
The empty group \(U_0\) is trivial.  Denote the bounded derived category of
finite-dimensional unipotent \(K U_n\)-modules by \(\mathcal D_n\).
On auxiliary tori we always take the trivial character.

\subsection{The word and the assertion}

Put \(n=m+d,\ p=\lceil d/2\rceil,\ r=\lfloor d/2\rfloor\), and use the
middle interval \(I=[p+1,p+m]\) as the support of \(W_I=S_m\).
Here and below a set of coordinates denotes the parabolic generated by the
adjacent interchanges \emph{within} that set.  The outer coordinates are
\[
 L_i=i\quad(1\le i\le p),\qquad
 H_i=n+1-i\quad(1\le i\le r).
\]
Let \(\omega\) be the reversal of all \(n\) coordinates, and let
\(\theta\) be conjugation by \(\omega\).  With \(s_i=(i,i+1)\), use the
following words, in the notation of \cite[\S10, type \({}^2A\)]{PDM}.
\begin{equation}\label{gum:words}
\begin{aligned}
 d=2r+1:\quad & c=s_1s_2\cdots s_{m+r},\\
 d=2r:\quad & v=(s_1\cdots s_{n-r-1})(s_{n-1}\cdots s_r),\qquad
              c=v^k,\quad
              k=
              \begin{cases}
                1,&r\text{ even},\\
                2,&r\text{ odd},\ r>1 .
              \end{cases}
\end{aligned}
\end{equation}
For \(d>2\) these are the words \(v'_d\), \(v_d\)
or \(v_d^2\) of \cite[\S10, Lemmas~10.5--10.8]{PDM} in
type \({}^2A\), with rank parameter \(n-1\).
For \(d=2\) put \(c=1\).  We discuss the extra relative full twist
in this case at the end.  All the words in \eqref{gum:words} are reduced,
as is checked below.  The permutation \(c\) carries the interval
\(\omega I\) increasingly to \(I\).  Thus the Levi is preserved by
\(\dot c F\) and its factor on the middle interval has fixed group \(U_m\).
The permutation \(s=c\omega\) restricts to reversal on \(I\) and to one
\(d\)-cycle on the outer coordinates.  In fact the latter is
\[
 (L_1,H_1,L_2,H_2,\ldots,L_r,H_r,L_p)
 \quad\text{for odd }d ,
\]
with the single entry \(L_1\) if \(d=1\).  For even \(d>2\),
\(v=(L_1,\ldots,L_r,H_1,\ldots,H_r)\) fixes \(I\) pointwise, and
\(s\) acts outside \(I\) by \(v^{r+k}\), with
\(\gcd(2r,r+k)=1\).

For the standard parabolic \(P_I\) with Levi \(L\) and unipotent radical
\(V\), let
\[
 Y(\dot c,P_I)=
 \{gV:g^{-1}F(g)\in V\dot c F(V)\}.
\]
Write \(R_m:\mathcal D_m\to\mathcal D_{m+d}\) for
\[
 M\longmapsto R\Gamma_c(Y(\dot c,P_I),K)
       \otimes_{K[L^{\dot c F}]}(M\boxtimes{\bf1}),
\]
and \(R_m^R\) for its right adjoint.  The integer \(d\) is held fixed
when changing \(m\).  A uniform shift of \(R_m\) cancels in either
composition with its adjoint.

\begin{theorem}\label{gum:main}
For the words above and every irreducible unipotent \(U_m\)-module \(M\),
each irreducible \(U_{m+d}\)-module occurs in \(R_m M\) in at most one
degree.  In the usual partition labeling, each partition obtained from
the label of \(M\) by adding one rim hook of length \(d\) occurs once,
and there are no other constituents.

For \(d\ne2\), the functor \(R_m^R R_m\) admits a finite filtration
with nonzero terms
\begin{equation}\label{gum:mackey}
 \underbrace{\mathrm{id},\ldots,\mathrm{id}}_{d\text{ terms}},
 \qquad R_{m-d}R_{m-d}^R\quad\text{if }m\ge d .
\end{equation}
\end{theorem}

For \(d=1\) the word is \(w_0^I w_0^G\).
For a modular result on induction of tilting complexes at
this opposite parabolic position see
\cite[Theorem~28.1]{BZhang}. The same position occurs for
the signed size-one step.
The last term of \eqref{gum:mackey} is essential.  The double coset that exchanges a whole
cycle with coordinates of the Levi can contribute at arbitrarily large
\(m\).  We compute its functor before passing to individual unipotent
labels.  This also explains why a test on cycle types of the separate
terms of a Bruhat filtration can give a wrong conclusion.

\subsection{A trace calculation with a parabolic subcategory}
\label{gum:traces}

We make the calculation for a connected reductive group with
\(X^*(T)/\mathbb Z\Phi\) torsion-free and an ordinary Frobenius
\(F\) stabilizing the Borel pair. Every standard Levi again
satisfies this hypothesis, since its simple roots form a subset of
a basis of \(\mathbb Z\Phi\). It holds for the unitary group here.
In the signed applications we work first in the adjoint ambient
group, by Proposition~\ref{iso:main} and Corollary~\ref{iso:adjoint}.
We retain the \emph{whole} ambient torus in all Levi groups.
In particular the Frobenius on the auxiliary torus can have cycles
of order greater than two.

We work with presentable stable linear \(\infty\)-categories,
colimit-preserving (continuous) functors and natural transformations.
All module functors, relative tensor products and adjunctions are
taken in this setting. On the representation side
we restrict the resulting functors to compact objects, the bounded
categories in the statement. For the bimodule calculation fix a
finite extension \(k_0\) of \(\mathbb Q_\ell\) containing a nontrivial
\(p_0\)-th root of unity for the defining characteristic \(p_0\), large
enough to split the finitely many groups in a given calculation.
We make the geometric trace comparison after extension to \(K\).

Let \(\mathcal H\) be the unipotent free monodromic Hecke category
and \(\mathcal A=\mathcal H_I\) its standard parabolic subcategory.
We use \cite[\S\S1.4, 2.4--2.5]{EteveGeneric} and
\cite[\S\S4.1--4.4]{EteveFM}. In the realization by complexes of
Soergel bimodules the ring is the completed group algebra
\(R=k_0[X_*(T)]^\wedge\) at the augmentation. In logarithmic
coordinates it is a power series ring on which the Weyl group acts
linearly. In the unitary case \(R=k_0[[z_1,\ldots,z_n]]\).
Write \(\Delta_w,\nabla_w\) for standards and costandards,
omitting the convolution sign. In particular
\[
 \Delta_w^{-1}=\nabla_{w^{-1}},\qquad
 \operatorname{RHom}(\Delta_y,\nabla_z)=
 \begin{cases}R[0],&y=z,\\0,&y\ne z.\end{cases}
\]
Each family compactly generates. Throughout the trace calculation
we use the convention of \cite[Definition~6.0.1 and
\S6.1]{EteveFM} with the \emph{right} action twisted by
\(\mathcal F=F_*\). Since \(F\) is a universal homeomorphism,
this is the monoidal inverse of the pullback \(F^*\) in
\cite[Lemmas~2.3.3 and 2.4.14]{EteveGeneric}. In that bimodule
model one must therefore invert the restriction-of-scalars
autoequivalence in Lemma~2.4.14. In particular, on the monodromy
ring of the unit, \(F_*\) acts by the map induced by
\(F_*:X_*(T)\to X_*(T)\). On strata it sends
\(\Delta_y\) to \(\Delta_{\theta(y)}\), where \(\theta\) is the
forward action on the Weyl group. We use this convention also
when the action on the auxiliary torus has order greater than two.
Put
\[
 \gamma=\operatorname{Ad}(\Delta_c)\mathcal F,\qquad
 \alpha=\gamma|_{\mathcal A}.
\]
Here \(c\) sends the simple roots of \(\theta(I)\) onto those of
\(I\). We explain both the restriction and its geometric meaning.

For clarity about scalar extension, the monodromy ring over
\(K\) in \cite[\S2.1]{EteveJordan} is \(K\otimes_{k_0} R\).
The completion here precedes scalar extension. Repeating
completion over the larger field could change the category
\cite[Remark~2.6.14]{EteveGeneric}.
The extension of the \(k_0\)-linear category to \(K\) identifies
with the trivial series of the geometric category over \(K\).
Indeed extension of coefficients takes standards and costandards
to the corresponding generators and respects convolution. It
identifies their pairings by the displayed formula and
\cite[Lemma~3.1.6]{EteveJordan}. Compactness of the standards
allows testing first against the generating costandards and
then in the first variable. This proves full faithfulness, and
the images generate. Extension of scalars commutes with relative
tensor products and traces by their bar presentations and
preserves the adjunctions below by carrying along their units
and counits. Thus we can perform the formal calculations over
\(k_0\), including the power series argument below, and extend
the resulting trace maps and filtrations to \(K\).

\paragraph{Transport between parabolics.}
Suppose \(w\) sends the simple roots of \(J_1\) onto those of \(J_2\),
with standard parabolics \(P_i=L_i V_i\) and \(U_i=U\cap L_i\)
for the maximal unipotent group \(U\). Choose a lift \(\dot w\)
and put \(d_w=\operatorname{Ad}(\dot w):L_1\to L_2\).
There is a map
\[
 \pi_w: V_2\backslash P_2\dot w P_1/V_1\longrightarrow L_2,
       \qquad v l\dot w v'\longmapsto l .
\]
Indeed \(V_2\cap{}^{\dot w}P_1\subset{}^{\dot w}V_1\), as one
sees on roots. The map is a gerbe with connected unipotent
stabilizers conjugate to \(V_2\cap{}^{\dot w}V_1\).
The left and right actions on the base are multiplication by
\(L_2\) and by \(d_w(L_1)\), respectively. Divide further by
\(U_2,U_1\) to obtain the corresponding map to
\(U_2\backslash L_2/U_2\). Ordinary pullback is an equivalence
on this stratum. In fact, before taking the \(U_i\)-quotients,
the section \(l\mapsto l\dot w\) identifies the stabilizer family
by conjugation with the constant group
\(H=V_2\cap{}^{\dot w}V_1\), a product of root groups as a variety.
In the descent nerve of the section the terms are \(L_2\times H^a\).
Pullback from \(L_2\) to each term is fully faithful by homotopy
invariance. Every descent system lies in these images, as all
its terms are pullbacks of its degree-zero term. The resulting
constant diagram of full subcategories has limit \(D(L_2)\).
The argument works after base change, hence also on the action
nerves for the \(U_i\) and the tori with their monodromy data.
It gives the equivalence on the free monodromic categories by
passing to the completed coefficients and ind-completing.

This pullback intertwines the two parabolic convolutions, with
the right argument transported by \((d_w)_*\).
For example, writing \(S=P_2\dot wP_1\), the left multiplication
correspondence before the outer quotients is the base change
\[
 P_2\times^U S \simeq
 (L_2\times^{U_2}L_2)\times_{L_2} S,\qquad
 [a,g]\longmapsto ([a_{L_2},\pi_w(g)],ag).
\]
Here \(a_{L_2}\) is the Levi projection. An inverse uses the first
Levi factor as a lift of \(a_{L_2}\). The right correspondence
uses \(\pi_w(ga)=\pi_w(g)d_w(a_{L_1})\).
These identifications commute with iterated multiplication and
give the bimodule compatibilities by base change. They apply also
after extension by zero, since multiplication by the two parabolics
preserves \(S\) and its complement. At \(w=1,\ J_1=J_2\) this is
the usual parabolic embedding.

The pullback of the unit, extended by zero and shifted by
\([\ell(w)]\), is \(\Delta_w\). In fact the preimage of the
Levi Borel is \(B\dot wB\), and the standard on it uses the free
torus local system shifted by \(\dim T+\ell(w)\)
\cite[Definition~4.3.1]{EteveFM}. It follows by the two module
actions that, monoidally on \(\mathcal H_{J_1}\),
\begin{equation}\label{gum:transport}
 \Delta_w Z\Delta_w^{-1}\simeq (d_w)_* Z .
\end{equation}
This is the transport of \cite[Lemma~5.5.4]{EteveJordan}
for the trivial monodromy orbit. In particular \(\alpha\) is the functor for
\(F_c=\operatorname{Ad}(\dot c)F\) on \(L\). In the unitary case
the signed permutation for \(F_c\) on cocharacters, with the field
factor suppressed, is \(-c\omega\). Its action on the middle
diagram is reversal. We use the group maps themselves for these
identifications, including on the torus.

\paragraph{The trace and the shift.}
For a monoidal category \(\mathcal B\) with automorphism \(\beta\)
write
\[
 \mathcal T(\mathcal B,\beta)=
 \mathrm{HH}(\mathcal B,\mathcal B_\beta),
\]
where the subscript twists the right action. We use the geometric
trace realization of \cite[Theorem~6.1.1]{EteveFM} and
\cite[Theorem~5.1.1, Theorem~5.1.3 and Corollary~5.1.4]{EteveJordan}.
We spell out the normalization of the relative map.
Under the trace equivalences with unipotent representations, the
map given by the inclusion \(\mathcal A\to\mathcal H\) and the
map of coefficients
\begin{equation}\label{gum:coeff}
 \mathcal A_\alpha\longrightarrow\mathcal H_{\mathcal F},
                \qquad X\longmapsto X\Delta_c
\end{equation}
is the compact relative induction of this paper shifted by
\([\ell(c)]\). This is the morphism of pairs of
\cite[Lemmas~5.5.6--5.5.7 and proof of Theorem~5.5.1]{EteveJordan}.
We give the comparison on the geometric trace to specify
its shift and naturality on coefficients.

Write \(P=P_I=LV\), \(S_c=P\dot c F(P)\),
\(\mathfrak H_c=[S_c/\operatorname{Ad}_F P]\), and consider
\[
 [L/\operatorname{Ad}_{F_c}L]\xleftarrow{\,h\,}
 \mathfrak H_c\xrightarrow{\,b\,}[G/\operatorname{Ad}_F G].
\]
Here \(b\) is induced by inclusion, and \(h\) by the map
\(g\mapsto\pi_c(g)\) of the transport construction and the
Levi projection on groups. In particular
\(\pi_c(p g F(p)^{-1})=p_L\pi_c(g)F_c(p_L)^{-1}\).
We show that the map on traces in \eqref{gum:coeff} becomes
\(b_!h^*[\ell(c)]\).

A continuous functor from a twisted trace is a compatible
family of separately continuous functors on the tuples of
the cyclic bar construction, with all its coherences. This
follows from the universal properties of tensor product
and geometric realization. Take either of the two endpoint
data \((H,\sigma)=(G,F),(L,F_c)\), put \(B_H=B\cap H\),
\(U_H=U\cap H\), and write \(\bar H=[H/\operatorname{Ad}_\sigma H]\).
For \(a\) algebra inputs and one coefficient input put
\(N'=a+1\), \(t_0=\dim T\). Use the diagrams
\[
\begin{aligned}
 Q_a(H)&=H^{N'},\qquad
 W_a(H)=(U_H\backslash H/U_H)^{N'},\\
 X_a(H)&=[W_a(H)/T^{N'}],\qquad
 Y_a(H)=[Q_a(H)/B_H^{N'}],\\
 X_a(H)&\xleftarrow{\ p_a\ }Y_a(H)
                \xrightarrow{\ d_a\ }\bar H.
\end{aligned}
\]
The actions on tuples are cyclic, an element acting on the
left of one factor and on the right of the preceding one
by the inverse. The last right action uses \(\sigma\).
In the unipotent quotient we can replace the acting group
by its Frobenius image by topological invariance on each
term of the action nerve. The map \(p_a\) takes the
unipotent quotients and \(d_a\) multiplies the factors.

Precompose the torus-relative bar realization of
\cite[\S6.3, especially Lemma~6.3.2]{EteveFM} and
\cite[proof of Theorem~A.4.2]{EteveJordan} with the map
from the ordinary cyclic bar. On a tuple take the completed
exterior product, contract the cyclic torus actions to
\(X_a(H)\), then apply \(d_{a,!}p_a^*\). On a tuple of
Bruhat strata the successive actions eliminate all but
the last torus coordinate. The remaining action is through
a Lang isogeny for a Weyl translate of \(\sigma\), since its
operator on cocharacters is \(q\) times a finite-order map.
There is one torus orbit, up to the connected unipotent
stabilizers of the cells.

To write this functor before contraction, put
\(\widetilde Y_a=[Q_a(H)/U_H^{N'}]\). It is
\(W_a\times_{X_a}Y_a\). Write \(q_a:W_a\to X_a\),
\(r_a:\widetilde Y_a\to W_a\) and \(s_a:\widetilde Y_a\to\bar H\).
Let \(M\) denote the completed exterior product of the
\(N'\) inputs. With the normalization
of \cite[Corollary~5.1.2]{EteveJordan}, the two descriptions are
\[
 d_{a,!}p_a^*\operatorname{For} q_{a,!}M[N't_0]
          \simeq\operatorname{For}s_{a,!}r_a^*M[N't_0],
\]
where \(\operatorname{For}\) forgets the monodromy coefficients.
This is base change in the displayed fibre product. Each
multiplication contributes \([t_0]\) by the definition before
\cite[Lemma~4.2.3]{EteveFM}. The final torus integration
contributes \([t_0]\) as well, since the unit on the torus
is the free local system shifted by \(t_0\) and its unshifted
compact integral is \(K[-2t_0]\), omitting Tate twists.
On a tuple of standards, the orbit isogeny above acts on the
completed monodromy ring by an automorphism in characteristic
zero, since its linear part is invertible. Integration on
that orbit therefore gives \(K[-2N't_0]\) before shifts,
with trivial finite stabilizer action by translation
\cite[Lemmas~2.3.1 and 2.8.3]{EteveFM}. The same calculation
gives constructibility after forgetting coefficients on
compact inputs by finite cones, shifts and summands.
Inserting a torus kernel on either side of a cut gives the
same map by the change of variable in that copy of \(T\).
These are the balancing maps for the passage to the relative
bar. Equivalently, starting
with an unshifted final integration as in the bar description
of \cite[Theorem~A.4.2]{EteveJordan}, postcompose the two
trace realizations with the same shift \([t_0]\).
This leaves the relative map unchanged. This description uses only
the operations on tuples. In particular no identification of
an algebraic tensor product of monodromy rings with its
completion is necessary. For the twisted Hochschild
homology of a single power series ring compare
\cite[Lemma~A.4.2(3)--(4)]{EteveGeneric}.

One can also see directly why contracting a full cycle
introduces no extra higher Tor terms for the ordinary tensor
product. Work first over \(k_0\). Put \(S=R^{\otimes N'}\),
\(P_0=k_0[z_{ij}]\) for its logarithmic polynomial coordinates,
\(A=S\otimes S\), \(B=S\otimes_{P_0} S\). Here unmarked tensor
products are over \(k_0\). The cyclic permutation with the
specified twists gives an automorphism \(\tau\) of \(S\).
On the coordinate space \(1-\tau\) is invertible. Indeed
on returning to one factor we have a field power times
a finite-order operator. In particular there is no fixed
vector. Denote the graph module by \(S_\tau\).

The ring \(S\) is \(P_0\)-flat by tensoring the flat
completions of the individual polynomial rings, and
\(S\otimes_{P_0} k_0=k_0\) at the origin. The Koszul resolution
of the polynomial diagonal therefore resolves \(B\) over
\(A\). On \(S_\tau\) the coordinate differences become
an invertible linear transform of the coordinates, so
\(B\otimes_A^{\mathbf L} S_\tau=k_0\) as a \(B\)-module.
Also \(B\otimes_{S,\mathrm{left}}^{\mathbf L}k_0
 = S\otimes_{P_0}^{\mathbf L}k_0=k_0\). Consequently
\[
 S\otimes_A^{\mathbf L} S_\tau
    \simeq S\otimes_B^{\mathbf L}k_0
    \simeq S\otimes_B^{\mathbf L}
             (B\otimes_{S,\mathrm{left}}^{\mathbf L}k_0)
    \simeq k_0 .
\]
The comparison with the completed calculation is the
identity on \(k_0\), since both degree-zero maps are
augmentation. We only make this comparison after closing
the twisted cycle. The same calculation extends to \(K\)
by scalar extension.

Here is how the calculation compares the two realizations
of the contraction. The category of unipotent monodromic
torus kernels is \(D(R)\) by the free torus generator.
In the ordinary \(k_0\)-linear tensor product of the
\(N'\) categories, with the right action twisted on the
last factor, the two actions at each cut thus give an action of \(D(A)\).
Balancing all cuts amounts to extension of scalars
\(D(A)\to D(S)\) along multiplication, by the universal
property of the relative tensor product. Before this
extension, the \(D(A)\)-linear functor from \(D(A)\)
taking the unit to a standard tuple has continuous right
adjoint, since the tuple is compact. The adjoint is
\(D(A)\)-linear by duality on perfect complexes and
continuity. Applied to a costandard tuple it is zero
unless the indices agree. For equal indices it is the
module \(S_\tau\) in degree zero. Indeed the individual
pairings are \(R\) and the two monodromies are related
by the Weyl action on each cell, with the Frobenius twist
at the last cut. Extending this adjunction along
\(A\to S\) gives the pairing just computed and proves
compactness of the standard generators after balancing.

On the geometric side \(q_{a,!}[N't_0]\) takes the two
families to the corresponding extensions by zero and
direct images of the trivial stabilizer systems, with
the common shift on each stratum. For direct images, completed
exterior product commutes with extension by direct image
from the product stratum. To see this over \(k_0\), reduce
modulo separate powers of the augmentation ideals.
These quotients are perfect, so the reduction commutes
with direct image by the projection formula. Apply
K\"unneth for ordinary direct images on smooth charts
and pass to the limit.

Before forgetting coefficients we have
\(q_{a,!}\simeq q_{a,*}[-N't_0]\) up to twists on these
inputs \cite[Lemma~2.6.1]{EteveFM}. To check the hypothesis
write \(\iota:T^{N'}\to(T\times T)^{N'}\) for the cyclic
embedding with pairs \((t_i,t_{i+1}^{-1})\), where
\(t_{N'+1}=\sigma(t_1)\). For the two free torus local
systems and their completed rings one has
\[
 \iota^*\mathcal L_{\rm big}\simeq
 \mathcal L_{\rm cyc}\otimes_{R_{\rm cyc}} R_{\rm big}
\]
by \cite[Lemma~2.3.1(i)]{EteveFM}. Restriction of
coefficients thus gives the required equivariance for the
cyclic torus. It preserves constructibility on standard
tuples by the orbit isogeny above, and hence on compact
tuples by shifts, finite cones and retracts. Apply the
lemma on smooth torus torsor charts, fixing a basis of
the character lattice for the determinant line. The
comparison descends by smooth base change. The map
on a nonzero pairing is an isomorphism on the common
stratum, since the standard-to-costandard map restricts
to the identity. The finite stabilizers act trivially
there and their higher cohomology in characteristic
zero vanishes. Thus the two descriptions agree on
the full subcategory generated by these objects, by the same compact generator
test used for extension of scalars. This argument
only compares ordinary and completed tensors after
the cyclic balancing.

We now compare the endpoint functors. The key square,
written as a fibre product, is
\begin{equation}\label{gum:natural}
 [(P^a\times S_c)/U^{N'}]\simeq
 \mathfrak H_c\times_{[L/\operatorname{Ad}_{F_c}L]}
                  [L^{N'}/U_L^{N'}].
\end{equation}
All actions follow the cyclic convention above. In fact
multiplication identifies
\([(P^a\times S_c)/P^{N'}]\) with \(\mathfrak H_c\) and
\([L^{N'}/L^{N'}]\) with \([L/\operatorname{Ad}_{F_c}L]\).
One can set the first \(a\) factors equal to the identity
successively, leaving just the twisted conjugation action.
The map between these quotients is \(h\). Now use change
of group for the surjection \(P^{N'}\to L^{N'}\), under
which \(U^{N'}\) is the full inverse image of \(U_L^{N'}\).
This proves \eqref{gum:natural}.

For a Levi tuple the image in the ambient construction
before applying \(s_{a,!}\) is extended by zero from
the left side of \eqref{gum:natural}. On that stack it is
the ordinary pullback of the Levi tuple shifted by
\([\ell(c)]\). This follows from the parabolic embedding
on the first \(a\) factors and the formula for
\(\pi_c^*\) on the last. Completed exterior product
commutes with the pullbacks here. For compact tuples
over \(k_0\) one reduces modulo each power of the
augmentation ideal and passes to the completed product.
One then extends scalars to \(K\) and uses separate
continuity \cite[Definition~4.2.2]{EteveFM}. Both
normalizations contribute \([N't_0]\). Base change
in \eqref{gum:natural} therefore gives \(b_!h^*[\ell(c)]\)
on the realized Levi tuple.

These maps agree with the cyclic bar structure. For a
partial product the intermediate change of group is
Cartesian by \(U=P\times_L U_L\). More explicitly, the
left multiplication square is the contracted-product
square for \(P\times^U S_c\) above. For multiplication
inside \(P\) use the same square with \(w=1\), and for
the last face use right equivariance of \(\pi_c\) with
the \(F_c\)-twist. The degeneracies insert the same
unit under the parabolic embedding. The pasting law
for base change and associativity of the actions give
compatibility for all composites. This proves the
comparison as a natural isomorphism of trace functors.

The correspondence \(b_!h^*\) is the horocycle description
of \(R\Gamma_c(Y(\dot c,P_I),K)\otimes_{K[L^{F_c}]}-\)
in \cite[Lemma~4.1.5, Theorem~5.1.3 and
Corollary~5.1.4]{EteveJordan}. In particular only
\([\ell(c)]\) remains, as also seen for a torus in
\cite[Corollary~5.1.2]{EteveJordan}.
The two endpoint trace equivalences restrict to unipotent
representations by applying \cite[Lemma~5.3.1 and
Remark~5.3.4(ii)]{EteveJordan} to the singleton trivial orbit.
The coefficient map on that summand uses the free local system
of the trivial series on both sides, in agreement with the compatibility of
series in \cite[Theorem~5.5.1]{EteveJordan}. The shift cancels against
the opposite shift of the right adjoint in either composite.

\paragraph{Double cosets.}
For \(D=W_I x W_I\) let \(\mathcal H_D\) be the corresponding
locally closed subquotient. Use the adjunctions
\[
 j_{D,!}\dashv j_D^!,\qquad j_D^*\dashv j_{D,*}
\]
with extensions on \(\Delta\)'s and \(\nabla\)'s respectively.
They are obtained by an open stratum in a closed union as in
\cite[Theorem~2.5.3]{EteveGeneric}. All four functors are
continuous and \(\mathcal A\)-bilinear. In fact multiplication
on either side by a parabolic generator uses only the original
cell and the cell with the corresponding index multiplied by
that generator. Thus the closed unions and the two extension
images are stable under both actions. The adjoints are linear
by rigidity, as in \cite[Lemmas~2.4.23 and 2.8.2]{EteveGeneric}.

For the geometric analogue,
\cite[Lemma~4.3.2(ii)]{EteveJordan} filters the composite
of the character functor followed by its right adjoint on
the parabolic horocycle category. Precomposing by extension
by zero from the \(c\)-stratum and postcomposing by
exceptional restriction yields a filtration on that
stratum. We compute a filtration directly on the trace
side to identify its contributions. For stable parabolics
with a diagram twist see
\cite[\S3.3.2, Lemma~3.3.8 and Proposition~3.3.9]{EteveGeneric}.
In the present situation the twist includes conjugation by
a braid. We retain the double cosets that are moved by this
twist until their maps on the trace have been determined.

\begin{lemma}\label{gum:diagonal}
The composition \(R_m^R R_m\) is filtered by the trace maps for
the \((\mathcal A,\mathcal A)\)-bimodules \(\mathcal H_D\) with
compatible maps represented by
\begin{equation}\label{gum:diagonal-map}
 S_D=j_D^*\gamma^{-1}j_{D,!}.
\end{equation}
Equivalently one can determine these maps by calculating their
right adjoints \(T_D=j_D^!\gamma j_{D,*}\). One may first
transport the filtration of \(\mathcal H\) by any monoidal
autoequivalence preserving \(\mathcal A\).
\end{lemma}

\begin{proof}
Factor \eqref{gum:coeff} through the commuting inclusion
\((\mathcal A,\alpha)\to(\mathcal H,\gamma)\) followed by the
bimodule equivalence
\[
 \mathcal H_\gamma\longrightarrow\mathcal H_{\mathcal F},
 \qquad X\longmapsto X\Delta_c .
\]
The latter equivalence cancels in the adjoint composition.
We verify the trace calculation for the commuting inclusion.
We use the adjunction on categorical traces of
\cite[\S\S3.10.2--3.10.4, (3.26)--(3.31)]{GKRV}
and its formulation for invertible comparisons in
\cite[Proposition~1.7.6 and Example~1.7.7]{GRV},
in the conventions of
\cite[Construction~A.3.2 and Lemma~A.3.4]{EteveGeneric}
and \cite[Definition~A.1.4, Construction~A.1.5 and
Lemma~A.1.6]{EteveJordan}. In particular the usual Mackey formula for a
Frobenius-stable parabolic would not justify the calculation for
\(\gamma\).

For clarity, juxtaposition of bimodule categories in this proof
denotes relative tensor product. Write
\[
 P={}_{\mathcal H}\mathcal H_{\mathcal A},\quad
 Q={}_{\mathcal A}\mathcal H_{\mathcal H},\quad
 A'=\mathcal A_\alpha,\quad H'=\mathcal H_\gamma .
\]
The unit and counit of \(P\dashv Q\) are the inclusion
\(u:\mathcal A\to QP\) and multiplication \(e:PQ\to\mathcal H\).
The two categories are rigid by
\cite[Lemma~2.4.23]{EteveGeneric}. Hence \(u,e\) have
continuous bimodule right adjoints and \(Q\dashv P\) with
unit \(e^R\) and counit \(u^R\), by
\cite[\S\S3.6.9--3.6.11 and 3.10.3]{GKRV}, see also
\cite[Lemmas~2.8.2 and 2.8.4]{EteveGeneric}.
The left twists of \cite[\S3.7.2]{GKRV} are here
\(\alpha^{-1},\gamma^{-1}\). For instance
\({}_{\alpha^{-1}}\mathcal A\simeq\mathcal A_\alpha\)
by \(X\mapsto\alpha(X)\), since
\(\alpha(\alpha^{-1}(Y)XZ)=Y\alpha(X)\alpha(Z)\).
Compatibility is precisely the identity
\(\gamma^{-1}|_{\mathcal A}=\alpha^{-1}\).

Use the compatible equivalences
\[
 \begin{array}{ll}
 \phi:P A'\longrightarrow H'P,&
       Z\otimes X\longmapsto ZX\otimes1,\\
 \psi:Q H'\longrightarrow A'Q,&
       Z\otimes Y\longmapsto1\otimes\gamma^{-1}(ZY).
 \end{array}
\]
These formulas respect the balancing because
\(\gamma|_{\mathcal A}=\alpha\).
Under the preceding identification these are the commuting
comparison maps of \cite[(3.27)--(3.30)]{GKRV}. We spell out
the resulting adjunction to identify the functors and shifts. Denote Hochschild homology
over the relevant algebra by angle brackets. Induction is
\[
 \langle A'\rangle\xrightarrow{uA'}\langle QPA'\rangle
  \simeq\langle PA'Q\rangle\xrightarrow{\phi Q}
  \langle H'PQ\rangle\xrightarrow{H'e}\langle H'\rangle .
\]
The unlabeled arrow is cyclic permutation. To compare with the
map of pairs above, first apply \(Q\phi\) before this permutation,
by naturality. The first two maps now apply the coefficient
inclusion \(A'\to QH'P\). The remaining change of algebra
\(\langle QH'P\rangle_{\mathcal A}\simeq
\langle H'PQ\rangle_{\mathcal H}\to\langle H'\rangle_{\mathcal H}\)
is exactly the parabolic-to-ambient trace map. In fact the
two-sided bar resolution of \(PQ\) has terms
\(\mathcal H\otimes\mathcal A^{\otimes a}\otimes\mathcal H\).
The counit is induced by mapping this resolution to the bar
resolution of \(\mathcal H\) by the inclusion on the \(a\)
middle factors and then augmenting. Tensoring with \(H'\)
over \(\mathcal H\otimes\mathcal H^{\rm rev}\) leaves precisely
the inclusion on the \(a\) algebra factors of the cyclic bar.
This also identifies all faces and degeneracies.

Taking right adjoints gives
the arrows \(H'e^R,\phi^{-1}Q\), inverse cyclic permutation
and \(u^R A'\). We have identities of bimodule functors
\[
 (H'e)(\phi Q)(P\psi)=eH',
 \qquad
 (\phi^{-1}Q)(H'e^R)=(P\psi)(e^R H'),
\]
where the first identifies the two balanced multiplication maps
\((X,Z,Y)\mapsto XZY\) on \(P Q H'\). Here the right action in
\(H'\) applies \(\gamma\) to the factor \(\gamma^{-1}(ZY)\)
in the formula for \(\psi\). The second identity follows from
the first by adjunction.
Thus after cyclic permutation the reverse composite uses
\(e^R H'\), then \(\psi P\), then \(A'u^R\), exactly the trace
map for \((Q,\psi)\).

By compatibility with composition we get the trace map of
\(QP={}_{\mathcal A}\mathcal H_{\mathcal A}\) with
\((\psi P)(Q\phi)\). In general a compatible map for an
\(\mathcal A\)-bimodule \(\mathcal M\) can be written
\[
 \mathcal M A'\longrightarrow A'\mathcal M,\qquad
 Z\otimes1\longmapsto1\otimes S(Z).
\]
This identifies such maps with functors semilinear for
\(\alpha^{-1}\) on both sides. Indeed \(Y\otimes Z\) in
\(A'\mathcal M\) is \(1\otimes\alpha^{-1}(Y)Z\).
On \(QP\) the formulas give \(S=\gamma^{-1}\).

Order the double cosets \(D_1,\ldots,D_N\) by a linear extension
of Bruhat order. Let \(k_i\) be the inclusion of the closed
union up to \(D_i\), with the empty union at \(i=0\).
Open--closed localization inside that union gives triangles of
bilinear functors
\[
 j_{D_i,!}j_{D_i}^*\longrightarrow k_i k_i^*
                 \longrightarrow k_{i-1}k_{i-1}^* .
\]
Here the arrows come from the counit and unit in the closed
union, followed by extension to \(\mathcal H\). In particular
the tower starts at the identity and ends at zero. Precomposing
the tower with \(S\) gives a filtration of compatible maps for
the single bimodule \(QP\), without requiring that \(S\) preserve
any member of the tower.
For a fixed bimodule the trace construction is exact in the
compatible map. Indeed it composes that map with fixed functors
and tensors it with identities. These operations preserve
pointwise cofibers, as can also be checked by precomposition
with the universal balanced functor of each relative tensor
product.

For each term use the cyclicity of
\cite[\S3.2.4, (3.5)]{GKRV}. If
\(i:\mathcal N\to\mathcal M\) is bilinear and
\(t:\mathcal M\to\mathcal N\) semilinear, the trace maps for
\((\mathcal M,it)\) and \((\mathcal N,ti)\) are isomorphic.
We require both bimodules to admit right adjoints. In our
application \(\mathcal M=QP\), \(i=j_{D,!}\) and \(r=j_D^*\)
satisfy \(ri=1_{\mathcal N}\). To see explicitly that this
retract has a right adjoint, identify \(\mathcal M^R\) with
the category of continuous left \(\mathcal A\)-linear functors
\(\mathcal M\to\mathcal A\) by the counit pairing. Its inverse
sends \(f\) to \((\mathrm{id}\,f)u_{\mathcal M}(1)\).
Take the analogous functor category for \(\mathcal N^R\) and
write \(i^\vee,r^\vee\) for precomposition. Then
\(i^\vee r^\vee=1\) and \(r^\vee i^\vee\) is the mate of \(ir\).
Use
\[
 u_{\mathcal N}=(i^\vee\,r)u_{\mathcal M},\qquad
 e_{\mathcal N}=e_{\mathcal M}(i\,r^\vee).
\]
In each triangle the middle projector moves across the pairing
to its mate and cancels by \(ri=1\) or \(i^\vee r^\vee=1\),
leaving the corresponding triangle for \(\mathcal M\) restricted
to the retract. In (3.5) the two vertical bimodules
are \(\mathcal M,\mathcal N\), the horizontal ones the
twisted bimodule \(A'\) and the identity. The two squares
carry \(t\) and \(i\), respectively, with the compatible
maps interpreted as above. Taking
\(i=j_{D,!}\) and \(t=j_D^*\gamma^{-1}\) gives
\eqref{gum:diagonal-map}, without any stability hypothesis on
\(D\) under the twist. Taking right adjoints \emph{of these
semilinear maps} gives the asserted \(T_D\). In the applications
all resulting trace terms will preserve compacts, so the finite
filtration restricts to compacts as well.

Finally, for a monoidal equivalence \(\Xi\) preserving
\(\mathcal A\), replace each stratum projector by
\(\Xi j_{D,!}j_D^*\Xi^{-1}\). Equivalently calculate with
\(\Xi^{-1}\gamma\Xi\) and conjugate the answer by the trace
equivalence induced by \(\Xi|_{\mathcal A}\).
If \(\Xi\) preserves both extension images for a particular
\(D\), the transported projector for \(D\) agrees with the
original one. Indeed the kernel of the localization \(j_D^*\)
is the left orthogonal to the image of \(j_{D,*}\), so \(\Xi\)
descends to the quotient. On the image of \(j_{D,!}\) this
localization is an equivalence with inverse \(j_{D,!}\).
Thus the descended action intertwines the sections given by
extension by zero. The argument is compatible with the two
parabolic actions, transported by \(\Xi|_{\mathcal A}\).
\end{proof}

\subsection{Identifying the functor on a double coset}
\label{gum:balance}

Let \(x\) be the minimal representative of \(D\), and let \(e_x\)
be the standard on its closed cell in \(\mathcal H_D\), equivalently
the costandard there. Thus \(j_{D,!}e_x=\Delta_x\) and
\(j_{D,*}e_x=\nabla_x\). For \emph{every} \(D\) it generates
\(\mathcal H_D\) under the two parabolic actions. Indeed every
element of \(D\) has a length-additive factorization \(uxv\) with
\(u,v\in W_I\) by \cite[Corollary~2.8]{BKPST}, so we obtain
all the standards this way.
Consequently \(T_D(e_x)=0\) implies \(T_D=0\), hence \(S_D=0\).

For the surviving cosets we will have a common standard parabolic
\[
 W_J=W_I\cap xW_Ix^{-1}=W_I\cap x^{-1}W_Ix,
\]
with \(x\) permuting its simple roots. Put
\(\mathcal C=\mathcal H_J\) and let
\(\xi=(d_x^{-1})_*\) on \(\mathcal C\), with the full torus
action included. We need a uniqueness statement since the effect
of a functor on the generator alone need not determine the effect
on morphisms.

\begin{lemma}\label{gum:balance-lemma}
There is an equivalence of \(\mathcal A\)-bimodules
\begin{equation}\label{gum:bal}
 \mathcal A\otimes_{\mathcal C,\xi}\mathcal A
 \ \xrightarrow{\ \sim\ }\ \mathcal H_D,\qquad
 U\otimes V\longmapsto U e_x V,
 \qquad (UZ)\otimes V\simeq U\otimes \xi(Z)V .
\end{equation}
Let \(\beta_l,\beta_r\) be monoidal automorphisms of
\(\mathcal A\) preserving \(\mathcal C\), with a monoidal
identification \(\beta_r\xi\simeq\xi\beta_l\) there.
Let \(T\) be a continuous bimodule functor on \(\mathcal H_D\)
semilinear for \(\beta_l\) on the left and \(\beta_r\) on the right.
If \(T(e_x)\simeq e_x\), then under \eqref{gum:bal} it is
isomorphic, with its two actions, to
\[
             U\otimes V\longmapsto\beta_l(U)\otimes\beta_r(V)
\]
balanced by the given identification.
\end{lemma}

\begin{proof}
The balancing \(Z e_x\simeq e_x\xi(Z)\) follows from
\eqref{gum:transport} by applying the fully faithful \(j_{D,!}\).
For the equivalence let \(u\) run over the minimal representatives
in \(W_I/W_J\) and \(v\) over \(W_I\). The pairs
\(\Delta_u\otimes\Delta_v\) generate the source by factoring
the first index and using the balancing. The same is true of
the costandard pairs. Their pairings are
\[
 \operatorname{RHom}
  (\Delta_u\otimes\Delta_v,\nabla_{u'}\otimes\nabla_{v'})
  \simeq\begin{cases}R[0],&(u,v)=(u',v'),\\0,&\text{otherwise}.\end{cases}
\]
Indeed the right \(\mathcal C\)-linear functor
\(i_u:Z\mapsto\Delta_u Z\) has continuous right adjoint given by
multiplying by \(\Delta_u^{-1}\) and applying the right adjoint
of the inclusion. It sends \(\nabla_{u'}\) to zero for \(u'\ne u\)
and to the unit for \(u'=u\), by testing against the
\(\Delta_j,\ j\in W_J\), since \(\Delta_u\Delta_j=\Delta_{uj}\).
For equality the only nonzero test is on the closed identity cell
and is the free rank-one \(R\)-module. Tensor the adjunction over
\(\mathcal C\) with the second copy of \(\mathcal A\), acted on
through \(\xi\), and use the standard--costandard pairing there.
This also proves compactness of the standard pairs, since the
tensored right adjoints are continuous.

The images of the two families are the standards and costandards
of indices \(uxv\), uniquely and with additive lengths by the
double coset decomposition \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. The comparison of each nonzero
pairing is an isomorphism. Indeed the two standard-to-costandard
maps on the factors restrict to isomorphisms on their cells.
After convolution with \(e_x\) the resulting map still restricts
to an isomorphism on \(uxv\), since dropping to a smaller cell
in either factor gives only indices of smaller length. To see
that this identifies the whole pairing, use precomposition by
\(\operatorname{End}(\Delta_v)\) on the second factor.
The source pairing is free of rank one for this action by the
tensored adjunction. On the target this action gives the entire
endomorphism ring of the source standard, by left multiplication
by the invertible \(\Delta_u\Delta_x\) and full faithfulness of
\(j_{D,!}\). Thus the image contains a generator and the map
is an isomorphism.
Testing first against the generating costandards and then using
compact generation by the standards proves full faithfulness.
The images generate, proving \eqref{gum:bal}.

For uniqueness, compose with the inverse of the displayed model
functor. We are reduced to a bilinear endofunctor fixing \(e_x\)
up to isomorphism. Choose such an isomorphism. On unbalanced
pairs its extension is forced by bilinearity. We must compare
the two systems of isomorphisms \(Z e_x\simeq e_x\xi(Z)\) for
\(Z\in\mathcal C\). The functor \(Z\mapsto Z e_x\) is fully
faithful, since after \(j_{D,!}\) it is multiplication by the
invertible \(\Delta_x\). Thus the new balancing is the original
one precomposed with \(b_Z\,\mathrm{id}_{e_x}\) for a natural automorphism
\(b_Z\) of \(Z\). Balancing successively with \(Z'\) and \(Z\)
and using naturality gives
\(b_{ZZ'}=b_Z b_{Z'}\) under convolution, with \(b_1=1\).

It suffices to make this comparison on ordinary Bott--Samelson
bimodules in the Soergel model of \(\mathcal C\)
\cite[Definition~2.4.1 and Theorem~2.4.12]{EteveGeneric}.
Here one uses the monoidal realization on the additive category
of tiltings and then its extension to bounded complexes and
ind-objects. The tiltings are closed under convolution, with
mapping complexes concentrated in degree zero, and compactly
generate \cite[Theorem~3.1.7]{EteveJordan}. Thus extension from
this additive category also recovers the enhanced convolution,
by the universal property in each variable.
More explicitly, the two-sided bar resolution of \eqref{gum:bal}
tests coherence on strings \(Z_1,\ldots,Z_s\) of objects of
\(\mathcal C\). By bilinearity we can take the two outside
arguments to be units. Each functor of the string preserves
colimits separately, so transformations are determined on the
additive generators in each variable, by the universal property
of bounded complexes and ind-completion. On these generators
all the objects being compared identify with
\((Z_1\cdots Z_s)e_x\). Their mapping spaces are discrete by
full faithfulness and the ordinary bimodule description in degree
zero. Thus the unit and product identities suffice also for the
higher compatibilities of the bar resolution.

Let \(Q_0\) be the fraction field of \(R\). Over \(Q_0\) each
\(B_s=R\otimes_{R^s}R\) splits into the two graph bimodules for
\(1,s\), the graph for \(w\) having right action twisted by \(w\).
Their products split into graph summands for \(W_J\).
This is the localization calculation of
\cite[\S3.6, Lemma~3.20]{EW}. It works over the completed
ring since \(R=R^s\oplus l_sR^s\) for a linear form
\(l_s\) defining the wall, and \(f\,s(f)\in R^s\)
is nonzero for each \(0\ne f\in R\).
Every map between localized products comes from localization
of bimodule maps. Indeed these products are finite free on the left
and right linearity is given by the equations for the finitely
many logarithmic coordinates. These suffice for power series by
continuity, or by the graph decomposition over \(Q_0\) and the
faithfulness of the action on the linear coordinates. Naturality
therefore gives a scalar \(b_w\) on each graph type, independent
of its occurrence, and multiplication gives
\[
                   b_{uv}=b_u\,u(b_v),\qquad b_1=1 .
\]
For a simple \(s\) let \(l_s\) define its reflecting hyperplane.
Since \(R=R^s\oplus l_s R^s\), the two evaluations embed
\(\operatorname{End}(B_s)=R\otimes_{R^s}R\) in \(R\oplus R\)
with image the pairs congruent modulo \(l_s\).
Thus \(b_s\) is a unit congruent to \(1\) modulo \(l_s\).
Every \(b_w\) is consequently a unit with constant term \(1\).
The average \(b=|W_J|^{-1}\sum_w b_w\) is a unit and
\(b_w=b/w(b)\). Multiplying the chosen isomorphism on \(e_x\)
on the left by a unit \(a\) replaces \(b_w\) by
\(a b_w/w(a)\), since on \(Z e_x\) the two changes act on
the left and right of \(Z\). Taking \(a=b^{-1}\) therefore
makes the two balancings agree. Equality after localization implies
equality on the original products by freeness. This proves the
claimed isomorphism of functors.
\end{proof}

\paragraph{Interpretation of the surviving terms.}
First let \(\beta_l=\beta_r=\beta\). For the functor in
Lemma~\ref{gum:balance-lemma}, take its inverse as the semilinear
map \(S\). Let \(B_\beta\) be the trace induction for the commuting
inclusion \(\mathcal C\subseteq\mathcal A\) with twist \(\beta\).
The trace contribution is
\begin{equation}\label{gum:term}
 B_\beta\,\mathcal T(\xi^{-1})\, B_\beta^R ,
\end{equation}
where the middle functor is on the trace of \(\mathcal C\)
for \(\beta|_{\mathcal C}\). Indeed factor \eqref{gum:bal} as
\[
 {}_{\mathcal A}\mathcal A_{\mathcal C}
   \otimes_{\mathcal C}\mathcal C_{\xi^{-1}}
   \otimes_{\mathcal C}{}_{\mathcal C}\mathcal A_{\mathcal A}.
\]
The middle factor satisfies \(Z\cdot1=1\cdot\xi(Z)\).
The three compatible maps in the proof of
Lemma~\ref{gum:diagonal} and for the commuting relabeling
compose to \(U\otimes V\mapsto\beta^{-1}(U)\otimes\beta^{-1}(V)\).
This proves \eqref{gum:term} by composition on traces.

In the geometric applications choose lifts on the common Levi
preserving a pinning, with Frobenius acting on root parameters
by the field power. Such adjustments by the torus exist since
the simple roots give a surjection of tori onto a product of
copies of \(\mathbb G_m\). Changing a Frobenius lift by a torus
element identifies the rational data by Lang's theorem on the
torus. When the prescribed actions commute on the torus and
on the simple roots, the adjusted maps commute on the pinned
Levi. Then \(\mathcal T(\xi^{-1})\) is the exact transport on
representations by the corresponding based automorphism \(d_x\).
In fact it acts on every factor on the tuples used to prove
\eqref{gum:natural}, preserving the partial multiplications,
the twisted last face and the quotient maps to the descent
diagram. On the identity orbit in the twisted conjugation stack
the resulting map is precisely its map on the stabilizer.
If the induced map of adjoint Levis is the identity, this
transport fixes every unipotent label by
Proposition~\ref{iso:main}. It is then isomorphic to the identity
on the split semisimple derived category. This includes the
exchange of two auxiliary torus cycles.

The same argument works for an isomorphism between two based
Frobenius data. In particular, if \(p\) normalizes the simple
roots of \(I\) and \(p c'=c\theta(p)\), the identification on
the Levi given by \(\operatorname{Ad}(\Delta_p)\) intertwines
the twists whenever the corresponding braid identity holds.
Its trace is the based transport just described. This assertion
is independent of the chosen intertwining isomorphism. Indeed
the twisted regular bimodule for \((d_p)_*\) is the case \(J=I\),
\(x=p\) of \eqref{gum:bal}. Both compatible equivalences have
semilinear inverses sending its generator to itself, so the
two-twist version of Lemma~\ref{gum:balance-lemma} identifies
them. The same uniqueness holds for the twisted regular bimodule
of a based diagram automorphism, including one outside the Weyl
group. In this case \eqref{gum:bal} with \(\mathcal C=\mathcal A\)
and \(\xi\) the inverse automorphism is simply the twisted
regular bimodule by definition, with generator the unit.
The uniqueness proof uses only the full faithfulness of
\(Z\mapsto Z e_x\), which here is an equivalence.
In particular the case of the identity relabeling compares
two intertwining isomorphisms for the same based maps, for
instance those obtained by transport in two stages or by
transport along the product lift.
Inverse braid conjugations are handled by inverting the
resulting trace equivalence.

\paragraph{Changing the twist on a stratum.}
Let \(l\) be an invertible object of \(\mathcal A\). Replacing
\(T_D\) by \(\operatorname{Ad}(l)T_D\) changes \(\alpha\) to
\(\alpha'=\operatorname{Ad}(l)\alpha\). The contributions are
conjugate by the equivalence
\begin{equation}\label{gum:inner}
 E_l:\mathcal T(\mathcal A,\alpha')\xrightarrow{\sim}
       \mathcal T(\mathcal A,\alpha),\qquad X\longmapsto Xl
 \quad\text{on coefficient objects}.
\end{equation}
Indeed the new left adjoint is
\(S'=S_D\operatorname{Ad}(l^{-1})\). Applying \(E_l^{-1}\)
before its compatible map and \(E_l\) afterwards takes
\(Z\otimes1\) to
\[
    l\otimes S'(Zl^{-1})
       \simeq1\otimes\alpha^{-1}(l) S_D(l^{-1}Z)
       \simeq1\otimes S_D(Z),
\]
as required. In particular for \(l=\Delta_a\) a smaller relative
word with \(\alpha'\) preserving \(\mathcal C\), the composite
\(E_l B_{\alpha'}\) is relative induction for \(a\) shifted by
\([\ell(a)]\), by \eqref{gum:coeff}. In \eqref{gum:term} the
shift cancels against that of its right adjoint.

\subsection{Which double cosets can contribute?}

For a Weyl group element \(h\) use its reduced lift and set
\(\gamma_h=\operatorname{Ad}(\Delta_h)\mathcal F\).
The following argument works in all the types under consideration.
\begin{equation}\label{gum:two}
\begin{aligned}
 \operatorname{RHom}(\Delta_y,\gamma_h\nabla_x)\ne0
 &\ \Longrightarrow\
 yh\le h\theta(x),\qquad
 \theta(x)h^{-1}\le h^{-1}y .
\end{aligned}
\end{equation}
If \(yh=h\theta(x)\), the Hom complex is free of rank one over
\(\operatorname{End}(\Delta_y)=R\) in degree zero.

For the open-face comparison and the test with a Levi
cover see \cite[Lemma~3.2.5 and Theorem~3.5.2]{Eteve}
and \cite[Lemma~27.1, especially (27.3)]{BZhang}.
Here are the details of the two independent indices in
\cite[Lemmas~3.3.1, 3.3.6--3.3.8]{Eteve}, restricted to the
unipotent monodromy summand. In these filtrations the extremal
term occurs once, with no shift, by Lemmas~3.3.1 and
3.3.6 there.

Move \(\nabla_{h^{-1}}\) from
the right of the target to the right of the source as \(\Delta_h\).
In the resulting pair
\(\Delta_y\Delta_h,\Delta_h\nabla_{\theta(x)}\), the standard
indices in the source filtration are at least \(yh\) and those
in the target filtration at most \(h\theta(x)\).
A map in any degree from \(\Delta_i\) to \(\Delta_j\) requires
\(i\le j\), by restriction to the support of \(\Delta_j\).
In the equality case the extremal terms occur once unshifted
and all other pairings vanish. The surviving pairing is the
endomorphism ring of the extremal standard. It is free over
the original \(R\) since the left monodromy action is unchanged
by convolution on the right and identifies \(R\) with the
endomorphisms of each standard. For the second comparison
multiply the original pair on the left by \(\nabla_{h^{-1}}\).
The mixed product \(\nabla_{h^{-1}}\Delta_y\) is filtered by
standards of indices at most \(h^{-1}y\). Indeed inversion
reverses convolution and sends a standard or costandard to
the same kind of object with inverse index in this monodromy
summand, so the mixed filtration also applies in this order.
The target
\(\nabla_{\theta(x)}\nabla_{h^{-1}}\) is filtered by costandards
of indices at least \(\theta(x)h^{-1}\). The
standard--costandard pairing gives the other inequality.

In particular, for the minimal \(x\in D\), the tests of
\(j_D^!\gamma_h\nabla_x\) by all standards of \(\mathcal H_D\)
are the displayed Hom complexes for \(y\in D\).
If they vanish except at \(x\), the restriction to the open
complement of that closed cell is zero, by adjunction and
generation there. The remaining test determines the object
on the cell under its equivalence with \(D(R)\).
In the equality case this gives exactly \(e_x\).
We will also use that \(j_D^!\nabla_y=0\) for \(y\notin D\),
by the same tests.

For now \(d\ne2\).  To apply \eqref{gum:two} we first change the
ordering of the outer coordinates.  We need a permutation \(b\)
acting separately on the \(L\)'s and the \(H\)'s such that
\[
 c'=bc\theta(b^{-1}),\qquad
 \Delta_{b^{-1}}\Delta_{c'}=\Delta_c\Delta_{\theta(b^{-1})},
\]
and such that \(g'=-c'\omega\) has a vector \(z\) satisfying
\begin{equation}\label{gum:angular}
 (g'+g'^{-1})z=\lambda z,\qquad
 z|_I=0,\qquad z_{L_1}<\cdots<z_{L_p}<0<z_{H_r}<\cdots<z_{H_1}.
\end{equation}
Empty strings are omitted.  This is a dominant vector for the roots
\(e_j-e_i,\ i<j\).

For odd \(d\), assign along the cycle of \(c\omega\), starting with
\(L_1\), the values
\[
 (-1)^{j+1}\sin((j+\eta)\pi/d),\qquad
 0\le j<d,\qquad 0<\eta<1/2 .
\]
Sort the values increasingly by \(b\).  There are \(p\) negatives
on the \(L\)'s and \(r\) positives on the \(H\)'s.  They are distinct
since \(2\eta\) is not an integer.  Subtracting \(u\) inside the sine
defines a path \(z(u)\), with zero entries on \(I\), satisfying
\(z(u+\pi/d)=g'z(u)\).  Thus \eqref{gum:angular} holds with
\(\lambda=2\cos(\pi/d)\).  Every coordinate difference other than
those internal to \(I\) is a nonzero sinusoid with precisely one
zero in \(0<u<\pi\) and none at the multiples of \(\pi/d\).
The \(d\) subintervals have equal crossing counts.  Since
\(-\omega\) preserves the positive roots and \(g'\) preserves the
positive subsystem on \(I\), this gives
\[
 \ell(c')=\frac{\binom n2-\binom m2}{d}=m+r=\ell(c).
\]
The last equality also follows from the explicit initial string
in \eqref{gum:words}.  The permutation \(c\) is increasing on
each of the two intervals obtained by reversing the outer intervals
by \(\omega\).  Thus \(c\theta(b^{-1})=b^{-1}c'\) is length-additive
on the right-hand factorization of \(\Delta_c\Delta_{\theta(b^{-1})}\)
and hence on both factorizations.  This proves the braid identity.

For even \(d=2r>2\), assign the values
\[
 -\sin((i-1+\eta)\pi/r),\quad \sin((i-1+\eta)\pi/r)
 \quad\text{to }L_i,H_i,
\]
respectively, with the same choice of \(\eta\).
Here \(b\) commutes with \(\omega\).  Put \(v'=bvb^{-1}\).
The analogous path satisfies \(z(u+\pi/r)=v'z(u)\) and
\(\omega z(u)=-z(u)\).  The same crossing count gives
\(\ell(v')=2m+d-1\) and
\(\ell((v')^j)=j\ell(v')\) for \(1\le j\le r\).
For \(v\) itself, the outer action in one-line order moves the
last low coordinate to the first high value \(H_1\) and the first
high coordinate in increasing order to \(L_1\).  Its \(j\)-th power
moves the last \(j\) low coordinates to \(H_1,\ldots,H_j\),
and the \(j\) high coordinates nearest \(I\) to \(L_1,\ldots,L_j\)
in reverse order of positions.  The \(2j\) moved across \(I\)
give \(2jm\) inversions involving \(I\).  Among the outer coordinates
there are \(2\binom j2\) inversions within the two crossing groups,
\(j^2\) between them and \(2j(r-j)\) against the other coordinates.
Thus \(\ell(v^j)=j(2m+d-1)\) as well.  Since \(v\) is increasing on
each outer interval, the same length argument gives
\(\Delta_{b^{-1}}\Delta_{v'}=\Delta_v\Delta_{b^{-1}}\).
Taking the powers of the two conjugate braids yields the required
identity for \(c\), and \eqref{gum:angular} holds with
\(\lambda=2\cos(k\pi/r)\).

Let \(\Xi=\operatorname{Ad}(\Delta_{b^{-1}})\).  It preserves
\(\mathcal A\) and \(\gamma_{c'}=\Xi^{-1}\gamma\Xi\).
Transport the filtration in Lemma~\ref{gum:diagonal} by \(\Xi\).
In these coordinates we first calculate with \(\gamma_{c'}\).

\begin{lemma}\label{gum:cosets}
Exactly \(d\) contributing double cosets have minimal
representatives preserving \(I\). Each contributes the identity.
The only other possible contribution,
when \(m\ge d\), comes from the double coset \(D_*\) in which all
outer coordinates map into \(I\).
\end{lemma}

\begin{proof}
Let \(x\) be the minimal representative of \(D\).  Since \(e_x\)
generates \(\mathcal H_D\) under the two parabolic actions, a nonzero
contribution requires
\(\operatorname{RHom}(\Delta_y,\gamma_{c'}\nabla_x)\ne0\)
for some \(y\in D\).  Apply \eqref{gum:two}.  In the reflection
representation with diagram operator \(-\omega\) this gives
\[
 yg'\le g'x,\qquad xg'^{-1}\le g'^{-1}y ,
\]
in the coset order transported by the diagram operator.
Write \(P_E\) for projection onto the span \(E\) of the outer
coordinates.  Since \(x,y\) are in the same double coset,
\(P_E y|_E=P_E x|_E\).  Pair both comparisons with \(z\) on the
two sides.  All four pairings use only the indicated outer matrices,
because \(g'\) preserves \(E\).  The total decrease is therefore
\[
 \langle x(g'+g'^{-1})z,z\rangle
 -\langle xz,(g'+g'^{-1})z\rangle=0.
\]
At a Bruhat step \(u\mapsto s_\beta u\) the decrease is
\(2\langle z,\beta\rangle\langle z,u^{-1}\beta\rangle/
\langle\beta,\beta\rangle\ge0\).  Each step must multiply on the
left or right by a reflection of \(W_I\), by \eqref{gum:angular}.
Projecting the first comparison onto \(E\) now shows that
\(P_E x|_E\) commutes with the outer cycle of \(c'\omega\).
The zero columns form a union of cycles.  Thus either all columns
are zero or this is a permutation commuting with a \(d\)-cycle.
All-zero columns are possible exactly for \(m\ge d\) and give just
one double coset, since the two copies of \(S_m\) relabel all inner
rows and columns independently.

Otherwise \(x\) is a power of the outer cycle and fixes \(I\)
pointwise.  Hence \(xc'=c'\theta(x)\).
For \(y=u x,\ u\in W_I\), the length of \(yc'\) is
\(\ell(u)+\ell(xc')\), since \(xc'\) carries \(\omega I\)
increasingly to \(I\).  Thus \eqref{gum:two} forces \(y=x\).
The Hom complex is \(R[0]\) there. By the closed-cell test following
\eqref{gum:two},
\(j_D^!\gamma_{c'} j_{D,*}(e_x)\simeq e_x\).
Apply Lemma~\ref{gum:balance-lemma} with \(J=I\).
The permutation \(x\)
commutes with \(c'\omega\), and the induced relabeling acts only on the
outer torus.  Its trace contribution is the identity, which remains
the identity after transporting back by \(\Xi\).
\end{proof}

For the remaining coset \(D_*\) we may return to the original
ordering in \eqref{gum:words}.  Indeed every simple factor used
in \(b\) acts within one outer interval.  Left or right multiplication
by such a simple reflection preserves \(D_*\) and its complement.
Consequently \(\Xi\) preserves both images of \(j_{D_*,!}\)
and \(j_{D_*,*}\), generated by the standards and costandards of
that coset respectively. By the last assertion in the proof of
Lemma~\ref{gum:diagonal} it carries the projector
\(j_{D_*,!}j_{D_*}^*\) to the same projector.  Its contribution in
the transported filtration is therefore computed with the original
\(\gamma\) and the original \(D_*\).

\subsection{The exchange of two cycles}

Assume \(m\ge d\).  Let \(x\) now be the minimal representative of
\(D_*\).  It interchanges \(L_i\) with \(B_i=p+i\) and \(H_i\)
with \(D_i=n-r+1-i\), and fixes the middle interval
\[
 J=[2p+1,n-2r],\qquad |J|=m-d.
\]
These formulas are the unique increasing matches on the inner
positions and on the inverse inner positions.  Let \(a\in W_I\)
be the word \eqref{gum:words} on the \(m\) inner positions,
adjoining \(d\) to \(m-d\).  Thus the two sets of outer coordinates
for this smaller problem are the \(B_i,D_i\).
Set \(h=ac\), with \(\ell(h)=\ell(a)+\ell(c)\).
On the two sets of \(d\) coordinates the permutation \(\sigma=h\omega\)
acts by the same cycle, and on \(J\) it acts by reversal.
In particular \(xh=h\theta(x)\).  We will show
\begin{equation}\label{gum:exchange}
 j_{D_*}^!\gamma_h(\nabla_x)\simeq e_x .
\end{equation}
This is a calculation on the \emph{whole} double coset.  The
correction by \(a\) in \(h\) will be removed by \eqref{gum:inner}.

\begin{lemma}\label{gum:odd}
Equation \eqref{gum:exchange} holds for odd \(d\).
\end{lemma}

\begin{proof}
For \(y\in D_*\), nonvanishing in \eqref{gum:two} implies
\begin{equation}\label{gum:rank}
 y\sigma\ge\sigma x,\qquad x\sigma^{-1}\ge\sigma^{-1}y .
\end{equation}
Multiplying by \(\omega\) reverses Bruhat order, on the right
in the first comparison and on the left in the second.
For \(u\ge v\) the entries of \(u\) on an initial interval,
sorted increasingly, are componentwise at least those of \(v\).
On a final interval the inequality is reversed.  This follows
already by considering a single increasing transposition step.

On the first \(i\le r\) positions the first comparison gives
\(\{y(H_1),\ldots,y(H_i)\}\) at least the largest \(i\) inner
values \(\{D_1,\ldots,D_i\}\).  Hence \(y(H_i)=D_i\) successively.
At \(L_1\) the second comparison gives
\(\sigma^{-1}y(L_1)\le B_p\).  The only possibilities for
\(y(L_1)\) are then \(D_1,\ldots,D_r,B_1\), so it must equal
\(B_1\).  On the last \(i\le r\) positions the first comparison
gives \(\{y(L_2),\ldots,y(L_{i+1})\}\) at most
\(\{B_2,\ldots,B_{i+1}\}\).  These are the smallest available
inner values.  This determines \(y\) on the outer coordinates.

For the inverse, the two comparisons become
\(\sigma^{-1} y^{-1}\ge x\sigma^{-1}\) and
\(\sigma x\ge y^{-1}\sigma\).
On the last \(i\le r\) positions the first forces
\(\sigma^{-1} y^{-1}(H_i)=B_i\), by the smallest possible values.
On the first \(p\) positions the second now forces
\(y^{-1}(L_1)=B_1\), after deleting the common \(D_i\)'s.
The first on the first \(i+1\) positions gives successively
\(\sigma^{-1}y^{-1}(L_{i+1})=D_i\), by deleting the common \(B_p\)
and using the largest possible values.  This includes \(d=1\)
by omitting the empty strings.

Only \(J\) remains.  In the first comparison of \eqref{gum:rank}
both permutations agree outside \(J\) and the right side restricts
to reversal on \(J\), its longest permutation.  Hence \(y=x\).
At \(x\) the equality case of \eqref{gum:two} applies, proving
\eqref{gum:exchange} by the same closed-cell test as above.
\end{proof}

\begin{lemma}\label{gum:even}
Equation \eqref{gum:exchange} holds for even \(d=2r>2\).
More generally the omission test in the proof holds for \(r\ge1\)
and \(1\le k\le r\) with the words \(u^k,v^k\) defined there.
\end{lemma}

\begin{proof}
Use \(v\) on the outer coordinates and let \(u\) be its copy on
the inner coordinates, so \(a=u^k,\ c=v^k\).  The argument below
works for \(1\le k\le r\).  Here \(\theta(x)=x\).  Filter
\begin{equation}\label{gum:product}
 \Delta_{u^k}\Delta_{v^k}\nabla_x
              \nabla_{v^{-k}}\nabla_{u^{-k}}
\end{equation}
by costandards, starting at the middle and working first to the right,
then to the left.  The following two rules follow from the rank-one
triangles of \cite[Lemma 2.4.19]{EteveGeneric} or
\cite[\S3.3]{Eteve}.
\begin{itemize}
\item Right multiplication of \(\nabla_z\) by \(\nabla_{s_i}\)
gives the term \(\nabla_{zs_i}\) once without shift.  Extra terms
with unchanged index are possible only if \(z(i)>z(i+1)\).
\item Left multiplication of \(\nabla_z\) by \(\Delta_{s_i}\)
gives the term \(\nabla_{s_i z}\) once without shift.  Extra terms
with unchanged index are possible only if
\(z^{-1}(i)<z^{-1}(i+1)\).
\end{itemize}
Indeed the cone of \(\Delta_s\to\nabla_s\) is filtered by
shifts of the unit, by the two triangles through \(B_s\).
In the first rule at a descent replace the last \(\nabla_s\)
by \(\Delta_s\) and these extra terms. In the second rule at
an ascent replace \(\Delta_s\) by \(\nabla_s\) and the shifted
extra terms. The opposite cases are length additivity and
inverse cancellation respectively.
For analyzing support we call the extra choice an omission.
For the second rule we record \(z^{-1}\) as a list, so in both rules
we are interchanging entries at adjacent positions in a list.
In either case one copy of the outer word uses the two passes
\(P_1,P_2\) in that order, where
\[
  P_1=(s_r,s_{r+1},\ldots,s_{n-1})
  \qquad\text{and}\qquad
  P_2=(s_{n-r-1},s_{n-r-2},\ldots,s_1).
\]
On the first pass the entry at position \(r\) is carried to the
right, and on the second the entry at \(n-r\) is carried to the left.
An omission replaces the carried entry by the one it meets.
In the first rule this replacement decreases the entry on a rightward
pass and increases it on a leftward pass.  In the second rule the two
monotonicities are reversed.  An entry that reaches position \(1\)
or \(n\) stays in the outer positions during any subsequent \(r-1\)
copies of the word.  Indeed it can move at most one place toward the
middle per copy until it reaches the inner edge of its outer interval.

\smallskip
\noindent\emph{Right multiplication.}
Suppose the first \(j<k\) copies of the outer word have been executed
without any omission.  The current list is \(x v^{-j}\).
In increasing order of positions its low and high outer intervals read
\[
 \begin{array}{l}
 D_{r-j+1},\ldots,D_r,\ B_1,\ldots,B_{r-j},\\
 D_{r-j},\ldots,D_1,\ B_r,\ldots,B_{r-j+1}.
 \end{array}
\]
In the middle interval the entries are the \(L_i\)'s, the unchanged
interval \(J\), and the \(H_i\)'s in increasing order.
The first pass starts with \(B_{r-j}\).  The only smaller entries
it can meet are low outer values.  An omission therefore brings
a low value to position \(n\).  If there is no omission, the second
pass starts with \(D_{r-j}\), and the only larger entries it can
meet are high outer values.  An omission brings a high value to
position \(1\).

It follows that a first omission leaves, after all \(k\) copies,
either a low value in the last \(k\) positions or a high value
in the first \(k\) positions.  The subsequent inner word
\(\nabla_{u^{-k}}\) cannot change those positions.  In the inverse
list used for the left multiplication, this means that some high
outer position contains one of the smallest \(k\) numbers, or
some low outer position contains one of the largest \(k\) numbers.

Neither defect can be removed by the second rule.  A number among
the smallest \(k\) in a high position moves left by at most one
on a rightward pass.  If it reaches \(n-r\), the following
leftward pass carries a number at most that small all the way
to position \(1\).  Otherwise it stays in the high interval.
Likewise a number among the largest \(k\) in a low position
stays in that interval unless it starts a rightward pass at
\(r\), in which case a number at least that large reaches
\(n\).  Once at an extreme, such a number stays in the outer
intervals through the remaining passes.  Thus an omission in
the right outer word always precludes membership in \(D_*\),
which requires that no outer position contain an outer value,
equivalently the same condition on the inverse list.

If the right outer word is executed in full, the restriction of
\(xv^{-k}\) to the middle positions is increasing.  Hence
multiplication by \(\nabla_{u^{-k}}\) is length-additive and
admits no omissions.

\smallskip
\noindent\emph{Left multiplication.}
After \(j<k\) full copies on the left the inverse list is
\(x u^k v^{t}\), \(t=k-j\), since \(u,v\) commute.
The two outer intervals now read
\[
 \begin{array}{l}
 B_{t+1},\ldots,B_r,\ D_1,\ldots,D_t,\\
 B_t,\ldots,B_1,\ D_r,\ldots,D_{t+1}.
 \end{array}
\]
The middle list consists of the outer values and \(J\) in some
order.  On the first pass an omission can first replace \(D_t\)
only by a high outer value, so a high value reaches \(n\).
If this pass is complete, an omission on the second pass can
first replace \(B_t\) only by a low outer value, so a low value
reaches \(1\).  As before either outcome precludes membership
in \(D_*\).  Without omissions the resulting index is \(u^{-k}x\),
and the remaining product is
\[
 \Delta_{u^k}\nabla_{u^{-k}x}=\nabla_x
\]
by minimality of \(x\) on the left and inversion of braid kernels.
Every step of this last multiplication is a descent, so none
admits an omission.
Thus the only surviving filtration term on applying \(j_{D_*}^!\)
to \eqref{gum:product} is \(j_{D_*}^!\nabla_x=e_x\) without
a shift. This proves
\eqref{gum:exchange}.
\end{proof}

\subsection{Conclusion of the relative calculation}

\begin{proof}[Proof of Theorem~\ref{gum:main}]
Assume first that \(d\ne2\). When \(m\ge d\), the functor \(T_{D_*}\)
of Lemma~\ref{gum:diagonal} corrected by \(\operatorname{Ad}(\Delta_a)\)
is \(j_{D_*}^!\gamma_h j_{D_*,*}\), by parabolic bilinearity.
Lemmas~\ref{gum:odd} and~\ref{gum:even} show that it sends the
minimal generator to itself.  On the common block \(J\) the twist
is unitary and the relabeling \(x\) is the identity.  On the two
sets of \(d\) torus coordinates, \(x\) exchanges two identically
ordered cycles and commutes with the corrected twist.
Apply Lemma~\ref{gum:balance-lemma} with
\(\beta_l=\beta_r=\operatorname{Ad}(\Delta_a)\alpha\).
In \eqref{gum:term} the middle transport is trivial on labels,
and \eqref{gum:inner} takes the two outside factors to
\(R_{m-d}[\ell(a)]\) and \(R_{m-d}^R[-\ell(a)]\).
Thus this contribution is \(R_{m-d}R_{m-d}^R\). Additional torus factors
carried along in the smaller problem give just the trivial unipotent
module.  Together with Lemma~\ref{gum:cosets} this proves
\eqref{gum:mackey}.

Induct on \(m\) for the fixed \(d\).  For an irreducible \(M\), the
derived endomorphism complex of \(R_m M\) is filtered by \(d\) copies
of \(K[0]\) and, when \(m\ge d\), by
\[
 \operatorname{RHom}(M,R_{m-d}R_{m-d}^R M).
\]
The last complex has cohomology only in degree zero.  Indeed in a
bounded semisimple derived category a functor between such categories
with finite-dimensional multiplicity complexes has isomorphic left and
right adjoints, by taking the transpose matrix of the dual multiplicity
complexes.  Thus the last term is isomorphic to
\(\operatorname{REnd}(R_{m-d}^R M)\).  For each irreducible \(N\)
of \(U_{m-d}\), its multiplicity complex in \(R_{m-d}^R M\) is
\(\operatorname{RHom}(R_{m-d}N,M)\), concentrated in at most one
degree by induction.  This proves the assertion about the last term.
For \(m<d\) it is absent, giving the base cases.  The total
endomorphism complex is therefore concentrated in degree zero.
Indeed the long exact cohomology sequence preserves this property
at every extension. In a split semisimple derived category two
copies of the same simple in distinct degrees would give a nonzero
endomorphism in their degree difference. This proves disjointness.

For \(d=2,\ c=1\), the functor is ordinary Harish--Chandra induction
from \(\mathrm{GL}_1(q^2)\times U_m\), already in a single degree.

Finally the unitary character formula \cite{LSunitary} expresses
the unipotent torus characters by the symmetric-group character
table, up to the signs of the unipotent labels. For \(y\in W_I\)
the torus parameter on the middle block is the cycle type of
\(y\omega_I\), with \(\omega_I\) reversal on \(I\).
Transitivity \eqref{pre:trans} sends this torus character to
the one with parameter \(yc\omega\), adjoining exactly the
cycle of length \(d\) by \eqref{gum:words}. In symmetric functions this is
multiplication by the power sum of degree \(d\), up to the label
signs.  The Murnaghan--Nakayama rule gives absolute value one
precisely for adding a rim hook of length \(d\).  The disjointness
just proved turns those absolute values into the actual multiplicities.
\end{proof}

\begin{corollary}\label{gum:iterated}
For \(d\ne2\) the filtration \eqref{gum:mackey} splits
noncanonically on \(\mathcal D_m\). The same direct sum formula
holds for \(d=2,\ c=1\). For every \(d\) and \(h\ge1\)
the composite
\[
 R_{m+(h-1)d}\cdots R_{m+d}R_m
\]
is concentrated in one degree on each nonzero pair of simple labels.
Its multiplicity from \(\mu\) to \(\lambda\) is the number of chains
from \(\mu\) to \(\lambda\) adding \(h\) rim hooks of size \(d\).
\end{corollary}

\begin{proof}
In each component of fixed \(d\)-core, the \(d\)-quotient
identifies the rim-hook graph with a product of \(d\) Young
graphs \cite[\S\S4.1--4.2]{vLeeuwen}. If \(U\) adds a
rim hook and \(D=U^{\mathsf t}\), the differential poset
identity is \(DU-UD=d\,\mathrm{Id}\), see also
\cite[Theorem~1.2 and Corollary~1.5]{FominStanton}
for the empty core. Its \((\mu,\nu)\)-entry gives the
excess \(d\,{\bf1}_{\mu=\nu}\) of common successors over
common predecessors. Different cores give zero on both sides.

For \(d=2,\ c=1\) all multiplicity complexes are in degree
zero by ordinary induction, so the common-neighbor count already
identifies the matrices of the two sides of the direct sum formula.
For \(d\ne2\) apply \(\operatorname{RHom}(\mu,-)\) to the filtration
\eqref{gum:mackey} evaluated at \(\nu\).
By Theorem~\ref{gum:main}, the total dimension on the left is the
number of common successors.  The sum of total dimensions of the
terms on the right is the number of common predecessors plus
\(d\,{\bf1}_{\mu=\nu}\).  Equality leaves no loss of dimension in
any of the triangles.  Thus all connecting maps are zero.
In the semisimple derived categories in question a \(K\)-linear exact
functor is given by its matrix of multiplicity complexes on simples,
so this also gives the noncanonical splitting of functors.

Let \(i(\mu,\lambda)\) be the degree of the unique copy for an edge.
For a square with distinct middle labels \(\mu,\nu\), lower vertex
\(\tau\) and upper vertex \(\lambda\), the common-successor Hom
complex has degree \(i(\nu,\lambda)-i(\mu,\lambda)\).  Its unique
nonzero filtration term has degree \(i(\tau,\mu)-i(\tau,\nu)\).
Hence
\[
 i(\tau,\mu)+i(\mu,\lambda)=i(\tau,\nu)+i(\nu,\lambda).
\]
For \(d=2\) all degrees are zero with our choice \(c=1\).
In a product of Young graphs the saturated chains of any interval
are the linear extensions of the partial order on the added boxes.
Any two linear extensions are related by adjacent interchanges of
incomparable boxes, by moving the first desired box leftwards and
then inducting.  Each interchange is one of the squares above.
Consequently the sum of degrees is independent of the chain.
Composition in the semisimple categories adds the actual
multiplicities over all those chains.
\end{proof}

\paragraph{The relative full twist for \(d=2\).}
For the degree shift with constant coefficient compare
\cite[(87.1)--(87.3) and Proposition~87.1]{BZhang}.
If the positive word \(\mathbf v^2\) is used at \(r=1\), then
\(v=\omega\omega_I\), where \(\omega_I\) reverses the middle interval.
The positive lifts satisfy
\(\mathbf v^2\boldsymbol\pi_I=\boldsymbol\pi_G\)
for the respective full twists, by length additivity and \(\theta(I)=I\).
The lift of \(v\) commutes with the parabolic generators, since
\(v\) fixes their positive simple roots.
Write \(R'\) for the corresponding relative functor and \(R\) for
ordinary induction in this paragraph only.  For any \(y\in W_I\),
transitivity for relative galleries
\cite[Proposition~7.19(ii), Corollary~7.20 and (7.34)]{PDM} identifies
\[
 R'\,R\Gamma_c(X_L(\boldsymbol\pi_I\mathbf y))
 \simeq R\Gamma_c(X_G(\boldsymbol\pi_G\mathbf y)).
\]
By \cite[Theorem~4.2]{BDR} a full twist adds
\(f_H(\chi)=4|\Phi_H^+|-2A_\chi\) to the degrees of the
\(\chi\)-isotypic component in group \(H\), where \(A_\chi\)
is the degree of its generic degree polynomial.
Put \(D_H(z)=\operatorname{diag}(z^{f_H(\chi)})\)
and write \(A(z),A'(z)\) for the matrices of actual multiplicity
polynomials of \(R,R'\), with target labels indexing rows.
For the local matrix \(P(z)\) with columns the multiplicity
polynomials in \(X_L(y)\) the preceding identity says
\[
              A'(z)D_L(z)P(z)=D_G(z)A(z)P(z).
\]
The matrix \(P(-1)\) has full row rank by the unitary character
formula \cite{LSunitary}, hence \(P(z)\) has a right inverse over
\(\mathbb Q(z)\). Thus \(A'=D_G A D_L^{-1}\). This proves
the same concentration and multiplicities for the relative full
twist. It also proves the repeated assertion of
Corollary~\ref{gum:iterated} with this choice throughout, since the
successive diagonal factors cancel. The direct sum formula carries
over too, by conjugation with the same diagonal shifts at each
rank and taking adjoints. The auxiliary central tori
do not change \(f_H\), as is immediate by taking a product of
the flag variety with a point.

\begin{example}[The exchange contributes a fourth constituent]
Take \(d=m=3\) and \(\mu=(3)\) in the unitary group.
At \(k=6\) the beta-set is \(\{0,1,2,3,4,8\}\). Its
movable beads for a three-hook are \(2,3,4,8\), giving
\[
    (3,1^3),\qquad (3,2,1),\qquad (3,3),\qquad (6).
\]
There is just one removable three-hook from \((3)\),
with endpoint \(\varnothing\). Thus the diagonal entry
of the adjoint composition is \(3+1=4\). The last
unit comes from \(R_0R_0^R\) in \eqref{gum:mackey}.
For another source, \((2,1)\), the common successor is
\((3,3)\), and the common predecessor is again
\(\varnothing\).
\end{example}

\section{A separated block of negative cycles as a relative functor}
\label{sgm:section}

We return to the signed conventions of Section~\ref{ord:section},
including the conventions for low ranks.  The inner
group in this calculation need not carry a separated class.  Use
\(n=m+br\), with \(b,r\ge1\), let \(I\) be the first \(m\) coordinates
and let \(E\) be the remaining \(br\) coordinates.  Use the same
letters for their spans.  The standard parabolic \(P=LV\) has roots
of its Levi on \(I\), and \(V\) is its unipotent radical.  In
particular the full torus is part of \(L\).  Write \(g_E\) for the
element of \eqref{ord:choice} on one block of \(r\) negative cycles
of length \(b\).

In types \(B,C\) set \(\eta=\epsilon=0\).  In type \(D\) let
\(\epsilon\) be the graph exponent of the ambient group and let
\(\eta\in\{0,1\}\) be congruent to \(\epsilon-r\) modulo two.
If \(m=0\) require \(\eta=0\).  Write
\[
 g=t_I^\eta\oplus g_E,\qquad c=g t^\epsilon\in W ,
\]
where \(t_I\) is the first sign change on a nonempty \(I\) and
\(t_I^0=1\) also for empty \(I\).  The element \(c\) carries the
positive system of \(\theta(I)\) onto that of \(I\), with
\(\theta=\operatorname{Ad}(t^\epsilon)\).  The automorphism induced
on the inner based root system by \(c\theta\) is
\(\operatorname{Ad}(t_I^\eta)\).
We assume throughout this section that
\begin{equation}\label{sgm:sep}
  b>m\qquad\text{or}\qquad
  b=m,\quad \delta=0,\quad\eta=0 .
\end{equation}
Thus equality is allowed with a split inner root system in type \(D\).

Write \(F_c=\operatorname{Ad}(\dot c)F\) on \(L\) and
\(\Gamma_I=L^{F_c}\).  Use the functor on the bounded unipotent
derived categories
\[
 \mathsf R_c M=R\Gamma_c(Y(\dot c,P),K)
                         \otimes_{K[\Gamma_I]} M,\qquad
 Y(\dot c,P)=\{aV:a^{-1}F(a)\in V\dot c F(V)\}.
\]
We forget Weil structures here.  Define
\[
 C_0=C_{\widehat W(E)}(g_E)\simeq C_{2b}\wr S_r,\qquad
 C=\begin{cases}
 C_0\cap\ker(\operatorname{par}),&\delta=0,\ m=0,\\
 C_0,&\text{otherwise}.
 \end{cases}
\]
For \(a\in C\), put \(x(a)=x_I(a)\oplus a\).  Take \(x_I(a)=1\)
except when \(\delta=0,\ m>0\) and \(\operatorname{par}(a)=-1\),
in which case take \(x_I(a)=t_I\).  Thus \(x(a)\in W\).
Let \(\tau_a\) denote the permutation of unipotent labels
induced by \(x(a)\) on the based Levi with Frobenius \(F_c\).
Here and below based actions may be transported from the adjoint
ambient group as in Corollary~\ref{iso:adjoint}. We describe
this permutation explicitly in the proof.

At the level of unipotent characters the antecedent of
\eqref{sgm:sum} is the Mackey formula in
\cite[Theorem~1.35(2)]{BMM}. Indeed, for the cyclotomic
order \(2b\), the primitive \(2b\)-th eigenspaces of the
outer negative cycles have common root centralizer \(L\).
Each has a vector whose coordinates on its cycle are
nonzero and distinct up to sign, and one may vary the
multipliers on distinct cycles independently. The multiplicity of the cyclotomic factor
\(\Phi_{2b}\) in the order polynomial of the standard signed group,
with additional central tori omitted, is \(r\).
In \(B,C\) it is \(\lfloor n/b\rfloor\). In \(D\)
it is \(\lfloor(n-1)/b\rfloor\) plus one if \(b\mid n\)
and \(n/b\equiv\epsilon\pmod2\), from the last factor
\(X^n-(-1)^\epsilon\). Both expressions give \(r\)
by \eqref{sgm:sep}. Each outer cycle supplies one such factor, so the
product of their \(\Phi_{2b}\)-subtori is Sylow and \(L\)
is minimal for this order. One includes the
\(\Phi_{2b}\)-part of any additional central torus
without affecting the centralizer.
The rational relative Weyl group is \(C\). Indeed the
normalizer of \(W_Ig\) modulo \(W_I\)
\cite[Proposition~1.24(3)]{BMM} preserves the primitive
eigenspace, whose coordinate support is \(E\). In fact
every element of this coset has the same eigenspace for
a fixed primitive root of order \(2b\). No inner cycle
can contribute, as that would require a positive cycle
of length at least \(2b\) or a negative one of length
at least \(b\). At \(m=b\) a single negative inner
cycle is excluded by the split parity.
On \(E\) it must commute with \(g_E\), leaving just the
parity correction \(x_I(a)\) modulo \(W_I\). Conversely
every \(x(a)\) commutes with \(g\). Taking both Levis
equal to \(L\) in the cited Mackey formula thus gives the
sum over \(C\) on characters. For the corresponding series and
stabilizer norms see \cite[Theorem~3.2]{BMM}, and for
the relative groups in the maximal cases covered there
see \cite[Theorems~10.9 and~10.11]{PDM}. The assertion
below determines the degrees of the adjoint composition.

\begin{theorem}\label{sgm:mackey}
Under \eqref{sgm:sep}, the composition of \(\mathsf R_c\) with its
right adjoint has a noncanonical decomposition
\begin{equation}\label{sgm:sum}
       \mathsf R_c^R\mathsf R_c \simeq
       \bigoplus_{a\in C}\tau_a .
\end{equation}
Here each summand is the exact functor given by the corresponding
permutation of simples.  For irreducible unipotent \(M,N\) this gives
\begin{equation}\label{sgm:pair}
 \operatorname{RHom}_\Gamma(\mathsf R_c M,\mathsf R_c N)
   \simeq K^{\,\#\{a\in C:\tau_a N=M\}}[0].
\end{equation}
The images of simples in the same orbit are isomorphic as graded
representations.  Different orbits have disjoint supports in all
degrees.  Each target simple in the support of an orbit occurs in
one degree, with multiplicity the absolute value of its Euler
multiplicity from any one member of the orbit.
\end{theorem}

For a separated block the degree concentration is already
a consequence of \cite[Theorem~3.5.2]{Eteve}. We check the
hypotheses to make clear which part of the calculation
requires a different argument when the block is no longer
separated. For any \(m\) in the signed block notation,
including the nonseparated case, one has
\begin{equation}\label{sgm:root}
 \begin{split}
 L_c&=br^2-(1-\delta)r+2mr,\\
 (\mathbf c\theta)^{2b}&=\pi_G\pi_I^{-1}.
 \end{split}
\end{equation}
Here \(\pi_G,\pi_I\) are the ambient and inner full twists.
By Lemma~\ref{ord:minimum} the internal outer roots
contribute \(br^2-(1-\delta)r\), the mixed roots contribute
\(2mr\), and the inner roots contribute zero. The product
of the first \(b\) diagram translates of \(c\) is
\(g^b t^{\epsilon b}\). On the outer coordinates \(g^b\)
is \(-1\). For nonempty \(I\) the inner part of the product
is the identity in \(B,C\), and \(t_I^{rb}\) in \(D\).
Thus the product is \(w_0^G w_0^I\), since the longest
element in \(D_s\) is \((-1)t^s\) on its \(s\) coordinates.
For \(m=0\) use \(\epsilon\equiv r\pmod2\) in \(D\).
The length of \(w_0^G w_0^I\) is \(N_G-N_I=bL_c\), with
\(N_G,N_I\) the respective positive root counts. Its lift is
\(\Delta_G\Delta_I^{-1}\) for the two longest lifts.
These commute because opposition preserves \(I\), and both
are diagram stable. Squaring gives \eqref{sgm:root}.

Now take \(\zeta=\exp(\pi\mathrm i/b)\).
The inner-cycle exclusion above proves non-extendability
by \cite[Theorem~8.3]{PDM}. The vector of \eqref{ord:sines}
on \(E\), extended by zero on \(I\), lies on the open
face of the parabolic, and \(g+g^{-1}\) acts on it by
\(\zeta+\zeta^{-1}\). For the rootless ambient torus the
result is immediate. Otherwise the full-cover vanishing
of Section~\ref{pre:periodic} applies. Every
\(\mathsf R_c M\) for simple \(M\) is a direct summand of the
full cover as a complex of \(\Gamma\)-modules, by splitting
the right regular representation of the finite Levi.
Consequently the Hom in \eqref{sgm:pair} is concentrated
in degree zero. Its dimension is the Euler pairing already
computed from \cite[Theorem~1.35(2)]{BMM}.

We give the following proof on double cosets as well
because Section~\ref{sga:section} will require the
individual normalizing terms even when non-extendability
fails. For the partial signed permutation argument and
the type \(D\) boundary in specific block settings see
\cite[proofs of Lemma~30.14 and Proposition~31.9]{BZhang}.

\begin{proof}
By Proposition~\ref{iso:main} and Corollary~\ref{iso:adjoint}
it suffices to work in the adjoint ambient group and its standard
Levis, retaining the full torus. The signed permutations represent
the required operations on the root datum of the adjoint group.
All the Levi categories have the torsion-free lattice quotient
required in Section~\ref{gum:traces}. In particular the proof does
not require a diagram involution on an arbitrary isogenous group.
Use Lemma~\ref{gum:diagonal} with \(\mathcal A=\mathcal H_I\),
\(\gamma=\operatorname{Ad}(\Delta_c)\mathcal F\) and
\(\alpha=\gamma|_{\mathcal A}\). The shifts in
\eqref{gum:coeff} cancel. We first isolate the normalizing
terms, keeping track of which steps require \eqref{sgm:sep}.

We determine the contributing double cosets \(D=W_I x W_I\).
Take \(x\) of minimum length in \(D\).  As in
Lemma~\ref{gum:cosets}, a nonzero term requires a \(y\in D\)
with
\[
       y c\le c\theta(x),\qquad
       \theta(x)c^{-1}\le c^{-1} y .
\]
This uses \eqref{gum:two}, whose standard and costandard support
argument is independent of type.  In signed notation these read
\[
       y g\le_\delta g x,\qquad
       x g^{-1}\le_\delta g^{-1}y .
\]
Choose the vector \(v\) of \eqref{ord:sines} on \(E\) and extend
it by zero on \(I\).  If \(P_E\) denotes orthogonal projection,
then \(P_E x|_E=P_E y|_E\).  Since \(g\) preserves the two
subspaces, the sum of the decreases in \eqref{ord:loss} is
\[
 \langle x(g+g^{-1})v,v\rangle-
                  \langle xv,(g+g^{-1})v\rangle=0.
\]
All steps therefore multiply on one side by a member of \(W_I\).
In particular \(g x=d_L y g d_R\) for some \(d_L,d_R\in W_I\).
Projecting to \(E\) shows that \(P_E x|_E\) commutes with \(g_E\).
If any column on \(E\) maps into \(I\), an entire cycle of length
\(b\) does so.  This is impossible when \(b>m\).  At equality let
\(\sigma\) be the product of the signs of \(x\) on those \(b\)
columns.  They fill \(I\).  The corresponding product for \(y\)
is also \(\sigma\) since left multiplication by \(W_I\) has even
sign parity and right multiplication fixes those columns.  Now
\(g x\) has product \(\sigma\) there because \(\eta=0\), whereas
\(d_L y g d_R\) has product \(-\sigma\) because the outer cycle
is negative.  This excludes the last possible exchange.

Consequently \(x\) preserves \(I,E\), with \(x|_E\in C_0\).
Its inner restriction preserves the positive roots by minimality.
Within the signed permutations this forces the identity for
\(B,C\), and allows just \(1,t_I\) for nonempty \(I\) in type \(D\),
by the two cosets and their unique representatives of length zero.
The latter statement includes \(m=1\).  The sign parity in the
ambient group now forces precisely \(x=x(a)\) with \(a\in C\).
Conversely every such \(x\) is minimal on both sides and commutes
with \(g\).  The different \(a\)'s give distinct double cosets.
For \(y=u x\) with \(u\in W_I\), the element \(xc\) carries
the positive system of \(\theta(I)\) onto that of \(I\).
Hence \(\ell(yc)=\ell(u)+\ell(xc)\).  The first inequality
forces \(u=1\) since \(xc=c\theta(x)\).

The equality case and the closed-cell test following
\eqref{gum:two} give
\[
 j_D^!\gamma j_{D,*}(e_x)\simeq e_x .
\]
Take \(J=I\) in Lemma~\ref{gum:balance-lemma}. Its hypotheses
hold since \(x\) permutes the inner simple roots and commutes
with \(g\). Indeed choose the lifts giving based maps as in the
discussion of \eqref{gum:term}. Then \(d_x\) commutes with
\(F_c\) on \(L\), since they commute on the torus and on the
pinned root subgroups. In \eqref{gum:term} both outside functors
are identities. The middle one is pushforward by \(d_x\).
On a representation \((M,\rho)\) of \(L^{F_c}\) it gives
\((M,\rho\circ d_x^{-1})\), with no shift. This fixes the
direction of transport before passage to unipotent labels.
This calculation applies to every normalizing coset
listed above for any \(m\), since \eqref{sgm:sep} was used only
to exclude the remaining cosets.

To describe the effect on labels, pass to \(L/Z(L)\) using
Proposition~\ref{iso:main} with its automorphism compatibility.
If \(x_I(a)=1\) the induced based automorphism is trivial.
Otherwise it is the fork involution of the inner \(D_m\).
For \(m\ge4\) it interchanges the two labels of each degenerate
symbol in split type and fixes all other unipotent labels
\cite[Proposition~3.7]{MalleHeight}. In particular the twisted
type has no degenerate symbols and its unipotent labels are
fixed. For \(m=3\) the diagram is \(A_3\), whose involution
also fixes unipotent labels by the same result. For \(m=2\)
the two \(A_1\) factors are interchanged. In the split case this
interchanges the two unequal ordered pairs of the trivial and
Steinberg labels. In the twisted case the single rational factor
has just the trivial and Steinberg labels, both fixed. At
\(m\le1\) the Levi is a torus. This describes \(\tau_a\) and
gives an action on labels, since the sign parity of \(a\)
is multiplicative.

All the filtration terms are exact functors on the semisimple
hearts.  Successive triangles split since a map from one such
functor to another shifted by one vanishes on the matrix of
multiplicity spaces.  This proves \eqref{sgm:sum} and hence
\eqref{sgm:pair}.  Taking \(M=N\) proves concentration for
every target label.  For \(M,N\) in the same orbit the dimensions
of the two endomorphism spaces and the mutual Hom space agree.
These are the two squared norms and the inner product of the
graded multiplicity vectors.  The squared norm of their difference
is zero.  For distinct orbits all mutual Hom groups vanish,
including after shifts.  This gives all the remaining assertions.
\end{proof}

For the relation with \cite[Lemma~27.1, Corollary~27.2 and
the proof of Proposition~31.9 and \S87]{BZhang}, we spell out how
the asserted filtration in Corollary~27.2(ii) there gives
the separated calculation.

Work in characteristic zero, omitting the immediate case of
an ambient torus, and use the angular order.
In the notation of that corollary take \(v=c\), diagram
action \(\theta\), \(W_0=W_I\), and
\(\zeta=\exp(\pi\mathrm i/b)\). The vector of
\eqref{ord:sines} extended by zero on the inner coordinates
lies on the open face with stabilizer \(W_I\), and
\(g+g^{-1}\) acts on it by \(\zeta+\zeta^{-1}\).
The \(\zeta\)-space fixed by \(W_I\) has dimension \(r\)
and is maximal. Indeed a signed cycle contributing an
eigenline has length at least \(b\). With \(m=b\),
\(r+1\) such lines would require \(r+1\) negative cycles
of length \(b\), contrary to the parity of the ambient
coset. The normalizer quotient is \(C\) as above.

Let \(V_u\) denote compact cohomology of the full Borel
cover in the inner group for \(u\in W_I\), as in
Section~\ref{pre:periodic}. For unipotent simples \(M,N\)
of \(\Gamma_I\), write \(m_M,m_N\) for their first
occurrence lengths. Interchanging \(M,N\) if needed,
assume \(m_M\ge m_N\), since in a semisimple category the
dimensions of the two derived Hom spaces are exchanged by
negating the degree. Choose a shortest \(u\) for \(N\).
Then \(V_u\) contains \(N[-m_N]\) as a direct summand.
The filtration of \cite[Corollary~27.2(ii)]{BZhang}
for \(R\operatorname{Hom}_\Gamma(\mathsf R_c M,\mathsf R_c V_u)\),
where induction is extended to all modules by the same
torsor, has terms
\[
            R\operatorname{Hom}_{\Gamma_I}(M,V_{x^{-1}ux})
\]
for the shortest representatives of the normalizer quotient.
Each \(x\) preserves the inner simple system. Thus
\(\ell(x^{-1}ux)=m_N\), and the terms vanish or are
concentrated in \(m_N\) by the full-cover comparison and
Lemma~\ref{sup:minimum}. The direct summand for \(N[-m_N]\)
now forces \eqref{sgm:pair} to be concentrated in zero.
Its dimension follows from \cite[Theorem~1.35(2)]{BMM}.
This explains the precise scope of the earlier filtration
for the present theorem.

\begin{corollary}\label{sgm:divide}
For \(h\in W_I\), write \(P^I_{\mu,h}(z)\) for the polynomial
of actual compactly supported multiplicities of a local simple
\(\mu\) in \(X_L(h,F_c)\).  Use \(P^G_{\rho,hc}(z)\) for the
analogous global polynomial.  Suppose \(\rho\) occurs from the
orbit \(\mathcal O\), in degree \(i\) and with multiplicity \(a\)
from any one of its members.  Then
\begin{equation}\label{sgm:factor}
 P^G_{\rho,hc}(z)=a z^i
                  \sum_{\mu\in\mathcal O}P^I_{\mu,h}(z).
\end{equation}
There is an \(h\) for which the sum is nonzero.  Thus any such
probe determines both the absolute relative degree and its
multiplicity by polynomial division.
\end{corollary}

\begin{proof}
The product \(hc\) has additive length.  Transitivity for
relative galleries \cite[Proposition~7.19(ii) and
Corollary~7.20]{PDM} gives
\[
 R\Gamma_c(X_G(hc,F),K)\simeq
       \mathsf R_c\, R\Gamma_c(X_L(h,F_c),K).
\]
Equivalently this follows from the map on coefficient objects
\(X\mapsto X\Delta_c\) and \(\Delta_h\Delta_c=\Delta_{hc}\),
since the length shifts cancel.  Decompose the right side in the
semisimple categories and apply Theorem~\ref{sgm:mackey}.
Every unipotent label has a nonzero Euler multiplicity for some
torus, giving the final assertion.
\end{proof}

\begin{example}[The fork action at equality]
Take \(m=b=2\), \(r=1\) and split inner \(D_2\).
The ambient form is \({}^2D_4\), and \(C\) is cyclic
of order four. A generator of \(C\) exchanges the two
labels \(\mathbf1\boxtimes\mathrm{St}\) and
\(\mathrm{St}\boxtimes\mathbf1\) of the inner group.
Each has a stabilizer of order two. Their induced graded
modules are isomorphic and each has endomorphism dimension
two. The trivial inner label, fixed by \(C\), gives
endomorphism dimension four.
\end{example}

\section{Negative cycles with an arbitrary inner rank}
\label{sga:section}

We now drop \eqref{sgm:sep}.  The functor of one negative
cycle has an additional term when there is enough room to
exchange that cycle with inner coordinates.  We give a formula
including the two possible exchange signs in type \(D\).
This section concerns actual degrees, with Weil structures
forgotten.

\subsection{Successive inner groups}

Fix the size \(b\ge1\) of a negative cycle.  In types \(B,C\)
write \(U_m\) for induction from \(m\) to \(m+b\) by that
cycle.  In type \(D\) write \(U_{m,\eta}\) for induction from
\((m,\eta)\) to \((m+b,1-\eta)\), with the second entry the
graph exponent.  Only \((0,0)\) occurs at rank zero.
Use \(D_m,D_{m,\eta}\) for the respective right adjoints.
The letter \(U\) in this section always denotes a functor.
Write \(\tau_m\) for the first-sign graph action in type \(D\),
with the identity at rank zero.  It is also the identity on
unipotent labels for the twisted inner type.

One can work in a fixed ambient group, taking the nested standard
Levis on successive initial intervals and retaining the entire
ambient torus.  At each stage the remaining torus coordinates
already have their assigned cycles.  The \(D\) conventions
include a torus at ranks zero and one, \(A_1\times A_1\) at rank
two, and \(A_3\) at rank three.  Graph action at rank two
interchanges the two components.  This convention is used
even when the ambient rank is at least four.

By Proposition~\ref{iso:main} and Corollary~\ref{iso:adjoint}
these nested inductions, their adjoints and their filtrations
can all be calculated in the adjoint ambient group. Each nested
Levi still has the full torus. The sign change \(t\) preserves
the type \(D\) root lattice, so the fork involution is a based
automorphism on the adjoint side. It preserves each initial
Levi with nonempty initial interval and commutes with the
specified diagram actions there. Its action on labels is exactly
the one described in Theorem~\ref{sgm:mackey}, by passage to
the adjoint quotient of the Levi. At a torus there is only the
trivial label. These identifications also identify each smaller
induction with the corresponding step in its own rank, since
taking the adjoint quotient of that stage removes only the
centre and Proposition~\ref{iso:main} applies to the entire
next step.

Use the signed permutation
\begin{equation}\label{sga:cycle}
 v=(s_{m+b-1}\cdots s_1)t(s_1\cdots s_m).
\end{equation}
It fixes the first \(m\) coordinates.  On the remainder it sends
\(m+1\) to \(-(m+b)\) and \(m+i\) to \(m+i-1\) for \(2\le i\le b\).
The word for \(U_m\) is \(c=v\).  For \(U_{m,\eta}\) use
\(c=tv\) if \(m>0\) and \(c=vt\) if \(m=0\).
In type \(D\) move the sign changes through the simple letters
by diagram conjugation.  The resulting expression uses \(s_i\)
and \(t s_1t\) and has length \(2m+b-1\).
In \(B,C\) the length is \(2m+b\).  Both counts follow directly
from the pair-root inversion count in Lemma~\ref{ord:minimum}.
In particular these words are reduced.  They are parabolic
representatives with the required inner Frobenius.

For the character-level norm formula in \(B,C\) compare
\cite[\S5, proof of Proposition~4]{MalleAsai}. There the
\(2b\) normalizing cosets and the exchange coset give the
two types of terms in \eqref{sga:bc}. We will need the
filtration on the actual functors, including the endpoint
terms in the two even orthogonal forms.

\begin{theorem}\label{sga:mackey}
In \(B,C\), the functor \(D_m U_m\) admits a filtration with terms
\begin{equation}\label{sga:bc}
     2b\,\mathrm{id},\qquad U_{m-b}D_{m-b}\quad(m\ge b).
\end{equation}
In type \(D\) the terms for \(D_{m,\eta}U_{m,\eta}\) are
\begin{equation}\label{sga:d}
\begin{gathered}
 \begin{cases}
 b\,\mathrm{id},&m=0,\\
 b\,(\mathrm{id}+\tau_m),&m>0,
 \end{cases}
 \qquad
 \begin{cases}
 0,&m<b\text{ or }(m=b,\ \eta=0),\\
 2\,U_{0,0}D_{0,0},&m=b,\ \eta=1,\\
 U_{m-b,1-\eta}D_{m-b,1-\eta},&m>b .
 \end{cases}
\end{gathered}
\end{equation}
Multipliers denote the indicated number of terms.  No assertion
on the order of the filtration is needed.
\end{theorem}

\subsection{Support of the exchange term}

First we record the elementary statement used for both systems.
For \(m\ge b\) put \(j=m-b\).  Let \(x\) exchange the last two
blocks of size \(b\) in order, with all signs positive, fixing
the first \(j\) coordinates.  Write \(u\) for the copy of
\eqref{sga:cycle} on the first \(m\) coordinates adjoining
\(b\) to \(j\).  Set
\[
                         h=uv .
\]
In type \(D\) the two sign changes in this product can be moved
together, giving a reduced expression of length
\(\ell_0(u)+\ell_0(v)\), since \(v\) fixes the inner coordinates
and preserves their positive roots.  The same length additivity
holds in type \(B,C\) with \(\ell_1\).  In the type \(D\) assertion
below we are concerned with \(m>b\) or \(m=b,\eta=1\).
In these cases \(\theta(x)=x\), since either \(x\) fixes the
first coordinate or the ambient group is split.

\begin{lemma}\label{sga:exchange}
In the costandard filtration of
\[
                   \Delta_h\nabla_x\nabla_{h^{-1}},
\]
obtained by multiplying first to the right and then to the left,
only the full branch can have all last \(b\) coordinates mapped
in absolute value into the first \(m\).  Its term is \(\nabla_x\)
once, without a shift.
\end{lemma}

\begin{proof}
We use the omission rules of Lemma~\ref{gum:even}.
For the support calculation a branch remembers only the decision
whether to omit each permitted simple reflection.  First note
that the possible final indices for each half of the calculation
are independent of the reduced word.  In fact assign weight
\(z\) to an omission and \(1\) to a multiplication.  On a basis
indexed by the Coxeter group the resulting right operators are
the usual Hecke multiplication operators
\[
   e_y\longmapsto e_{ys}+z\,{\bf1}_{ys<y} e_y
\]
in the normalization \(T_s^2=1+zT_s\).  Thus they satisfy the
braid relations.  For the left rule, use inverse lists and then
left multiplication of the list by the longest element, which
interchanges ascents and descents.  The same argument applies.
The coefficients count paths with nonnegative integer
coefficients by number of omissions, so this independence also
detects the existence of any path with an omission.

Begin with \(B,C\).  Embed the signed permutations of \(n=m+b\)
letters in the permutations on the ordered alphabet
\[
                    -n,\ldots,-1,1,\ldots,n .
\]
The sign change \(t\) becomes the middle simple transposition
and \(s_i\) becomes the commuting pair in positions \(n-i,n+i\).
Both members of a pair test the same descent of a signed list.
To multiply by \(s_i\) carry out both transpositions, and to omit
it omit both.  Thus every signed branch is a branch in the
ordinary symmetric group with the expanded expression.

On the extreme \(2b\) letters, the image of \(v\) cycles
\[
    -n,-n+1,\ldots,-m-1,n,n-1,\ldots,m+1
\]
in this order.  It is precisely the even word \(v\) in
Lemma~\ref{gum:even} with \(d=2b\) and inner size \(2m\).
The expansion of \eqref{sga:cycle} has \(4m+2b-1\) letters,
the length of that permutation.  The same statements hold for
the inner copy \(u\).  Their concatenation is reduced by the
increasing action on the inner interval.  The image of \(x\)
is the ordinary exchange of that lemma.  By the reduced-word
independence just proved, we may test the expanded words using
the two passes there with one copy on each side, including
\(b=1\) by the \(r=k=1\) case of that omission test. Thus
every omission prevents the required final condition.

For \(D\), keep every \(t\) in the signed word as a compulsory
step.  Moving it past \(s_i\) changes that letter only for
\(i=1\), when it gives the other fork reflection.  The sign
change \(t\) preserves the positive pair roots.  More explicitly,
if the current expanded list is \(y t^a\) with \(y\) the current
even-list product, the next \(s_i\) is tested on the pair root
\(y t^a(\alpha_i)\).  This is exactly the test in \(D\) for
the simple root \(t^a(\alpha_i)\) on \(y\).  A compulsory \(t\)
just changes \(a\) modulo two.  The same applies to inverse
lists in the left half.  At the end of each half the two
compulsory steps leave even parity.  Every \(D\)-branch thus
lifts to a signed branch, preserving its final index and the
existence of an omission.  The preceding result applies.
Finally \(h\) commutes with \(x\), so the full branch ends at
\(x\).  The unshifted multiplicity is one by the two rank-one
rules.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sga:mackey}]
We use the same ordering argument for all \(m\).

The simple differences within the last \(b\) positions
have positive images under \(c\theta\), since the signed list
in \eqref{sga:cycle} is increasing there.  Relabel those positions
by a permutation \(p\) sorting the sine vector of
\eqref{ord:sines} along the cycle, starting at position \(m+b\).
The angular word \(c'=pc\theta(p^{-1})\) has the same length
as \(c\). Indeed the internal block contributes
\(b-(1-\delta)\) by the crossing count of
Lemma~\ref{ord:minimum} and the mixed roots contribute \(2m\),
since exactly one outer coordinate has negative sign.
Consequently
\[
       \Delta_{p^{-1}}\Delta_{c'}
                =\Delta_c\Delta_{\theta(p^{-1})}
\]
by length additivity on the right and then on the left.
The transported filtration of
Lemma~\ref{gum:diagonal} permits the angular test.  It gives
the same normalizing terms as in Theorem~\ref{sgm:mackey},
transported back by relabeling the outer torus.  This relabeling
does not affect the inner diagram action.

Compare \cite[proof of Lemma~30.14]{BZhang}, where
the whole-cycle alternative is used to exclude exchanges
for particular cuspidal coefficients. Here we determine
the functor of an exchange when it survives. The proof
using \(P_E x|_E\) in Theorem~\ref{sgm:mackey} also
shows, without the separation hypothesis, that the only
other possible cosets map the whole outer cycle into the
inner interval.  All these exchange cosets are preserved
individually by left and right permutations of the last \(b\)
positions.  Indeed when \(m>b\) there is just one such coset
in either type, and also when \(m=b\) in \(B,C\).
To see this, use a signed permutation of the first \(m\)
rows to match the \(b\) images of the last \(b\) columns.
For \(D\) at \(m>b\) use a spare row to correct the sign parity.
The remaining difference fixes every outer column and belongs
to \(W_I\).  For \(D\) at \(m=b\) the sign product on these
columns is invariant and is the only obstruction to the same
argument.  Thus there are two cosets with representatives
\(x\) and \(txt\).  Here \(x\) is the positive exchange in
Lemma~\ref{sga:exchange}.  It is minimal on both sides
because it preserves the positivity of inner roots, and so
is \(txt\) by diagram conjugation.  As for the exchange in
Section~\ref{gum:section}, the corresponding projectors are
preserved by the change of order. Indeed every simple factor of
\(p\) preserves each exchange coset by left and right multiplication,
and the rank-one triangles then preserve both the standard and
costandard extension images. We compute the exchange terms in
the original order.

In the coset of \(x\), the common parabolic has support on
the first \(j=m-b\) coordinates.  Indeed its elements must
fix both exchanged blocks pointwise. In type \(D\) we now
assume \(m>b\) or \(m=b,\eta=1\). Let \(a\) be the word
of the smaller induction into the first \(m\) coordinates.
It is \(u\) in type \(B,C\), and \(tu\) for \(j>0\), \(ut\)
for \(j=0\) in type \(D\).  Thus \(ac=uv=h\), with additive
length. Write \(\alpha'=\operatorname{Ad}(\Delta_a)\alpha\).
Parabolic bilinearity gives
\[
 \operatorname{Ad}(\Delta_a) T_D
                  \simeq j_D^!\gamma_h j_{D,*}.
\]
Lemma~\ref{sga:exchange} and the vanishing of \(j_D^!\nabla_y\)
off the coset show that this functor fixes \(e_x\), without a
shift. On the two exchanged blocks \(h\theta\) acts by identical
negative cycles. On the common initial block the relabeling by
\(x\) is trivial. Thus \(x\) commutes with the corrected twist
there, including on the torus. The inner graph exponent in type
\(D\) is \(1-\eta\), zero when \(j=0\).
Apply Lemma~\ref{gum:balance-lemma} with both twists equal
to \(\alpha'\). In \eqref{gum:term} the middle transport
acts trivially on labels, as it fixes the adjoint common Levi.
Conjugating by \eqref{gum:inner} gives the smaller induction
times its right adjoint, since the length shifts cancel.

For the second exchange coset at \(m=b,\eta=1\) in type \(D\),
use the pinned diagram involution corresponding to \(t\).
It commutes with the ambient Frobenius, takes \(x\) to \(txt\)
and preserves \(c=tv\), since \(v\) fixes the first coordinate.
It thus sends \(\Delta_c\) to an isomorphic standard and conjugates
one diagonal calculation to the other. Its action on the source
trace is the based transport on the inner group. Indeed the
normalization of \(\dot c\) makes \(F_c\) based there, so the
restriction of the pinned involution commutes with \(F_c\) on
the torus and on the pinned generators. The independence of the
commutation isomorphism following \eqref{gum:term} applies to
this diagram action as well. Since the inner group is twisted,
the action fixes all unipotent labels. This gives a second copy
of \(U_{0,0}D_{0,0}\).
At \(m=b,\eta=0\) both exchange cosets were excluded by the
sign-product argument of Theorem~\ref{sgm:mackey}.  The
normalizing terms count the \(2b\) rotations, half of each
sign, with only the even rotations retained at \(m=0\) in
type \(D\).  This proves the two filtrations.
\end{proof}

\subsection{Repeated induction}

\begin{theorem}\label{sga:repeat}
For every \(m\ge0\) and \(r\ge1\), the composite of \(r\)
successive inductions above is concentrated in at most one
degree on each pair of irreducible unipotent labels.
The same holds for the angular block of Section~\ref{sgm:section}
without \eqref{sgm:sep}, retaining the parity condition on the
ambient and inner types.  Every nonzero chain of multiplicity
spaces between the two labels has the same sum of degrees.
Consequently the multiplicity is both the sum of the products
of the step multiplicities and the absolute Euler multiplicity.
\end{theorem}

\begin{proof}
In type \(D\), for \(m>0\), applying the diagram action at
both ends intertwines \(U_{m,\eta}\) with itself, since \(tct=c\).
Indeed the pinned involution preserves the parabolic and the
ambient Frobenius. It takes the coefficient map
\eqref{gum:coeff} to the same map up to the identification
of the two lifts of \(\Delta_c\). On the source this gives
the pinned action, by the two-twist uniqueness following
\eqref{gum:term}. On the target this is the action on the
stabilizer of the identity in the twisted conjugation stack.
The conclusion passes to every isogeny type by
Corollary~\ref{iso:adjoint}. One of the two types
is twisted, where the action on unipotent labels is trivial.
Thus
\[
    U_{m,\eta}\tau_m\simeq U_{m,\eta}
                  \simeq\tau_{m+b}U_{m,\eta}.
\]
At \(m=0\) both graph actions are already trivial.  Taking
adjoints gives the same absorption for the downward steps.

Write \(U^r\) for a composable string, leaving the intermediate
ranks implicit, and \(D^r\) for its adjoint.  Induct on the
terminal rank of \(U^r\), allowing the empty string.  Apply
Theorem~\ref{sga:mackey} to any adjacent \(DU\) in \(D^rU^r\)
and continue on each term of the resulting filtration. This
is legitimate since composition with the remaining exact
functors preserves triangles and filtrations of graded terms
can be spliced by pullback of triangles.
Each operation shortens the string or interchanges an adjacent
\(DU\) to \(UD\), decreasing the number of pairs with a
\(D\) to the left of a \(U\).  Graph factors can be absorbed
unless they stand alone.  This gives a finite filtration by
identities, isolated graph actions and words \(U^aD^a\)
with \(a>0\). Indeed a word without \(DU\) has all upward
letters on the left and the two letter counts remain equal.
The intermediate ranks and graph exponents fix the two
strings as adjoints of one another. No step to negative rank or to a twisted
rank-zero group occurs by the cases of \eqref{sga:d}.

For a source simple \(M\), apply \(\operatorname{RHom}(M,-)\)
after evaluating at \(M\).  The first two kinds of terms give
complexes in degree zero.  The last gives
\(\operatorname{REnd}(D^a M)\), using the coinciding adjoints
in bounded semisimple derived categories.  Each multiplicity
complex of \(D^a M\) is dual to one for an upward string
ending at the rank of \(M\), strictly below the original
terminal rank.  The induction hypothesis shows that this
endomorphism complex is also in degree zero.  Hence so is
\(\operatorname{REnd}(U^r M)\), proving concentration.
Composition adds the multiplicity complexes over all
intermediate labels by direct sum and tensor product.  This
proves the assertion on sums of degrees and multiplicities.

It remains to identify the chosen ordering of a repeated block.
For chamber paths and cyclic shifts on the covers compare
\cite[proof of Theorem~61.2]{BZhang}.
Transitivity on the lifted varieties
\cite[Proposition~7.19(i)]{PDM} realizes the composite as the
relative gallery with the innermost word on the left. The
product is reduced. Indeed each next word carries the inner
positive system to itself, and the lengths sum to
\[
 \sum_{i=0}^{r-1}\bigl(2(m+ib)+b-(1-\delta)\bigr)
       =br^2-(1-\delta)r+2mr .
\]
In type \(D\), if the successive exponents are \(\eta_i\),
the \(i\)-th word times \(t^{\eta_i}\) acts on the preceding
interval by \(t^{\eta_{i-1}}\) and on the new block by its
negative cycle. Thus in the signed coset the intermediate
involutions cancel, including when the first interval is empty.
In both systems the outer cycles are now the \(r\) copies of
\eqref{sga:cycle} on consecutive intervals. Inside each interval the same
sorting permutation as in the proof of
Theorem~\ref{sga:mackey} gives the angular ordering separately.
The length argument there applies to their product since the
inner simple roots of type \(A\) in every such interval
have positive images.

For the functor comparison, write \(p\) for the product of
the sorting permutations, \(c'=pc\theta(p^{-1})\) and
\(l=\Delta_{p^{-1}}\). The preceding length calculation
gives \(l\Delta_{c'}=\Delta_c\mathcal F(l)\), with
\(\mathcal F\) the Frobenius functor on the Hecke category.
Thus conjugation by \(l\) intertwines the two Levi twists.
On coefficient objects the two maps to the twisted trace
are identified by
\[
  (\operatorname{Ad}(l)X)\Delta_c
      \simeq l(X\Delta_{c'})\mathcal F(l)^{-1}
      \ \longmapsto\ X\Delta_{c'}.
\]
The last map moves \(l\) across the cyclic face and cancels
\(\mathcal F(l)\) with its inverse. This is natural on the
trace since balancing commutes with multiplication on every
other face. By the based transport preceding
\eqref{gum:inner}, \(p\) relabels only the auxiliary torus
and fixes all unipotent labels. The lengths agree, so there
is no change of cohomological shift. This argument forgets
the Weil structure. We compare the weights for the two
orders separately in Section~\ref{rwt:section}.

To interleave the cycles, give the sine vector of cycle \(c\)
an independent positive amplitude \(A_c\).  Initially take
the amplitudes so far apart that the cycles occupy consecutive
intervals, then vary to \(A_c=1\).  At any regular value the
inversion count is unchanged.  In fact the path of
\eqref{ord:rotate} for these rescaled coordinates still crosses
each block wall once in \(0<s<\pi\), with equal counts on
the \(b\) intervals.  Each cycle still has one negative sign,
so the mixed count with the inner block is unchanged.

The amplitudes can be varied with only one equality at a time.
Choose generic phases in their open ordered range, which
does not change the final ordering by \eqref{ord:sines}.
In the variables \(\log A_c\), equalities between different
cycles give affine hyperplanes.  For a fixed pair of cycles
these are distinct for generic phases.  Indeed two different
indices on one cycle give a nonconstant ratio of sines as
its phase varies, since their angles differ by a nonzero
multiple of \(\pi/b\) smaller than \(\pi\) in absolute
value.  A path avoiding the pairwise intersections now suffices.
Each crossing amounts to conjugating the signed coset element
by an adjacent interchange \(s\) on the outer interval.
The ordinary word changes by \(c'\mapsto sc'\theta(s)\) at
unchanged length.  One of the two corresponding products
of a simple reflection and a word is length additive, unless
the word is unchanged.  Indeed if both simple multiplications
are descents, equality of lengths forces
\(c'\alpha_{\theta(s)}=-\alpha_s\), whence \(sc'=c'\theta(s)\).
Thus the positive lifts at each crossing are related by
braid conjugation with the lift of the outer simple reflection.

More explicitly, if both simple multiplications are
ascents, equality of lengths gives
\(c'\alpha_{\theta(s)}=\alpha_s\), so the word is again
unchanged. At each nontrivial crossing one direction is
therefore a cyclic shift
\(s a\mapsto a\theta(s)\) with both words reduced.
The reflection uses only outer indices and the two factors
transport the inner simple system. Apply
\cite[Definition~7.21(ii) and Lemma~7.22]{PDM} on the
covering varieties. Complementary shifts compose to
Frobenius, hence give equivalences on the \'etale sites.
The maps intertwine the ambient action and conjugate the
local action by the pinned representative of \(s\)
in its rank-one subgroup
\cite[Proposition~7.14 and Notation~7.15]{PDM}.
Its root subgroups commute with
the inner root subgroups, since the supports are disjoint.
It therefore centralizes the derived inner group and relabels only a torus with trivial
coefficient. The maps commute with a common power of
Frobenius after enlarging it to fix the lifts. They therefore
identify the relative inductions with both gradings.
Composing along the path proves the assertion for the
angular block.
\end{proof}

\begin{example}[Two exchange terms]
Keep \(m=b=2\) but take twisted inner \(D_2\) and split
ambient \(D_4\). For the inner trivial label the first
part of \eqref{sga:d} gives four copies on the diagonal.
The induction \(U_{0,0}\) from rank zero contains the
trivial label once in top degree by
\cite[Corollary~7.35(v)]{PDM}. Thus
\(2U_{0,0}D_{0,0}\) adds two to that diagonal Euler
pairing. By Theorem~\ref{sga:repeat} all occurrences of
each target lie in a single degree, and the resulting
endomorphism dimension is six. This calculation uses
both exchanges distinguished by their sign products.
\end{example}

\section{Weights and absolute degrees of the relative summands}
\label{rwt:section}

Use either the unitary word of Section~\ref{gum:section} or the
signed block of Sections~\ref{sgm:section} and~\ref{sga:section}.
In the latter case \(r\) and \(m\) are arbitrary unless separation
is specified.  Set \(N_G=|\Phi_G^+|\),
\(N_I=|\Phi_I^+|\), and for a unipotent label \(\chi\) put
\[
 C_\chi=2N-a_\chi-A_\chi ,
\]
using the positive-root count in its own group.  Here \(a,A\) are
the valuation and degree of the generic degree in the convention
of \cite[\S3.3.23]{DMR}.  The label \(\mu\) belongs to the local
group with Frobenius \(F_c\), including the trivial unipotent label
of the auxiliary torus, and \(\rho\) belongs to the ambient group.
Use \(L_c=\ell(\mathbf c)\), where a bold letter denotes a positive
braid word.  We also allow the relative full twist of
Section~\ref{gum:section} at \(d=2\).

For the antecedent at relative rank one with constant
coefficient see \cite[proofs of Propositions~88.10 and~89.3,
(89.1)--(89.4)]{BZhang}. In the notation used below the
absolute value in that case amounts to
\(2L_c-j=2(K_0/D)(a_\rho+A_\rho)\). We will keep both
the ambient and the local character throughout.

\subsection{The power of the relative word}

Use \(D,K_0\) from the following table.  Here \(k\) is the power
in \eqref{gum:words}.
\[
\begin{array}{c|cc|c}
 & D & K_0 & L_c\\ \hline
 \text{signed } b^r & 2b & 1 & br^2-(1-\delta)r+2mr\\
 \text{unitary odd }d & 2d & 1 & m+(d-1)/2\\
 \text{unitary even }d>2 & d & k & k(2m+d-1)\\
 \text{unitary }d=2,\ \mathbf c=1 & 2 & 0 & 0\\
 \text{unitary }d=2,\ \mathbf c=\mathbf v^2 & 2 & 2 & 2(2m+1)
\end{array}
\]
With \(\boldsymbol\pi_G,\boldsymbol\pi_I\) the full twists, we have
\begin{equation}\label{rwt:power}
 (\mathbf c\theta)^D
    =(\boldsymbol\pi_G\boldsymbol\pi_I^{-1})^{K_0},\qquad
 L_c=\frac{2K_0}{D}(N_G-N_I).
\end{equation}
Both the ambient and local diagram actions have order dividing \(D\).

The signed case, including empty inner root systems and
\(D_2\), is \eqref{sgm:root} and its proof. There
\(\theta\) and the diagram action induced by \(c\theta\)
both have order dividing two.

For odd \(d\) in the unitary group the product of the first \(d\)
diagram translates is \((c\omega)^d\omega=\omega_I\omega\),
where \(\omega_I\) reverses \(I\).  Again the length is
\(N_G-N_I=dL_c\).  Its positive lift is
\(\boldsymbol\omega_I^{-1}\boldsymbol\omega\).
Multiplication by its diagram translate gives
\(\boldsymbol\omega_I^{-2}\boldsymbol\omega^2\), since
\(\boldsymbol\omega\) implements the diagram action.
For \(d=2r\) the element \(v\) commutes with reversal and
\(v^r=\omega_I\omega\) with additive lengths as in the proof
of \eqref{gum:angular}.  The same calculation gives
\(\mathbf v^{2r}=\boldsymbol\pi_G\boldsymbol\pi_I^{-1}\),
including \(r=1\).  This proves the table.

\subsection{The virtual weight calculation with arbitrary local label}

Use one common power \(F^e\) defining the varieties, their lifts
and all maps in the relative factorization, with
\(F_c^e=F^e\) on the Levi.  We may and do take \(e\) divisible
by \(D\) and by the two orders of the actions on the simple
roots.  Such an \(e\) exists.  After making the lifts rational
over a finite extension, the successive product of the translates
of a lift over one period belongs to a finite group, so repeating
that period kills the product.  This also works for the product
lift of a gallery.  Then \(F^e\) acts trivially on the finite
right group and we use trivial Frobenius action on the coefficient
module.  Weight \(j\) means absolute value \(q^{ej/2}\).

Write \(W^G_{\rho,h\mathbf c}(u)\) and \(W^I_{\mu,h}(u)\) for
the alternating weight polynomials of the ordinary ambient and
inner galleries, using \(u^{j/2}\) for weight \(j\), with
\(h\in W_I\).  Let \(W_{\rho\mu}^{\rm rel}(u)\) be the analogous
polynomial of the multiplicity complex from \(\mu\) to \(\rho\)
in relative induction, and let
\(a_{\rho\mu}^{\rm rel}=W_{\rho\mu}^{\rm rel}(1)\) be its signed
Euler multiplicity.  In these conventions transitivity gives
\begin{equation}\label{rwt:trans}
 W^G_{\rho,h\mathbf c}(u)
      =\sum_\mu W_{\rho\mu}^{\rm rel}(u) W^I_{\mu,h}(u).
\end{equation}
This is \cite[Proposition 7.19(ii), Corollary 7.20 and
equation (7.34)]{PDM}.  The contracted product and its
identification with the gallery are defined over the specified
extension.  Taking this common power avoids any need to choose
individual extensions of local simples across a graph action.
The equality holds as well with the actual bigraded dimension
polynomials and no signs.  In particular relative weights can
also be read through an ordinary probe containing \(\mu\), by
tensoring with a nonzero local multiplicity space.

\begin{lemma}\label{rwt:virtual}
Under \eqref{rwt:power} the ordinary weight polynomial satisfies
\begin{equation}\label{rwt:fact}
 W^G_{\rho,h\mathbf c}(u)
   =\sum_\mu a_{\rho\mu}^{\rm rel}\,
         u^{(K_0/D)(C_\rho-C_\mu)}W^I_{\mu,h}(u).
\end{equation}
\end{lemma}

\begin{proof}
We give the argument for all local labels, since
\cite[Proposition 9.4]{PDM} concerns the trivial coefficient
and its Corollary 9.5 assumes conjectures. For the
specialization argument with trivial coefficient in higher
relative rank compare \cite[proof of Proposition~89.5]{BZhang}.
Work over an
algebraic closure of \(\mathbb C(u)\) with the standard
deformations of the extensions in \eqref{p3:dmr}, taking
diagram operators of orders dividing \(D\).  Denote the local diagram automorphism by
\(\theta_I=\operatorname{Ad}(c)\theta|_{W_I}\), using the image
of the braid in \(W\).  The operator
\(B=T_{\mathbf c}\theta\) implements \(\theta_I\) on the local
Hecke algebra.  Indeed \(c\) carries \(\theta(I)\) to \(I\) with
positive simple roots, giving the length-additive braid relations.
For the extra full twist the same assertion follows by taking
the two factors.

Let \(E\) be a stable ambient simple Hecke label.  The operator
\(B\) permutes the local isotypic spaces of its deformation.
Only the fixed labels \(U\) contribute to the trace of \(T_h B\).
Choose an extension of each such \(U\) with diagram operator
\(\theta_I\) of order dividing \(D\).  On the isotypic space
\(U_u\otimes M_{EU}\) the operator is the tensor product of this
diagram operator with some \(B_{EU}\) on the multiplicity space.
The full-twist scalar is \(u^{C_E}\), respectively \(u^{C_U}\),
and
\[
 C_E=C_\rho\quad\text{if }\langle R_{\widetilde E},\rho\rangle\ne0,
 \qquad
 C_U=C_\mu\quad\text{if }\langle R_{\widetilde U},\mu\rangle\ne0.
\]
The scalar is \cite[Corollary~4.20]{BM97}, and for
the family equalities see the discussion of (2.4) there.
These are the inputs used in the proof of
\cite[Proposition 3.3.27]{DMR} and
\cite[Lemma 9.3 and Proposition 9.4]{PDM}, applied separately
to the two groups.  They give
\[
 B_{EU}^{\,D}=u^{K_0(C_E-C_U)}\,1,\qquad
 \operatorname{Tr}(B_{EU})=
 u^{(K_0/D)(C_E-C_U)}\,b_{EU},
\]
where \(b_{EU}\) is a constant. Choose a common fractional
power of \(u\) with denominator divisible by \(D\), and
specialize that root to one at \(u=1\). The matrix
\(u^{-(K_0/D)(C_E-C_U)} B_{EU}\) has \(D\)-th power one,
so its trace is a sum of \(D\)-th roots of unity. Only
the resulting identities of characters are specialized
at \(u=1\), where their values are those of the chosen
Weyl group extensions. No specialization of a multiplicity
space basis is needed.

By \eqref{p3:dmr}, the coefficient of
\(\operatorname{Tr}(T_h\theta_I\mid\widetilde U_u)\) is now
\[
 u^{(K_0/D)(C_\rho-C_U)}
        \sum_E\langle R_{\widetilde E},\rho\rangle b_{EU}.
\]
At \(u=1\) compare with \eqref{rwt:trans} and use the local
version of \eqref{p3:dmr}.  Orthogonality of the local coset
characters as functions of \(h\) gives
\[
 \sum_E\langle R_{\widetilde E},\rho\rangle b_{EU}
    =\sum_\mu a_{\rho\mu}^{\rm rel}
                         \langle R_{\widetilde U},\mu\rangle .
\]
In each nonzero term on the right one can replace \(C_U\)
by \(C_\mu\).  Summing the local trace formula proves
\eqref{rwt:fact}.
\end{proof}

\subsection{From the weight calculation to all the copies}

\begin{theorem}\label{rwt:actual}
For a nonzero relative multiplicity space in
Theorem~\ref{gum:main} or Theorem~\ref{sgm:mackey}, all copies
have a common degree \(i\) and a common weight \(j\) with
\begin{equation}\label{rwt:shift}
 \frac{j}{2}=\frac{K_0}{D}(C_\rho-C_\mu)
   = L_c-\frac{K_0}{D}
                  (a_\rho-a_\mu+A_\rho-A_\mu).
\end{equation}
This includes the unitary relative full twist at \(d=2\).
For a separated signed block the same assertion holds with
either member of any graph pair, and the shift uses the full
block length in the table.  The probe identities below recover \(i\) from
the ordinary bigraded multiplicities.
\end{theorem}

\begin{proof}
First take the unitary group.  Choose \(h\)'s for which \(h\omega_I\)
runs through the cycle types of \(S_m\).  At \(u=1\) the square
matrix of \(W^I_{\mu,h}\) is the symmetric-group character table
up to signs, by \cite{LSunitary}.  Thus the matrix over
the rational function field is invertible.  Comparing
\eqref{rwt:trans} and \eqref{rwt:fact} gives separately
\[
 W_{\rho\mu}^{\rm rel}(u)
     =a_{\rho\mu}^{\rm rel}\,
                      u^{(K_0/D)(C_\rho-C_\mu)} .
\]
Concentration in degree is known, so no weight can be hidden
by opposite signs.

For the separated signed block fix a nonzero pair \((\rho,\mu)\).
Only the graph orbit of \(\mu\) can contribute to either sum,
by Theorem~\ref{sgm:mackey}.  Its members have identical
generic degrees, identical signed Euler multiplicities into
\(\rho\), and the same actual relative degree \(i\).  Choose a
shortest local probe for \(\mu\), of length \(l\).
The graph mate, if present, has the same minimum length by
applying the based automorphism to the flag variety.
Lemma~\ref{sup:minimum} implies that every local term of the
orbit on this probe is either zero or concentrated in degree
and weight \(l\).  On the left of the comparison
\eqref{rwt:trans}--\eqref{rwt:fact}, all actual contributions
therefore have sign \((-1)^{i+l}\).  The right side is one
nonzero monomial.  Thus every contributing copy, including
every copy for \(\mu\), has the asserted relative weight.
The final expression follows from \eqref{rwt:power}.
\end{proof}

The scalar can also be read off before killing the phases.
Choose \(e\) as in the proof of \eqref{rwt:trans}, with
both powers split on their respective based root data. Write \(Q=q^e\).
For any of the positive relative words with these choices,
the action on the relative weight-\(j\) multiplicity from
\(\mu\) to \(\rho\) is
\[
               (\zeta^G_\rho/\zeta^I_\mu)Q^{j/2},
\]
where the two phases are those of Theorem~\ref{sem:main}
for this power. Indeed, choose an ordinary inner gallery
containing \(\mu\) and a line of weight \(s\) in its
multiplicity space. By \eqref{pre:trans}, the tensor
product of this line with the indicated relative space
embeds equivariantly in the weight-\((j+s)\) multiplicity
of \(\rho\) on the ordinary ambient gallery. Apply
Theorem~\ref{sem:main} to both galleries and cancel the
nonzero scalar on the line. In particular the action is
semisimple. The phases are roots of unity, so passage to
a further common power gives the scalar \(q^{ej/2}\)
with the new exponent \(e\). The initial diagram operator
need not fix a chosen lift or label.

\subsection{Calibration by ordinary flag galleries}

Write \(P^G_{\rho,h\mathbf c}(z,t)\) and \(P^I_{\mu,h}(z,t)\)
for the actual multiplicity polynomials of Section~\ref{prelim}
on the two ordinary galleries. For the unitary group form
the square matrix \(P^I=(P^I_{\mu,h})\) using the same \(h\)'s
as above, with local labels as rows.  Then the complete matrix
of relative polynomials is
\begin{equation}\label{rwt:calibrate}
       P^{\rm rel}=P^G(P^I)^{-1}.
\end{equation}
The inverse exists since evaluation at \((z,t)=(-1,1)\)
gives the character table of \(S_m\) up to row signs.  Transitivity of the actual
multiplicities proves the formula and shows that its entries
are polynomials.  For the separated signed block use instead
\begin{equation}\label{rwt:calibrate-signed}
 P^{\rm rel}_{\rho\mu}(z,t)=
 \frac{P^G_{\rho,h\mathbf c}(z,t)}
      {\sum_{\nu\in\mathcal O}P^I_{\nu,h}(z,t)}
 \quad\text{when \(\rho\) occurs from the orbit
 \(\mathcal O\) of \(\mu\)} .
\end{equation}
Take any probe with nonzero denominator.  This is the weight
version of Corollary~\ref{sgm:divide}, justified by
Theorem~\ref{rwt:actual}.  The ordinary virtual
Deligne--Lusztig induction coefficients specify the support
by Theorem~\ref{sgm:mackey}.

For a nonzero pair each of \eqref{rwt:calibrate} and
\eqref{rwt:calibrate-signed} gives a single monomial
\(\lvert a_{\rho\mu}^{\rm rel}\rvert z^i t^j\).
In particular its \(z\)-exponent is an absolute degree and
does not require any initial choice of the value of a degree
function on a block.  The bounds in Section~\ref{sup:section}
apply to every probe used here.  For example, on a shortest
local probe of length \(l\), the target has bidegree
\((i+l,j+l)\) on a word of length \(L_c+l\).
With \(m_\rho\) the ambient minimum and \(D_{\rm ref}\) the
reflection distance of that word, Theorem~\ref{sup:range}
and \eqref{sup:rangeeq} give
\[
  \max(L_c,j)\le i\le L_c+\frac{j+l-m_\rho}{2},
  \qquad D_{\rm ref}\le 2i-L_c-j .
\]

\subsection{The Euler coefficients for a single signed cycle}

We give the passage from the uniform formula to individual
characters in the cases of Asai's rule needed here.  We use
the Fourier calculation of Larsen, Taylor and Tiep
\cite[Theorems~3.1 and 4.8, Remark~4.10]{LTT}
and the norm supplied by Theorem~\ref{sga:mackey}.
In particular the argument uses no information about the
degrees of the individual steps. For the positive and
negative rules see \cite[Theorem~1(a)--(b)]{MalleAsai},
and for the uniform projection compare Theorem~3 and
Proposition~6 there. The treatment below keeps track of
the two labels of an equal-row symbol separately.

\smallskip
\noindent\emph{The ordinary probes.}
Use the signed coordinates of Section~\ref{ord:section}.
In type \(D\) identify the Weyl coset with the signed
permutations of sign parity \(\epsilon\), where \(\epsilon\)
is the graph exponent of the group in question.  Thus
\(w\theta\) is represented by \(wt^\epsilon\).
In types \(B,C\) use the whole signed permutation group.
For a unipotent label \(\lambda\) write
\[
 f_\lambda(w\theta)=\langle R_w,\lambda\rangle .
\]
Use the inner product on the coset with total mass one.
By \eqref{p3:dmr} at \(u=1\) and coset character
orthogonality, the map \(\lambda\mapsto f_\lambda\) on
the real span of the unipotent labels is an isometry on
the uniform subspace and kills its orthogonal complement.
We can use the classical matrix groups throughout by
Proposition~\ref{iso:main} and Corollary~\ref{iso:adjoint}.
An auxiliary torus with trivial coefficient leaves the
ordinary probes unchanged.

Use symbols of a common shifted size.  For a symbol \(X\)
write \(f_X\) for the sum of the functions of its labels.
This sum has one term except for equal rows in positive
rank.  Group the labels by the multiset of the entries of
their symbols.  Let \(\Omega\) be the set of entries occurring
once in the given multiset, put \(s=|\Omega|\), \(r=\lfloor s/2\rfloor\),
and let \(M\subseteq\Omega\) consist of the entries in the
second row of \(X\) which occur once.  In the increasing
list of \(\Omega\) let \(M_0\) consist of the even positions
for odd \(s\), and the odd positions for even \(s\), starting
the numbering at one.

For each \(J\subseteq\Omega\) of size \(r\) put the entries
of \(J\) in the second row and those of \(\Omega\setminus J\)
in the first, retaining every repeated entry in both rows.
Read the resulting rows as beta-sets of a bipartition.
Let \(\xi_J\) be the corresponding irreducible character
of the signed permutation group, with the sign changes on
the second part acting by their product in the inducing
representation.  Restrict the character to the indicated
coset.  The classical Fourier formula is
\begin{equation}\label{rwt:fourier}
 f_X=2^{-r}\sum_{|J|=r}
       (-1)^{|(M\triangle M_0)\cap(J\triangle M_0)|}\xi_J ,
\end{equation}
where \(\triangle\) denotes symmetric difference.
We use \cite[\S\S4.5--4.6, 4.18, 4.21 and Theorem~4.23]{LusChars}
in the conventions of
\cite[\S2.2, \S4 and the proof of Theorem~8.1]{LTT}.
In fact \(M\triangle M_0\) is \(X^\sharp\) there, and
the terms retained from the Fourier transform have ordered
row difference one or zero, respectively.
These facts concern coefficients on all torus probes.
In particular they apply also when the finite torus has
no regular element.

The expression is unchanged by swapping the rows of \(X\),
since \(|J\triangle M_0|\) is even.  For odd \(s\) the
\(\xi_J\)'s are orthonormal.  For even
\(s>0\), interchanging the two parts tensors the character
by the product of all signs.  Thus
\(\xi_{\Omega\setminus J}=(-1)^\epsilon\xi_J\)
on the coset.  The coefficients in \eqref{rwt:fourier}
have the same relation, since
\(|M\triangle M_0|\equiv\epsilon\bmod 2\).
Keep one \(J\) from each complementary pair, retaining
\(M_0\) for its pair, and double the coefficient.  The retained functions are orthonormal.
Indeed, if \(\kappa\) is the product of the coordinate
signs, the normalized coset inner product is the full group
inner product with density \(1+(-1)^\epsilon\kappa\).
The only indices paired by twisting with \(\kappa\)
are complementary ones.  For \(s=0\) in positive rank the
single signed character restricts to the sum of two distinct
irreducibles of the even subgroup.  The corresponding two
unipotent labels are themselves uniform, with these individual
probe functions \cite[\S4.6]{LusChars}.  At rank zero use
the constant function one.  In particular distinct multisets
give mutually orthogonal spaces of probe functions, and for
\(s=1,2\) the sole label of the given type is uniform.
For \(s>0\) the coordinate \(J=M_0\) has a common positive
coefficient on all labels of that multiset.

\smallskip
\noindent\emph{Small ranks.}
At rank one in \(B,C\), the two functions in
\eqref{rwt:fourier} are the trivial and sign characters,
as follows also from the two rank-one flag varieties.
Both rank-one tori in type \(D\) give the constant function
one.  We record the check in \(D_2,D_3\) so that
\eqref{rwt:fourier} can also be used on the inner groups
of these ranks.  In either form the symbols with \(s>0\)
have \(s=2\).  In increasing order of the valuation \(a\)
the bipartitions for \(J=M_0\) are
\[
\begin{array}{c|c|l}
 & a & \text{bipartitions}\\ \hline
 D_2 & 0,2 & (2,\varnothing),\ (11,\varnothing)\\
 D_3 & 0,1,2,3,6 &
 (3,\varnothing),\ (2,1),\ (21,\varnothing),\
 (11,1),\ (111,\varnothing).
\end{array}
\]
Here strings give parts.  The table follows by listing the
two single entries and the common entries, using
\(a=\sum_i(2k-i)c_i-\sum_{j=1}^{k-1}\binom{2j}{2}\)
for \(2k\) entries \(c_1\le\cdots\le c_{2k}\)
\cite[\S4.4]{GeckMalle}.  In split rank two the two other
labels have equal rows, with bipartition \((1,1)\).
The two \(A_1\) factors give the trivial character, the
product of their signs and the two individual signs, as
required.  When Frobenius interchanges the factors, a
position \((v_1,v_2)\) is twisted conjugate to
\((v_1v_2,1)\), so the two Euler probes agree by
Deligne--Lusztig orthogonality.  In the latter probe
the equality of the second flags eliminates one flag,
giving the \(A_1\) probe at \(v_1v_2\) over the quadratic
extension.  Its sign is the sign of the underlying
permutation on the two coordinates.

In rank three write a coset element as \(v(-1)^\epsilon\)
with \(v\in W(D_3)=S_4\), using the simultaneous change
of all three signs.  The five restrictions to \(S_4\)
have partitions \(4,31,22,211,1111\) in the indicated
order.  Indeed the second is the reflection representation,
the third is inflated from \(S_3\), and the last two are
the sign twists of the second and first.  The simultaneous
sign change acts by \((-1)^{|\beta|}\) for second partition
\(\beta\).  This gives exactly the type \(A_3\) probe table,
with signs \(+,-,+,-,+\) in the unitary case
\cite{LSunitary}.  Here the identification of the graph
coset with \(S_4\) multiplies the ordinary relative position
by the longest element, since the latter is \((-1)t\).
The valuations of the type \(A\) labels in the displayed
order are \(n(\lambda)=0,1,2,3,6\), which fixes the
matching of labels in either form.

For the first assertion below see also Digne and Michel
\cite[Proposition~6.3]{DMparam}. We need the additional
independence statement for four labels.

\begin{lemma}\label{rwt:gram}
Any two distinct unipotent labels of a signed group have
linearly independent uniform projections.  For a fixed
multiset with \(s\ge5\), any set of at most four such
projections is linearly independent.
\end{lemma}
\begin{proof}
It remains to compare two labels of the same multiset with
\(s\ge3\).  Their subsets \(M,M'\) may be chosen so that
\(D_0=M\triangle M'\) has even cardinality \(2k\).
For odd \(s\) exchange rows if necessary, and for even \(s\)
use the common defect modulo four.  Then \(0<2k<s\).
Normalize the two functions to have norm one.  By
\eqref{rwt:fourier} the absolute value of their inner
product is the absolute value of the mean of
\((-1)^{|D_0\cap J|}\) over the \(r\)-subsets \(J\).
Indeed \(M_0\) contributes a constant sign, and complementary
subsets give the same summand when \(s\) is even.

By symmetry one may fix \(J\) and average over the
\(2k\)-subsets \(D_0\).  The result in absolute value is
\[
 \frac{\left|[X^{2k}](1-X)^r(1+X)^{s-r}\right|}
      {\binom{s}{2k}}
   =\frac{\binom r k}{\binom{s}{2k}} .
\]
For successive \(k\) the ratio of these last quantities is
\((2k+1)/(s-2k)\) for odd \(s\), and
\((2k+1)/(s-2k-1)\) for even \(s\).  These ratios increase,
so the maximum is at an endpoint.  It is \(1/s\) for odd
\(s\) and \(1/(s-1)\) for even \(s\).  This proves pairwise
independence.  For \(s\ge5\) the maximum is at most \(1/5\),
so every Gram matrix in the second assertion is strictly
diagonally dominant.
\end{proof}

In particular the labels are self-dual.  Indeed \(R_w\)
is self-dual by the torus character formula
\cite[Theorem~4.2]{DL}, so a label and its dual have
the same probe function.

\smallskip
\noindent\emph{The two matrices.}
For the negative cycle of size \(b\) with inner rank \(m\)
write \(B_{\rho\mu}=a_{\rho\mu}^{\rm rel}\), with the
graph types of Section~\ref{sga:section}.  We also treat
the positive cycle of size one.  In that case use \(B\)
for ordinary Harish--Chandra induction along an isotropic
line with trivial split torus coefficient and with both
groups of the same type.  Include the formal step from
rank zero to the split rank-one torus in type \(D\).
There is no such step to the nonsplit rank-one torus.

In both cases a row is the vector of unipotent coefficients
of Lusztig restriction of \(\rho\).  For a negative cycle
this follows from the defining cover \cite[\S7]{PDM}.
Indeed conjugate the standard Levi by \(g_0\) with
\(g_0^{-1}F(g_0)=\dot c\).  Its Frobenius is then identified
with \(F_c\), and multiplying a frame on the right by
\(g_0^{-1}\) identifies the cover with that for the
conjugate Levi and parabolic.  The Lang condition on
\(gU_I\) becomes
\[
 (gg_0^{-1})^{-1}F(gg_0^{-1})\in
     {}^{g_0}U_I\,F({}^{g_0}U_I).
\]
The Levi centralizes the outer torus of rational order
\(q^b+1\), since the outer
coordinates restrict independently to that torus and
the roots trivial on it are precisely the inner roots.
In the positive case restriction is the actual space of
radical invariants. By Section~\ref{pre:external} these are
unipotent with trivial split line coefficient.

Define a comparison matrix \(A\) by removals from the symbol
of \(\rho\).  For a negative cycle remove \(y\ge b\) in row
\(V\) and insert \(x=y-b\) at a vacancy in the opposite
row \(U\).  Assign to every label \(\mu\) of the resulting
symbol the entry
\begin{equation}\label{rwt:asai-sign}
 A_{\rho\mu}=(-1)^{\,1-\delta+
                    \#\{u\in U:u<x\}+\#\{v\in V:v<y\}},
\end{equation}
with \(\delta=1\) for \(B,C\) and \(0\) for the two forms
of \(D\).  For the positive step lower \(y\) to a vacant
\(y-1\ge0\) in its own row and assign \(+1\).  Use both
rows, count each pair of labels once and put zero elsewhere.
A common shift preserves removals and signs.  The multiset
change determines \(y\), and both choices of row are
possible only if \(y\) occurs twice and \(x\) is absent
from both rows, using \(x=y-1\) for the positive step.
Then the two resulting symbols can agree up to row exchange
only if the original rows agree, by comparing the rows
away from \(x,y\).  The two signs in this case agree as well.

\begin{proposition}\label{rwt:asai}
For both steps one has \(B=A\).
\end{proposition}
\begin{proof}
First we show that for each \(\rho\)
\begin{equation}\label{rwt:projected}
           \sum_\mu B_{\rho\mu} f_\mu
               =\sum_\mu A_{\rho\mu} f_\mu .
\end{equation}
At the local position \(h\) the left hand side is the
ambient probe at \(hc\) by \eqref{rwt:trans} at \(u=1\).
Here \(hc\) has additive length, and \(hc\theta\) acts by
the chosen negative cycle on the outer coordinates and by
\(h\theta_I\) on the others.  For the positive step take \(c=1\), using ordinary
transitivity \cite[Proposition~8.2]{DL}. The extra
coordinate is then fixed.
Writing \(X\) for the symbol of \(\rho\), apply
\cite[Theorem~4.8 and Remark~4.10]{LTT} to the
function \eqref{rwt:fourier} at that signed permutation.
The factor for a negative cycle is
\((-1)^{1+{\rm def}(X)}=(-1)^{1-\delta}\).
The two inclusive counts in the leg parity of
\cite[\S2.3]{LTT} count \(y\) before removal and \(x\)
after insertion.  Deleting these two endpoints gives
the two strict counts in \eqref{rwt:asai-sign}.
A positive step of size one has zero leg parity.

For equal local rows in positive rank the function on the
right is already the sum for both labels.  For equal
ambient rows in positive rank the recurrence on the
left uses the sum for both labels, and each admissible
removal on the right is counted twice.  The two rows of
\(B\) agree in this case.  For a negative cycle this is
graph absorption in the proof of Theorem~\ref{sga:repeat}.
For a positive step the graph involution preserves the
line parabolic and acts on the inner group by its graph
involution.  All inner labels are fixed since the ambient
rank is even and the inner rank odd.  Thus division by two
gives \eqref{rwt:projected} for either ambient label.

\smallskip
\noindent\emph{A lower bound for each part of a row.}
Fix a multiset of local entries and let \(\mathcal F\) consist
of its labels.  Write \(a,b'\) for the restrictions to
\(\mathcal F\) of the rows of \(A,B\) at \(\rho\).
Both vectors have integer entries, for \(B\) by its definition
as an Euler multiplicity matrix. Write \(P_{\rm un}\) for
orthogonal projection onto uniform characters. Since
\(\langle P_{\rm un}\lambda,\mu\rangle
 =\langle f_\lambda,f_\mu\rangle\) vanishes between different
multisets, this projection commutes with restricting a row
to \(\mathcal F\). Their uniform projections agree by \eqref{rwt:projected}
and orthogonality between multisets.  There are at most two
nonzero entries of \(a\).  Indeed there are at most two
choices of the row of \(y\), and a multiset giving equal
rows determines just one symbol.  We claim that
\begin{equation}\label{rwt:minnorm}
                      \|b'\|^2\ge\|a\|^2 .
\end{equation}
This is immediate for \(s\le2\), where all labels are
uniform.  Otherwise the coordinate \(J=M_0\) shows that
the two vectors have the same sum of entries.  For
\(\|a\|^2=1\) integrality gives the bound.  For
\(\|a\|^2=2\) the sum is even and the projection is
nonzero by Lemma~\ref{rwt:gram}, excluding both zero and
one for \(\|b'\|^2\).

There is one useful consequence in the small multisets.
Suppose \(s=3,4\) and \(\|a\|^2=2\).
Two different removals must have used the same \(y\).
Thus \(x,y\) are single entries of the local multiset,
whereas the ambient multiset has \(s-2\) single entries.
In particular \(\rho\) is uniform.  Its Lusztig restriction
is uniform by the Mackey formula with a maximal torus
\cite[Theorem~3.8(2)]{BMackey}.  Indeed in restricting
\(R_T^G(1)\) each contributing conjugate of \(T\) lies
in the Levi and contributes a torus character with trivial
coefficient.  The uniform subspace is an orthogonal direct
sum over multisets by \eqref{rwt:fourier}, so \(b'\) itself
is uniform.  It is the orthogonal projection of \(a\), and
\eqref{rwt:minnorm} forces \(b'=a\).

For the positive step all entries are nonnegative integers.
The common sum is at most two, so between the two vectors
there are at most four positions in use.  If \(s\ge5\)
Lemma~\ref{rwt:gram} gives equality of the vectors.
For \(s=3,4\) the case of sum two has just been settled,
and a sum of at most one requires only pairwise independence.
This proves the positive assertion.

\smallskip
\noindent\emph{The total squared norm for a negative cycle.}
Induct on \(m\) for fixed \(b\), allowing both inner types
in even dimension.  For a label \(\mu\) in rank \(m\) put
\[
 c_\mu=
 \begin{cases}
 b &\text{in type \(D\) for equal rows, including rank zero},\\
 2b&\text{otherwise}.
 \end{cases}
\]
In the following equation \(B^-\) is the matrix for the
preceding induction of size \(b\) into rank \(m\), with
the required graph types.  Omit the second term for
\(m<b\) or in type \(D\) for \(m=b,\eta=0\).  Its factor
\(d\) is two in type \(D\) for \(m=b,\eta=1\), and one
otherwise.  Then
\begin{equation}\label{rwt:colnorm}
             \sum_\rho B_{\rho\mu}^2
                    = c_\mu + d\sum_\nu (B^-_{\mu\nu})^2 .
\end{equation}
Indeed on Euler classes the adjoint has the transpose
matrix.  Take the \(\mu,\mu\) entry in
Theorem~\ref{sga:mackey}.  At positive rank in type \(D\)
the graph term contributes exactly when the label is fixed,
which is precisely the case of unequal rows.

We verify the same equality for \(A\).  After sufficiently
many shifts count the possible additions and removals in
the two rows of \(\mu\), keeping row positions distinct,
and denote the counts by \(u,v\).  The positions lie on
\(2b\) chains, each starting at a column less than \(b\)
and passing to the opposite row \(b\) columns further on.
Each chain begins occupied and ends in vacancies.  Counting
transitions between occupied and vacant positions gives
\(u-v=2b\).

For equal rows the counts of labels are \(u/2,v/2\).
Indeed the two choices at each position are identified
and the new rows are unequal.  For unequal rows no two
moves in either count give the same symbol, by the earlier
comparison away from \(x,y\), which applies also with the
roles of the two positions reversed.  The only adjustment is that
a move to equal rows counts twice.  This includes a removal
to rank zero in type \(D\), by the factor \(d\) in
\eqref{rwt:colnorm}.  The two adjustments cancel in the
difference.  In fact an addition to equal rows is possible
precisely when the longer row consists of the shorter row
and two further entries \(x,x+b\).  Moving \(x+b\) down
instead of \(x\) up gives the corresponding removal to
equal rows, and conversely.  In the omitted cases there is
no removal, since a symbol has nonnegative rank and in
type \(D\) rank zero permits only the split form.
This proves \eqref{rwt:colnorm} for \(A\), including the
initial ranks.

By the induction hypothesis the two right sides agree.
Summing over \(\mu\) now gives equality in every instance
of \eqref{rwt:minnorm}.  Thus each \(b'\) has squared norm
at most two.  If this norm is at most one the projection
determines the vector by Lemma~\ref{rwt:gram}.  At norm
squared two the two vectors together involve at most four
positions, so the same lemma applies for \(s\ge5\).
The remaining cases have already been settled.  This
completes the induction.
\end{proof}

\subsection{Removing separation in the signed weight formula}

For one negative cycle let \(S_\rho\) be the set of
all local labels obtained by the \(b\)-cohook removals
from \(\rho\), including both labels for equal rows in
positive rank and discarding duplicates.

\begin{lemma}\label{rwt:independent}
The local labels of nonzero relative multiplicity into
\(\rho\) are precisely \(S_\rho\), each of multiplicity
one.  The rows
\[
       \bigl(W^I_{\mu,h}(1)\bigr)_{h\in W_I},
                  \qquad \mu\in S_\rho ,
\]
are linearly independent.
\end{lemma}
\begin{proof}
Proposition~\ref{rwt:asai} gives the signed Euler
multiplicities.  Theorem~\ref{sga:repeat} gives
concentration for each pair of labels, so taking absolute
values gives the actual multiplicities.  The change of
order in the proof of that theorem also identifies the
one-cycle functors in the two orders after forgetting
Frobenius.  At most two of these local labels have the same
multiset of entries.
Apply Lemma~\ref{rwt:gram} and the orthogonality between
different multisets to their ordinary probe functions.
\end{proof}

\begin{theorem}\label{rwt:all}
For every signed block in Theorem~\ref{sga:repeat},
\eqref{rwt:shift} holds, including the common scalar assertion
after passage to a sufficiently divisible power of Frobenius.
For one cycle take \(H_\rho\subset W_I\) such that the minor
of Lemma~\ref{rwt:independent} on \(S_\rho,H_\rho\) is square
and invertible.  The row of actual polynomials is zero off
\(S_\rho\) and is given on \(S_\rho\) by
\begin{equation}\label{rwt:row}
  \bigl(P^{\rm rel}_{\rho\mu}\bigr)_{\mu\in S_\rho}
    =\bigl(P^G_{\rho,h\mathbf c}\bigr)_{h\in H_\rho}
       \bigl(P^I_{\mu,h}\bigr)_{\mu\in S_\rho,\,h\in H_\rho}^{-1}.
\end{equation}
For \(r\) cycles multiply the successive one-cycle matrices,
with the outermost step on the left.
\end{theorem}

\begin{proof}
The power relation \eqref{rwt:power}, transitivity
\eqref{rwt:trans} and Lemma~\ref{rwt:virtual} used no separation.
For one cycle restrict the comparison of \eqref{rwt:trans}
and \eqref{rwt:fact} to \(H_\rho\).  Both sums are supported
on \(S_\rho\).  The local matrix is invertible over the function
field by its value at \(u=1\).  Thus
\[
 W_{\rho\mu}^{\rm rel}(u)
   =a_{\rho\mu}^{\rm rel}\,u^{(C_\rho-C_\mu)/(2b)} .
\]
Theorem~\ref{sga:repeat} excludes cancellation, giving the
asserted weight.  The same inversion for actual polynomials
works by evaluation at \((-1,1)\), proving \eqref{rwt:row}.
This also handles an empty candidate set by the zero row.
The one-cycle calculation applies both to the consecutive
ordering in \eqref{sga:cycle} and to the angular ordering.
Indeed the proof of \eqref{rwt:power} uses only the length
and \(g_E^b=-1\) on the outer interval, and
Theorem~\ref{sga:repeat} identifies the degree matrices.
Thus the weight comparison does not require a Weil
structure on the initial sorting isomorphism.

For repetitions start with the product of one-cycle words in
consecutive intervals, each already in angular order.  The
product is reduced as in Theorem~\ref{sga:repeat}.  Apply
\cite[Proposition 7.19(i)]{PDM} at every intermediate Levi,
retaining the full torus.  We can take a common power \(F^e\)
agreeing with the corresponding power of every intermediate
Frobenius, as in the proof of \eqref{rwt:trans}.  The actual
polynomials of the product word are therefore the stated
matrix product.  Along every nonzero chain the weight exponents
telescope to \((C_\rho-C_\mu)/(2b)\), and the degrees agree by
Theorem~\ref{sga:repeat}.

To pass to the interleaved angular order it suffices to
check Frobenius compatibility at each amplitude crossing in
the proof of that theorem.  A crossing conjugates \(c\theta\)
by an adjacent interchange \(s\) of outer coordinates, leaving
the length unchanged.  Unless the word is unchanged, one of
the two simple multiplications is a descent.  Indeed if both
are ascents, equality of lengths forces
\(c\alpha_{\theta(s)}=\alpha_s\), so \(sc=c\theta(s)\).
Consequently in one of the two directions the change reads
\[
             s a\ \longmapsto\ a\theta(s)
\]
with both words reduced.  Both factors preserve the inner
simple system.  By the cyclic-shift comparison on the
covers in the proof of Theorem~\ref{sga:repeat}, the
unipotent coefficients are identified and the two maps
commute with a common field power.
This proves the matrix and weight assertions for the
interleaved word.  The scalar assertion now follows by the
ordinary probe argument after Theorem~\ref{rwt:actual}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainA}]
Theorem~\ref{gum:main} and Corollary~\ref{gum:iterated}
give the unitary filtration. At \(b=2\) the ordinary choice
gives the direct sum by the common-neighbour count. For the
square word, conjugating by the degree shifts on source
and target described after Corollary~\ref{gum:iterated}
transports this direct sum and the adjunction. In the
signed cases part \textup{(i)} is Theorem~\ref{sga:mackey}.

For one cycle Theorem~\ref{gum:main} with the same size-two
calculation gives the unitary supports. In the signed cases
Proposition~\ref{rwt:asai} and Lemma~\ref{rwt:independent}
give the individual labels and their multiplicities.
Successive contracted products give a direct sum over
chains, by \cite[Proposition~7.19(i)]{PDM} as in \eqref{pre:trans}. Corollary~\ref{gum:iterated}
and Theorem~\ref{sga:repeat} put all nonzero chains between
two given labels in one compact degree. For the square
choice in size two, the intermediate degree shifts cancel
pairwise. Theorems~\ref{rwt:actual} and~\ref{rwt:all}
give the weight of every step, including the square choice.
The ratio \(K_0/D\) is the same number \(\alpha\) at
each step. With \(\mu=\chi_0,\ldots,\chi_h=\rho\), the
weight is therefore
\[
 \sum_{a=1}^h 2\alpha(C_{\chi_a}-C_{\chi_{a-1}})
             =2\alpha(C_\rho-C_\mu).
\]
Choose one field power killing the phases for every step
and every label in this finite calculation. Its eigenvalues
multiply under the contracted product. Each chain then has
the same scalar on its multiplicity space, proving
\textup{(ii)}.
\end{proof}

\begin{corollary}\label{weight:bead}
At a step from size \(m\), put \(y=x+b\). Use \(k\) entries
in a unitary display and \(2k+\delta\) entries in a signed
display, with \(\delta=1\) for \(B,C\) and \(0\) for
\(D,{}^2D\). The weight is
\[
 j=\begin{cases}
      2b\alpha(m+y-k)&\text{in unitary type},\\
      2(m+y-k)&\text{in signed type}.
    \end{cases}
\]
\end{corollary}
\begin{proof}
For a partition \(\lambda\), the hook formula gives
\(C_\lambda=\binom{|\lambda|}{2}+\sum_{(i,j)\in\lambda}(j-i)\).
The bead at \(x\) records the row end of content \(x-k\).
Reordering the changed set appends the consecutive contents
\(x-k+1,\ldots,y-k\), each once. Thus the increase in \(C\)
is \(b(m+y-k)\). For a signed display of length
\(l=2k+\delta\) with entries \(z_i\), Section~\ref{pre:degrees}
gives
\[
 C=m(m+\delta-2)-(l-2)\sum_i z_i+\sum_i z_i^2+2c_l .
\]
Indeed \(N=m(m+\delta-1)\), and the two extremal exponents
of a pair factor sum to \(z_i+z_j\), even when the entries
coincide in opposite rows. Replacing \(m,x\) by \(m+b,x+b\)
increases \(C\) by \(2b(m+y-k)\). The result follows from
Theorem~\ref{mainA}.
\end{proof}

\begin{example}[The four weights of a unitary exchange]
For \(\mu=(3)\), \(b=3\), the four successors in
Section~\ref{gum:section} have the following weights.
Here \(k=6\) and \(2b\alpha=1\).
\[
\begin{array}{c|rrrr}
x&2&3&4&8\\
y&5&6&7&11\\ \hline
 \rho &(3,1^3)&(3,2,1)&(3,3)&(6)\\
 j&2&3&4&8
\end{array}
\]
The last label is trivial, in the top weight of a gallery
of dimension four. The second label illustrates why half the
weight need not be an integer.
\end{example}

\end{document}